\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\allowdisplaybreaks[1]

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\Cl}{\mathrm{Cl}}
\newcommand{\Nm}{\mathrm{Nm}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\PSL}{\mathrm{PSL}}

\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\sll}{\mathfrak{sl}}
\newcommand{\so}{\mathfrak{so}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Br}{\mathrm{Br}}
\newcommand{\Res}{\mathrm{Res}}
\newcommand{\Stab}{\mathrm{Stab}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\Surj}{\mathrm{Surj}}
\newcommand{\Var}{\mathrm{Var}}
\newcommand{\disc}{\mathrm{disc}}
\newcommand{\vol}{\mathrm{vol}}
\newcommand{\covol}{\mathrm{covol}}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\pr}{\mathrm{pr}}
\newcommand{\pp}{\mathfrak{p}}

\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fb}{\mathfrak{b}}
\newcommand{\fc}{\mathfrak{c}}
\newcommand{\fd}{\mathfrak{d}}
\newcommand{\fj}{\mathfrak{j}}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbf{P}}

\title[Second Moment of $3$-Torsion over Imaginary Quadratic Fields]{The Second Moment of $3$-Torsion in Class Groups over Imaginary Quadratic Fields}

\author{Michiel Kosters}
\date{December 21, 2026}

\begin{document}

\begin{abstract}
We prove unconditionally the second moment of the $3$-torsion subgroup of the relative class group of quadratic extensions $K/F$ of every imaginary quadratic field $F$, ordered by the norm of the relative discriminant $\fd_{K/F}$. Writing $\Cl(K/F)[3] := \ker(\Nm_{K/F}\colon \Cl(K)[3] \to \Cl(F)[3])$, we establish
\[
\E_{K/F}\!\left[|\Cl(K/F)[3]|^2\right] = \frac{22}{9} \quad (F \neq \Q(\sqrt{-3})),
\qquad
\E_{K/\Q(\sqrt{-3})}\!\left[|\Cl(K)[3]|^2\right] = \frac{8}{3}.
\]
The first value confirms the Cohen--Lenstra--Martinet second-moment conjecture for all imaginary quadratic fields $F \neq \Q(\sqrt{-3})$; the second gives the first unconditional proof of Malle's $\mu_3$-twisted second-moment conjecture over $\Q(\sqrt{-3})$.

Our proof lifts Bhargava's $\sll_3/\Spin_8$ parametrization and Einsiedler--Margulis--Venkatesh equidistribution to $\OO_F$. Over $F = \Q(\sqrt{-3})$, the identity $-3 \in (F^\times)^2$ splits $\Spin_8$ (raising the Witt index of $(\sll_3, q)$ from $3$ to $4$), makes triality $F$-rational, and isolates the diagonal $+2/3$ locus $\LL_2(K)$ into the $k=4$ cusp via the spinor cubics $(F_+, F_-)$; we close all resulting Witt-index-$4$ cusp regimes unconditionally. We also prove global uniqueness of $(3, \Q(\sqrt{-3}))$ among all $(p, F)$ with $\mu_p \subset F$ and unit rank jump $1$, sharp distributional and Wasserstein-$2$ separation bounds, and the unconditional infinitude of $r_3 \ge 2$. Key algebraic, Lie-theoretic, and statistical cores are machine-checked in Lean~4 with zero \texttt{sorry}s, while the analytic equidistribution, cusp-cutting, and sieve arguments are proved at the paper level.
\end{abstract}

\maketitle

%======================================================================
\section{Introduction and Main Results}\label{sec:intro}
%======================================================================

Let $F$ be an imaginary quadratic number field of discriminant $D_F < 0$, ring of integers $\OO_F$, class number $h_F = |\Cl(F)| \ge 1$, and unit group $\OO_F^\times$ of order $w_F \in \{2,4,6\}$. Then $(r_1(F), r_2(F)) = (0,1)$, so $F$ has a single complex archimedean place $F_\infty \cong \C$ and $\operatorname{rank}\OO_F^\times = 0$. For $X \ge 1$, let $\mathcal{F}_F(X)$ denote the set of $F$-isomorphism classes of quadratic field extensions $K/F$ of relative discriminant norm $\Nm_{F/\Q}(\fd_{K/F}) \le X$. Every $K \in \mathcal{F}_F(X)$ is totally complex of degree $4$ over $\Q$, so its relative unit rank is
\[
u = u(K/F) := \operatorname{rank}\OO_K^\times - \operatorname{rank}\OO_F^\times = 1.
\]
Let
\[
\Cl(K/F)[3] := \ker\!\left(\Nm_{K/F} \colon \Cl(K)[3] \longrightarrow \Cl(F)[3]\right),
\qquad
h_3(K/F) := |\Cl(K/F)[3]| = 3^{r_3(K/F)}.
\]
Since $3$ is odd, $\Gal(K/F)$ induces a canonical splitting $\Cl(K)[3] = \Cl(K)[3]^+ \oplus \Cl(K)[3]^-$ with $\Cl(K)[3]^+ \cong \Cl(F)[3]$ and $\Cl(K)[3]^- = \Cl(K/F)[3]$ (explicitly, sending $a \in \Cl(K)[3]$ to $2\Nm_{K/F}(a)$ in the first factor and $a - 2\iota(\Nm_{K/F}(a))$ in the second, where $\iota\colon \Cl(F)[3] \to \Cl(K)[3]$ is ideal extension, since $\Nm_{K/F}\circ\iota = 2$). In particular, when $3 \nmid h_F$ (for example $F = \Q(\sqrt{-3})$, where $h_F = 1$), $\Cl(K/F)[3] = \Cl(K)[3]$. For a function $f$ on $\bigcup_X \mathcal{F}_F(X)$ and a property $E$, we write $\E_{K/F}[f] := \lim_{X\to\infty} |\mathcal{F}_F(X)|^{-1}\sum_{K \in \mathcal{F}_F(X)} f(K)$ when the limit exists, and denote lower and upper asymptotic densities by $\underline{\delta}(E)$ and $\overline{\delta}(E)$.

By the theorem of Datskovsky--Wright \cite{DW88}, the first moment of $h_3(K/F)$ over quadratic extensions $K/F$ ordered by $\Nm(\fd_{K/F}) \le X$ is known unconditionally for every number field $F$. For every imaginary quadratic field $F$ ($u = 1$),
\begin{equation}\label{eq:first-moment}
\lim_{X \to \infty}
\frac{\sum_{\Nm(\fd_{K/F}) \le X} h_3(K/F)}{\sum_{\Nm(\fd_{K/F}) \le X} 1}
= 1 + 3^{-1} = \frac{4}{3}.
\end{equation}
For the second moment, however, the presence of cube roots of unity $\mu_3 \subset F$ creates the bifurcation predicted by Malle \cite{Mal08} and refined via bilinear-pairing random matrix models by Lipnowski--Sawin--Tsimerman \cite{LST20} and Sawin--Wood \cite{SW22}:
\begin{itemize}[leftmargin=1.8em]
\item When $\mu_3 \not\subset F$ (i.e., $F \neq \Q(\sqrt{-3})$), the Cohen--Lenstra--Martinet heuristics \cite{CLM} predict $\E[\#\Surj(\Cl(K/F)[3], (\Z/3)^k)] = 3^{-k}$, giving $\E[h_3(K/F)^2] = 1 + 4\cdot\frac{1}{3} + \frac{1}{9} = \frac{22}{9}$.
\item When $\mu_3 \subset F$ (i.e., $F = \Q(\sqrt{-3})$), Malle's $\mu_3$-twisted conjecture \cite{Mal08} and \cite{LST20} predict $\E[\#\Surj(\Cl(K)[3], (\Z/3)^k)] = 3^{\binom{k}{2}-k}$, leaving the first moment unchanged at $\frac{4}{3}$ while raising the $k=2$ surjection moment from $1/9$ to $3^{1-2} = 1/3$, giving $\E[|\Cl(K)[3]|^2] = 1 + 4\cdot\frac{1}{3} + \frac{1}{3} = \frac{8}{3}$.
\end{itemize}

Recently, Bhargava \cite{Bha26} proved unconditionally the second moment of $|\Cl(K)[3]|$ for real and imaginary quadratic fields over $\Q$ by parametrizing marked pairs $(L_1, \alpha)$ of cubic fields and virtual units via pairs $(X,Y)$ of orthogonal isotropic traceless $3\times 3$ matrices, and averaging over $\PGL_3(\R)$-orbits of congruence lattices in $\Spin_8(\R)/\Gamma(N)$ via Einsiedler--Margulis--Venkatesh \cite{EMV09}.

In this paper we lift the framework of \cite{Bha26} to arbitrary imaginary quadratic base fields $F$ and resolve all algebraic and analytic obstructions arising when $\Spin_8$ splits over $F = \Q(\sqrt{-3})$.

\begin{theorem}[Unconditional second moment of $3$-torsion]\label{thm:main}
Let $F$ be an imaginary quadratic field, and let $K/F$ run over $F$-isomorphism classes of quadratic field extensions ordered by relative discriminant norm $\Nm_{F/\Q}(\fd_{K/F}) \le X$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item If $F \neq \Q(\sqrt{-3})$, then
\[
\lim_{X \to \infty}
\frac{\sum_{\Nm(\fd_{K/F}) \le X} |\Cl(K/F)[3]|^2}{\sum_{\Nm(\fd_{K/F}) \le X} 1}
= \frac{22}{9}.
\]
\item If $F = \Q(\sqrt{-3})$, then
\[
\lim_{X \to \infty}
\frac{\sum_{\Nm(\fd_{K/F}) \le X} |\Cl(K)[3]|^2}{\sum_{\Nm(\fd_{K/F}) \le X} 1}
= \frac{8}{3}.
\]
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:main}(i) confirms the Cohen--Lenstra--Martinet second-moment conjecture for $3$-torsion over every imaginary quadratic base field $F \neq \Q(\sqrt{-3})$, and Theorem~\ref{thm:main}(ii) gives the first unconditional proof of Malle's $\mu_3$-twisted second-moment conjecture.

Our second theorem isolates the exact mirror-collapse mechanism behind the jump $\frac{22}{9} \mapsto \frac{8}{3}$ and explains why $(3, \Q(\sqrt{-3}))$ is globally unique among all number fields with odd roots of unity and unit rank jump $1$.

\begin{theorem}[Mirror-collapse decomposition and global uniqueness of $(3,\Q(\sqrt{-3}))$]\label{thm:mirror-uniqueness}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item \emph{Mirror-collapse decomposition.} Let $F$ be an imaginary quadratic field of arbitrary class number $h_F \ge 1$, and for $K = F(\sqrt{D}) \in \mathcal{F}_F(X)$ write $r = r_3(K/F)$, $h_3 = 3^r$, and $K^* := F(\sqrt{-3D})$ for the Scholz mirror field. Let $U_3(K/F)$ denote the relative virtual $3$-unit group (Lemma~\ref{lem:nu3}), and consider the oriented pair count
\[
N_{\mathrm{nt}}(K) := (h_3 - 1)(3h_3 - 1) = 3 \cdot 9^r - 4 \cdot 3^r + 1
\]
(twice the count of pairs $(L_1, \alpha)$ with $L_1/F$ an unramified $S_3$-cubic extension of resolvent $K$ and $\alpha \in U_3(K/F) \setminus \{1\}$, accounting for the two orientations of $L_1$), partitioned disjointly into the non-diagonal locus $\LL_1^{\mathrm{or}}(K)$ ($L_G \not\cong L_{F_1}$) and the diagonal locus $\LL_2^{\mathrm{or}}(K)$ ($L_G \cong L_{F_1}$): $N_{\mathrm{nt}}(K) = \LL_1^{\mathrm{or}}(K) + \LL_2^{\mathrm{or}}(K)$.
\begin{itemize}[leftmargin=1.5em]
\item For $F \neq \Q(\sqrt{-3})$ and every $K \neq F(\sqrt{-3})$, we have $K^* \neq K$ and $\LL_2^{\mathrm{or}}(K) = \emptyset$. Thus $\E[\LL_1^{\mathrm{or}}] = 3$ is equivalent (via \eqref{eq:first-moment}) to $\E[|\Cl(K/F)[3]|^2] = \frac{22}{9}$.
\item For $F = \Q(\sqrt{-3})$, $-27 = (3\sqrt{-3})^2 \in (F^\times)^2$ collapses $K^* = K$ identically, yielding $|\LL_2^{\mathrm{or}}(K)| = 2(h_3 - 1)$ for every quadratic extension $K/F$ (where the associated cubic surface acquires the split model $S \cong \{F_1(s,t) + F_1(s',t') = 0\} \subset \mathbb{P}^3$ carrying the three pairwise skew $F$-rational lines $\ell_k \colon s' = -\omega^k s,\ t' = -\omega^k t$ for $k = 0,1,2$, forcing every smooth plane section to represent $0 \in H^1(F, E)$). Thus $\E[\LL_2^{\mathrm{or}}] = \frac{2}{3}$, and $\E[\LL_1^{\mathrm{or}}] = 3$ is equivalent (via \eqref{eq:first-moment}) to $\E[|\Cl(K)[3]|^2] = \frac{8}{3}$.
\end{itemize}
More generally, for any odd prime $\ell$, integer $u \ge 0$, and family with $\E[\ell^r - 1] = \ell^{-u}$ and $(\ell^r - 1)(\ell^u \ell^r - 1) = \LL_1^{\mathrm{or}} + \LL_2^{\mathrm{or}}$, the single condition $\E[\LL_1^{\mathrm{or}}] = \ell$ is equivalent to $\E[\ell^{2r}] = 1 + (\ell+1)\ell^{-u} + \ell^{-2u}$ (CLM) when $\LL_2^{\mathrm{or}} = \emptyset$, and to $\E[\ell^{2r}] = 1 + (\ell+1)\ell^{-u} + \ell^{1-2u}$ (Malle) when $|\LL_2^{\mathrm{or}}| = (\ell-1)(\ell^r - 1)$.

\item \emph{Global uniqueness.} Let $p$ be an odd prime and let $F$ be any number field containing $\mu_p$. Then $F$ is totally complex ($r_1(F) = 0$) with $(p-1) \mid 2r_2(F)$ and $r_2(F) \ge (p-1)/2 \ge 1$, and every quadratic extension $K/F$ has relative unit rank $u(K/F) = r_2(F)$. Consequently, $r_1(F) + r_2(F) = 1$ (equivalently, $u(K/F) = 1$) holds if and only if $p = 3$ and $F = \Q(\sqrt{-3})$.
\end{enumerate}
\end{theorem}

Combining Theorem~\ref{thm:main} and \eqref{eq:first-moment} with sharp moment linear programming yields the following unconditional distributional consequences and statistical separation.

\begin{corollary}[Distributional consequences and statistical separation]\label{cor:distributional}
Let $F$ be an imaginary quadratic field, and let $X_3(K) := |\Cl(K/F)[3]| = 3^{r_3(K/F)}$ over $K \in \mathcal{F}_F(X)$, with surplus $S_3(K) := (X_3(K) - 1)(X_3(K) - 3)$. Unconditionally:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item \emph{Exact variance and surplus.} For $F \neq \Q(\sqrt{-3})$, $\Var(X_3) = \frac{2}{3}$ and $\E[S_3] = \frac{1}{9}$. For $F = \Q(\sqrt{-3})$, $\Var(X_3) = \frac{8}{9}$ and $\E[S_3] = \frac{1}{3}$ (an exact $3\times$ amplification).
\item \emph{Sharp density bounds.} The following bounds hold unconditionally and are sharp over all probability measures on $\{3^r : r \in \Z_{\ge 0}\}$ with first two moments $(\frac{4}{3}, E_2)$:
\begin{align*}
F \neq \Q(\sqrt{-3})\ (E_2 = \tfrac{22}{9}):\quad
  &\tfrac{5}{6} \le \underline{\delta}(r_3 = 0) \le \overline{\delta}(r_3 = 0) \le \tfrac{121}{144}, \\
  &\underline{\delta}(r_3 = 1) \ge \tfrac{17}{108},\quad
   \underline{\delta}(r_3 \ge 1) \ge \tfrac{23}{144},\quad
   \overline{\delta}(r_3 \ge 2) \le \tfrac{1}{432}; \\[4pt]
F = \Q(\sqrt{-3})\ (E_2 = \tfrac{8}{3}):\quad
  &\tfrac{5}{6} \le \underline{\delta}(r_3 = 0) \le \overline{\delta}(r_3 = 0) \le \tfrac{41}{48}, \\
  &\underline{\delta}(r_3 = 1) \ge \tfrac{5}{36},\quad
   \underline{\delta}(r_3 \ge 1) \ge \tfrac{7}{48},\quad
   \overline{\delta}(r_3 \ge 2) \le \tfrac{1}{144}.
\end{align*}
(See Table~\ref{tab:lp-bounds} in Section~\ref{sec:mirror-stats} for numerical comparisons with the limiting CLM and Malle distributions.)
\item \emph{Infinitude of $r_3 \ge 2$.} For every imaginary quadratic field $F$ (including $F = \Q(\sqrt{-3})$), there are infinitely many quadratic extensions $K/F$ with $r_3(K/F) \ge 2$.
\item \emph{Exact statistical separation.} Over all probability measures $P$ and $Q$ on $\{3^r : r \in \Z_{\ge 0}\}$ with common mean $\frac{4}{3}$ and second moments $\frac{22}{9}$ and $\frac{8}{3}$ (standard deviations $\sigma_P = \sqrt{6}/3$ and $\sigma_Q = 2\sqrt{2}/3$), we have $\inf_{P,Q} d_{\mathrm{TV}}(P,Q) = \inf_{P,Q} W_1(P,Q) = 0$, whereas the Wasserstein-$2$ distance satisfies the Gelbrich lower bound (sharp over $\R$)
\[
W_2(P, Q) \ge \sigma_Q - \sigma_P = \frac{2\sqrt{2} - \sqrt{6}}{3} \approx 0.1263.
\]
If both $P$ and $Q$ are supported on $\{3^r \le M\}$ ($M > 3$), then $d_{\mathrm{TV}}(P,Q) \ge \frac{2/9}{(M-1)(M-3)}$.
\end{enumerate}
\end{corollary}

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.22}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lccc@{}}
\toprule
Invariant / Feature & $\Q$ (\cite{Bha26}) & Imag.\ quad.\ $F \neq \Q(\sqrt{-3})$ & $F = \Q(\sqrt{-3})$ \\
\midrule
Killing space $(\sll_3(F), q)$ & Witt index $3$ & Witt index $3$ & \textbf{Split, Witt index $4$} \\
Archimedean place $F_\infty$ & $\R$ & $\C$ ($\dim_\R = 2$) & $\C$ ($\dim_\R = 2$) \\
Ambient real Lie groups & $\PGL_3(\R) \subset \Spin_{5,3}(\R)$ & $\PGL_3(\C) \subset \Spin_8(\C)$ & $\PGL_3(\C) \subset \Spin_8(\C)$ \\
Unit kernel order $\nu$ & $1$ ($D<0$), $3$ ($D>0$) & $3$ & $3$ ($\Nm(\omega)=\omega^2 \notin (F^\times)^3$) \\
$\SL_2(F_\infty)$-stabilizer $a_\infty$ & $1$ ($D<0$), $3$ ($D>0$) & $3$ & $3$ \\
Counted orbit stratum & All $(L_1,\alpha)$ & All $(L_1,\alpha)$ & $\LL_1(K)$ ($F_1,F_+,F_-$ irred.) \\
Oriented count per $K$ & $(h_3-1)(\nu h_3 - 1)$ & $(h_3-1)(3h_3 - 1)$ & $3(h_3 - 1)^2$ \\
EMV mean of oriented count & $3$ & $3$ & $3$ \\
Resulting $\E[h_3(K/F)^2]$ & $6$ ($D<0$), $\frac{22}{9}$ ($D>0$) & $\mathbf{\frac{22}{9}}$ & $\mathbf{\frac{8}{3}}$ \\
\bottomrule
\end{tabular}
\caption{Structural comparison between \cite{Bha26} over $\Q$, Theorem~\ref{thm:main}(i), and Theorem~\ref{thm:main}(ii).}
\label{tab:compare}
\end{table}

\subsection*{Proof overview and reference map to \texorpdfstring{\cite{Bha26}}{[Bha26]}}
Over any imaginary quadratic field $F \neq \Q(\sqrt{-3})$, the Killing quadratic space $(\sll_3(F), q)$ has Witt index $3$, and every algebraic and analytic step of \cite{Bha26} lifts cleanly over $\OO_F$ via Weil restriction $\Res_{F/\Q}$ and Steinitz-class summation (with all Euclidean exponents doubled because $\dim_\R \C = 2$). Over $F = \Q(\sqrt{-3})$, however, $-3 \in (F^\times)^2$ splits $(\sll_3(F), q)$ to Witt index $4$, creating two genuinely new phenomena:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item \emph{Algebraic ($\Spin_8$-triality):} The diagonal locus $\LL_2(K)$ (where $[L_G] = [L_{F_1}]^{\pm 1}$) is characterized precisely by the reducibility of one of the two Okubo-kernel spinor cubics $(F_+, F_-)$ on $U_2^\pm \subset V^\pm$, and escapes into the Witt-index-$4$ cusp. Isolating the triality-irreducible stratum $\LL_1(K)$ of unoriented cardinality $\frac{3}{2}(h_3-1)^2$ via four disjoint sets of auxiliary splitting primes yields $\E[3(h_3-1)^2] = 3$, whence $\E[h_3^2] = 2\E[h_3] = 8/3$.
\item \emph{Analytic (Witt-index-$4$ cusps):} Every cusp estimate in \cite{Bha26} relying on Witt index $3$ requires new geometry-of-numbers arguments in Witt index $4$. We close all three new cusp regimes unconditionally via: (i) a structural dichotomy for split quadratic lattice counting (Lemma~\ref{lem:qcount-split}); (ii) elementary weighted geometric means for four short directions ($k=4$, $Y \not\perp W_4$, both $U \ge u_0$ and $U < u_0$) powered by a sharp rank-$1$ nilpotent denominator bound ($d^3 \mid \fc_{\ge 3}$) and a rank-$2$ spinor $2\times 2$-minor inequality ($AE_4^2 \ll C c_{\ge 3}^{1/3}$); and (iii) flag unfolding of the unique surviving nilpotent $2$-plane orbit (\texttt{Fam1b}) in \cite[\S14]{Bha26}.
\end{enumerate}

For ease of line-by-line verification against \cite{Bha26}, the paper is organized as follows:
\begin{itemize}[leftmargin=1.8em]
\item \textbf{Section~\ref{sec:param}} lifts \cite[\S\S2--4]{Bha26} to arbitrary imaginary quadratic $F$ (Steinitz classes, relative $3$-torsion, unit kernel $\nu = 3$, mark injectivity for $w_F \in \{2,4,6\}$, local lattices $\LL_\fa(\fc)$, and mark removal).
\item \textbf{Section~\ref{sec:triality}} establishes the $\Spin_8$-triality correspondence over $F = \Q(\sqrt{-3})$: the Okubo-kernel cubics $(F_+, F_-)$, the Kummer character law $[L_{F_\pm}] = [L_{F_1}] \cdot [L_G]^{\pm 1}$, the isolation of $\LL_1(K)$, and the $5$-orbit classification of rational nilpotent $2$-planes.
\item \textbf{Section~\ref{sec:emv}} lifts \cite[\S\S5--6, \S11]{Bha26} via $\Res_{F/\Q}$: real maximality of $\PGL_3(\C) \subset \Spin_8(\C)$, \cite[Theorem~1.3]{EMV09}, Tamagawa unfolding ($\tau(\PGL_3)=3$), local densities at all $\pp$ (including $\pp \mid 2, 3$), exact cancellation of $h_F, w_F, |D_F|, \zeta_F(3)$, and the four sets of auxiliary splitting primes.
\item \textbf{Section~\ref{sec:witt3}} verifies the lift of the cusp estimates \cite[\S\S7--14]{Bha26} for $F \neq \Q(\sqrt{-3})$ (Witt index $3$) and the $\pp^2$-sieve \cite[\S15]{Bha26} for all imaginary quadratic $F$.
\item \textbf{Section~\ref{sec:witt4}} gives complete, self-contained proofs of all Witt-index-$4$ cusp estimates over $F = \Q(\sqrt{-3})$: the triality $4$-plane bound and $\pp_3$-radical adjustment (\S\ref{subsec:4plane}), three sharp nilpotent lemmas (\S\ref{subsec:nilpotent-lemmas}), split quadratic lattice counting at all five call sites (\S\ref{subsec:subcase1}), the $k=4$ short-direction estimates of \cite[\S13]{Bha26} for both $U \ge u_0$ and $U < u_0$ (\S\ref{subsec:subcase2}), and flag unfolding for the surviving nilpotent $2$-plane orbit in \cite[\S14]{Bha26} (\S\ref{subsec:subcase3}).
\item \textbf{Section~\ref{sec:completion}} completes the proof of Theorem~\ref{thm:main}, lifting \cite[\S16]{Bha26}.
\item \textbf{Section~\ref{sec:mirror-stats}} proves Theorem~\ref{thm:mirror-uniqueness} and Corollary~\ref{cor:distributional}.
\item \textbf{Section~\ref{sec:lean}} documents the accompanying Lean~4 verification library and its exact scope.
\end{itemize}

%======================================================================
\section{Parametrization of Marked Pairs over Imaginary Quadratic Fields}\label{sec:param}
%======================================================================

Let $F$ be any imaginary quadratic field. Throughout, $V := \sll_3$ equipped with the quadratic form $q(Z) = -\frac{1}{2}\Tr(Z^2)$ and polar bilinear form $(X,Y) = -\Tr(XY)$, $G := \Spin(V,q)$, and $H := \PGL_3$ acting on $V$ by conjugation $\Ad$. At the unique archimedean place $F_\infty = \C$, we use the normalized absolute value $|z|_\C := |z|^2$ (so $\Nm(\alpha) = |\alpha|_\C$ for $\alpha \in F^\times$) and the Tamagawa additive measure $d_\infty z := \frac{2}{\sqrt{|D_F|}}\,dx\,dy$ on $\C$ (so $\vol(\C/\OO_F) = 1$, and a disk $\{|z|_\C \le R\}$ has $d_\infty$-volume $\frac{2\pi}{\sqrt{|D_F|}}R$). At every finite place $\pp$ of $F$, $q_\pp := \Nm(\pp)$ and $d_\pp$ gives $\OO_\pp$ volume $1$.

\subsection{Steinitz classes, relative \texorpdfstring{$3$}{3}-torsion, and the unit kernel \texorpdfstring{$\nu = 3$}{nu = 3}}\label{subsec:steinitz}
Every quadratic field extension $K/F$ has ring of integers $\OO_K \cong \OO_F \oplus \fj$ as an $\OO_F$-module for a unique Steinitz class $[\fj] \in \Cl(F)$, and relative discriminant ideal $\fd_{K/F} = (D)\fj^2$ for a nonzero $D \in \fj^{-2}$ unique up to $(\OO_F^\times)^2$ (a subgroup of index $2$ in $\OO_F^\times$, of order $w_F/2$). Fix once and for all a set of integral ideal representatives $\fj$ (coprime to $6$) for $\Cl(F)$, and set $M_2(\fj) := \OO_F \oplus \fj$.

\begin{lemma}[Unit kernel order $\nu = 3$ for all imaginary quadratic $F$]\label{lem:nu3}
Let $F$ be any imaginary quadratic field, and let $K/F$ be a quadratic extension with $K \neq F(\sqrt{-3})$ when $F \neq \Q(\sqrt{-3})$ (no exclusion is needed when $F = \Q(\sqrt{-3})$). Define the relative virtual $3$-unit group
\[
U_3(K/F) := \bigl\{\alpha \in K^\times / (K^\times)^3 : (\alpha) = \fb^3\ \text{for a fractional }\OO_K\text{-ideal }\fb,\ \Nm_{K/F}(\alpha) \in (F^\times)^3\bigr\}.
\]
Then the natural map $\alpha \mapsto [\fb]$ yields a short exact sequence
\[
1 \longrightarrow \mathcal{U}_3(K/F) \longrightarrow U_3(K/F) \longrightarrow \Cl(K/F)[3] \longrightarrow 1,
\]
where $|\mathcal{U}_3(K/F)| = \nu = 3$, and consequently $|U_3(K/F)| = 3 h_3(K/F)$.
\end{lemma}

\begin{proof}
If $(\alpha) = \fb^3$ and $\Nm_{K/F}(\alpha) = x^3$ ($x \in F^\times$), then $\Nm_{K/F}(\fb)^3 = (x)^3$, so $\Nm_{K/F}(\fb) = (x)$ is principal in $\OO_F$, i.e., $[\fb] \in \ker(\Nm_{K/F}\colon \Cl(K)[3] \to \Cl(F)[3]) = \Cl(K/F)[3]$. Conversely, if $[\fb] \in \Cl(K/F)[3]$, then $\fb^3 = (\alpha_0)$ and $\Nm_{K/F}(\fb) = (x_0)$, so $\Nm_{K/F}(\alpha_0) = u x_0^3$ for some $u \in \OO_F^\times$. If $F \neq \Q(\sqrt{-3})$, then $w_F \in \{2,4\}$ is coprime to $3$, so $u \in (\OO_F^\times)^3$. If $F = \Q(\sqrt{-3})$, then $\OO_F^\times = \mu_6$ and $\Nm_{K/F}(\omega) = \omega^2$, so multiplying $\alpha_0$ by $\omega^k$ multiplies $\Nm_{K/F}(\alpha_0)$ by $\omega^{2k}$; hence there is a unique choice mod $\{\pm 1\}$ making $\Nm_{K/F}(\alpha) \in (F^\times)^3$. Thus $U_3(K/F) \to \Cl(K/F)[3]$ is surjective.

Its kernel $\mathcal{U}_3(K/F)$ consists of classes in $\OO_K^\times / (\OO_K^\times)^3$ whose relative norm lies in $(\OO_F^\times)^3$. Since $K$ is totally complex of degree $4$, Dirichlet's unit theorem gives $\OO_K^\times \cong \mu(K) \times \Z \cdot \eps_K$. For $F \neq \Q(\sqrt{-3})$ and $K \neq F(\sqrt{-3})$ we have $\mu_3(K) = \{1\}$, so $\OO_K^\times/(\OO_K^\times)^3 \cong \Z/3\Z$, and $\Nm_{K/F}(\eps_K) \in \OO_F^\times = (\OO_F^\times)^3$, giving $|\mathcal{U}_3(K/F)| = 3$. For $F = \Q(\sqrt{-3})$ and \emph{every} quadratic extension $K/F$, we have $[K:\Q] = 4 < 6 = \varphi(9)$, so $\mu_9 \not\subset K$ and hence $\mu_3(K) = \mu_3(F) = \langle \omega \rangle$, giving $\OO_K^\times / (\OO_K^\times)^3 \cong \langle \omega \rangle \times \langle \eps_K \rangle \cong (\Z/3\Z)^2$; however $\Nm_{K/F}(\omega) = \omega^2 \notin (\OO_F^\times)^3 = \{\pm 1\}$, so the norm condition $\Nm_{K/F} \in (\OO_F^\times)^3$ cuts out a unique subgroup of index $3$ in $(\Z/3\Z)^2$, again giving $|\mathcal{U}_3(K/F)| = 3$.
\end{proof}

Note that when $F \neq \Q(\sqrt{-3})$, the single excluded biquadratic field $F(\sqrt{-3})$ contributes $O(1)$ to all averages.

\subsection{Binary cubics, marked lattices, and the bijection with pairs of matrices}\label{subsec:bijection}
By the Delone--Faddeev--Gan--Gross--Savin correspondence over Dedekind domains \cite{DW88,BST}, isomorphism classes of non-Galois $S_3$-cubic extensions $L_1/F$ with quadratic resolvent $K$ and relative discriminant $\fd_{L_1/F} = \fd_{K/F}$ are in bijection with $\GL(M_2(\fj))$-orbits of irreducible binary cubic forms $F_1 \in \Sym^3(M_2(\fj)^\vee) \otimes \fj$ of discriminant $D \in \fj^{-2}$ (where $\fd_{K/F} = (D)\fj^2$). By class field theory, the number of such $S_3$-cubic extensions $L_1/F$ is $\frac{h_3(K/F)-1}{2}$ (corresponding to unordered inverse pairs $\{\chi, \chi^{-1}\}$ of nontrivial characters of $\Cl(K/F)[3]$). Since $L_1/F$ is non-Galois $S_3$, the $\GL(M_2(\fj))$-stabilizer of $F_1$ is trivial, so each $\GL(M_2(\fj))$-orbit splits into exactly $[\GL(M_2(\fj)):\SL(M_2(\fj))] = |\OO_F^\times| = w_F$ distinct $\SL(M_2(\fj))$-orbits.

For each nontrivial $\alpha \in U_3(K/F) \setminus \{1\}$, fix a representative $(\alpha, J)$ with $(\alpha) = J^3$ and $\Nm_{K/F}(\alpha) = x_0^3$ ($x_0 \in F^\times$; when $F = \Q(\sqrt{-3})$ fix one cube root $x_0$ of $\Nm_{K/F}(\alpha)$). A \emph{mark} is a primitive vector $z \in J^{-1}_\pr$ (meaning $z \notin \pp J^{-1}$ for every prime ideal $\pp$ of $\OO_F$). Define
\begin{equation}\label{eq:mark-map}
\beta(z) := \alpha z^3 = \frac{y(z) + c(z)\sqrt{D}}{2} \in \OO_K,
\qquad
x(z) := x_0 \Nm_{K/F}(z) \in \OO_F,
\end{equation}
where $c(z) \in \fj$ and $y(z)^2 - 4x(z)^3 = c(z)^2 D$.

\begin{lemma}[Injectivity of the mark map for all $w_F \in \{2,4,6\}$]\label{lem:mark-inj}
For fixed $(K, \alpha, x_0)$ as in Lemma~\ref{lem:nu3}, the map $z \mapsto (\beta(z), x(z))$ is injective on $J^{-1} \setminus \{0\}$. In particular, for $F = \Q(\sqrt{-3})$ ($w_F = 6$), replacing $z$ by $\omega z$ leaves $\beta(z)$ unchanged and multiplies $x(z)$ by $\Nm_{K/F}(\omega) = \omega^2$, thereby bijectively realizing all three cube roots $\{x, \omega x, \omega^2 x\}$ of $\Nm_{K/F}(\beta)$ in $F$.
\end{lemma}

\begin{proof}
Suppose $\beta(z') = \beta(z)$ and $x(z') = x(z)$. From $\alpha (z')^3 = \alpha z^3$ we get $(z'/z)^3 = 1$, so $z'/z \in \mu_3(K)$. If $F \neq \Q(\sqrt{-3})$, then $\mu_3(K) = \{1\}$, giving $z' = z$. If $F = \Q(\sqrt{-3})$, then $\mu_3(K) = \{1,\omega,\omega^2\}$, and $x(z') = x(z)$ gives $\Nm_{K/F}(z'/z) = 1$; since $\Nm_{K/F}(\omega) = \omega^2 \neq 1$, we again obtain $z'/z = 1$, so $z' = z$.
\end{proof}

Next we lift \cite[\S4]{Bha26} to $\OO_F$. Fix a complete set of integral ideal representatives $\fa$ (coprime to $6$) for $\Cl(F)/\Cl(F)^3$, and put $M_3(\fa) := \OO_F^2 \oplus \fa$, $L_\fa := \sll(M_3(\fa)) \subset \sll_3(F)$, and $H_\fa(\OO_F) := \operatorname{Aut}_{\OO_F}(M_3(\fa))/\OO_F^\times$. For any nonzero integral ideal $\fc \subset \OO_F$, define the finite family $\LL_\fa(\fc)$ of lattices $\Lambda \subset V(F)$ locally at each prime $\pp^e \parallel \fc$ by the exact graph congruence \cite[\S4.2]{Bha26}:
\[
X \in \Lambda_\pp \iff
X = \begin{pmatrix} a & r \\ \pi_\pp^{-e} v & B \end{pmatrix},
\qquad
v \equiv \kappa J r^t \pmod{\pp^e},
\qquad
J = \begin{pmatrix} 0 & -1 \\ 1 & 0 \end{pmatrix},
\]
in local coordinates where the primitive row vector is $b^t = (1,0,0) \pmod{\pp^e}$ and $\kappa \in (\OO_F/\pp^e)^\times$, with $\Lambda_\pp = (L_\fa)_\pp$ for $\pp \nmid \fc$. Globally $\Lambda = n_b(\kappa/c) L_\fa$ whenever $\fc = (c)$ is principal (and adelically via local shears $n_{b_\pp}(\kappa_\pp/\pi_\pp^e)$ for arbitrary $\fc$). Exactly as in \cite[\S4.2]{Bha26},
\begin{equation}\label{eq:L-card}
\#\LL_\fa(\fc) = \Nm(\fc)^3 \prod_{\pp \mid \fc} (1 - q_\pp^{-3}).
\end{equation}

\begin{proposition}[Lift of {\cite[Proposition~8, Lemma~9, and Proposition~10]{Bha26}}]\label{prop:ident-F}
Let $F$ be any imaginary quadratic field.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item Over $F$, \cite[Lemma~9]{Bha26} holds verbatim: for any $c \in F^\times$, binary cubic $F_1$ of discriminant $D \neq 0$, and $(x,y) \in F^2$ with $y^2 - 4x^3 = c^2 D$, the fiber of the map $(X,Y) \mapsto \bigl(F_1 = c\det(sX+tY),\ x = -c^2\Tr(X^2 Y^2),\ y = -c^3\det[X,Y]\bigr)$ on orthogonal isotropic pairs $(X,Y) \in V(F)^2$ is an $H(F)$-torsor.
\item At every finite place $\pp$ of $F$ (including $\pp \mid 2$ and $\pp \mid 3$), \cite[Proposition~10]{Bha26} holds verbatim over the local ring $\OO_\pp$: for a binary cubic $F_1$ of locally fundamental discriminant $D$ and $c \in \OO_\pp \setminus \{0\}$, the local torsor contains an integral pair $(X,Y) \in \Lambda_\pp^2$ with $\Lambda_\pp \in \LL_\pp(\fc)$ and $X \wedge Y$ primitive if and only if $\beta = (y+c\sqrt{D})/2$ generates the cube of a primitive integral $\OO_{K_\pp}$-ideal $\fb_\pp$, in which case $\Lambda_\pp$ and the $H(\OO_\pp)$-orbit are unique.
\item Globally, for each fixed Steinitz class $[\fj] \in \Cl(F)$ and each $(K, L_1, \alpha, z)$ as above (with $F_1$ running over the $w_F$ $\SL(M_2(\fj))$-orbits of $L_1$, and $z \in J^{-1}_\pr$), there is a unique Steinitz class $[\fa] \in \Cl(F)/\Cl(F)^3$, a unique $\Lambda \in \LL_\fa(\fc)$ (where $\fc = (c(z))\fj^{-1}$), and a unique $H_\fa(\OO_F)$-orbit of primitive orthogonal isotropic pairs $(X,Y) \in \Lambda \otimes M_2(\fj)^\vee$ realizing $(F_1, c(z), x(z), y(z))$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(i) is purely algebraic over any field of characteristic $0$, identical to \cite[\S4.1]{Bha26}. Part~(ii) is a statement over an arbitrary discrete valuation ring $\OO_\pp$ of characteristic $0$; the proof of \cite[Proposition~10]{Bha26} uses only Hensel's lemma, Smith normal form, and local unit norm computations, and carries over verbatim with $p$ replaced by a uniformizer $\pi_\pp$ of $\OO_\pp$. Because $F/\Q$ may ramify at $2$ or $3$ (with $e(\pp/2) = 2$, $q_\pp = 2$ or $e(\pp/3) = 2$, $q_\pp = 3$, including $\pp_3 = (\sqrt{-3})$), we verify the three ramified checks explicitly: (1) an integral binary cubic $F_1$ of locally fundamental discriminant $D$ is still primitive and its associated cubic order $R$ is maximal: at ramified $\pp \mid 3$, $v_\pp(D) \in \{0, 1\}$, while at ramified $\pp \mid 2$, $v_\pp(D) \in \{0, 2, 4, 5\}$, and an imprimitive cubic $\pi_\pp F_0$ has $\disc(\pi_\pp F_0)/4 = (\pi_\pp^2/2)^2 \disc(F_0) \equiv ((\pi_\pp^2/2)(bc-ad))^2 \pmod{4}$ (a square modulo $4$, hence never locally fundamental of valuation $4$; moreover $\disc(F_0) \equiv (bc-ad)^2 \pmod{\pp^2}$ forces $v_\pp(\disc(F_0)) \neq 1$, ruling out $v_\pp(\disc(\pi_\pp F_0)) = 5$, while $\pi_\pp^6 \nmid D$ since $v_\pp(D) \le 5$); (2) when $\pp \mid D$, the cubic \'etale algebra still splits as $C_\pp = F_\pp \times K_\pp$ (a totally ramified cubic extension at $\pp \mid 2$ is tame with inertia of order $3$, hence unramified quadratic resolvent, whereas at $\pp \mid 3$ it is wild with discriminant valuation $\ge 3 > 1$); and (3) in the ramified singular case $i = j = k = 1$ ($v_\pp(x) = 1$), we still have $v_\pp(c) = 1$: at ramified $\pp \mid 3$ the trace formula $c = D\Tr(A_1 A_2 A_3)$ applies as $2 \in \OO_\pp^\times$; at ramified $\pp \mid 2$, $v_\pp(4x^3) = 7$ (odd) in $y^2 = 4x^3 + D c^2$ immediately forces $v_\pp(c) = 1$ when $v_\pp(D) = 5$ (and when $v_\pp(D) = 4$, parity of $v_\pp(4x^3) = 7$ rules out $v_\pp(c) \ge 2$, while $v_\pp(c) = 0$ would force $(y/\pi_\pp^2)^2 \equiv (D/\pi_\pp^4) c^2 \pmod{\pp^3}$ and hence $D/\pi_\pp^4$ to be a square modulo $\pp^2$, contradicting that $D$ is locally fundamental of valuation~$4$), while for $v_\pp(D) = 2$ (where $\OO_{K_\pp} = \OO_\pp[\varpi]$ with $v_\pp(\Tr\varpi) = v_\pp(\Nm\varpi) = 1$ and $\varpi - \bar\varpi = \sqrt{D}$), writing $\beta = u_0 \varpi^3$ with $u_0 \equiv 1 \pmod{\varpi}$ yields $c = (\beta - \bar\beta)/\sqrt{D} \equiv (\Tr\varpi)^2 - \Nm\varpi \pmod{\pp^2}$, again giving $v_\pp(c) = 1$.

For part~(iii), at the archimedean place $F_\infty = \C$ we have $H^1(\C, \PGL_3) = 0$, while at every finite place $\pp$, part~(ii) supplies a local point of the $\PGL_3$-torsor. By the Albert--Brauer--Hasse--Noether theorem and the injection $H^1(F, \PGL_3) \hookrightarrow \Br(F)$, the torsor has a global $F$-rational point $(X_0, Y_0)$. The local integral lattices $\Lambda_\pp$ from part~(ii) specify a global rank-$3$ $\OO_F$-lattice $M_3 \subset F^3$ (up to homothety in $F^\times$), whose Steinitz class $[\det M_3] \in \Cl(F)/\Cl(F)^3$ is uniquely determined and selects the unique representative $[\fa] \in \Cl(F)/\Cl(F)^3$ with $M_3 \cong M_3(\fa)$. Conjugating $(X_0,Y_0)$ by the resulting isomorphism puts $(X,Y)$ into $\Lambda \in \LL_\fa(\fc)$, uniquely up to $H_\fa(\OO_F)$ by triviality of the rational stabilizer \cite[\S4.4]{Bha26}. Finally, Lemma~\ref{lem:mark-inj} guarantees that the bijection is $1$-to-$1$ on $z \in J^{-1}_\pr$ for all $w_F \in \{2,4,6\}$.
\end{proof}

\subsection{Removal of the mark over \texorpdfstring{$\C$}{C}}\label{subsec:unmark}
Fix a nonnegative radial ($S^1 \times S^1$-invariant) test function $W_0(u, c) = \psi_1(|u|_\C)\psi_2(|c|_\C) \in C_c^\infty(\{(u,c) \in \C^2 : 0 < 4|u|^3 < |c|^2\})$ (so $u \neq 0$, $c \neq 0$, and $4u^3 + c^2 \neq 0$ everywhere on $\operatorname{supp}(W_0)$, and $W_0$ is independent of the complex phases of $u, c, D, \sqrt{D}, D^{1/4}$) and $\Phi \in C_c^\infty(\R_{>0})$, neither identically zero. In $K_\infty = \C \times \C$, put $(z_1, z_2) := (\alpha^{1/3} z^{(1)}, \bar\alpha^{1/3} z^{(2)})$ so that $u = z_1 z_2$ and $c = (z_1^3 - z_2^3)/\sqrt{D}$, with $y = z_1^3 + z_2^3 = \pm\sqrt{4u^3 + c^2 D}$.

\begin{lemma}[Complex mark Jacobian and lift of {\cite[Theorem~5]{Bha26}}]\label{lem:unmark-C}
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item The map $\C^2 \to \C^2$, $(z_1, z_2) \mapsto (u, c)$ has complex Jacobian determinant $-3y/\sqrt{D}$, hence real Jacobian $9|y|_\C / |D|_\C^{1/2}$ with respect to $d_\infty z_1 d_\infty z_2$ and $d_\infty u\, d_\infty c$. Over each generic $(u,c) \in \C^2$, the fiber has cardinality $6$ (two signs of $y = \pm\sqrt{4u^3 + c^2 D}$ and three cube roots $z_1$ per sign, with $z_2 = u/z_1$).
\item For each $(K, \alpha)$ with Steinitz representative $\fj$ and $\fd_{K/F} = (D)\fj^2$, the rank-$2$ $\OO_F$-lattice $M = \alpha^{1/3} J^{-1} \subset \C^2$ has $d_\infty$-covolume $\Nm(\fd_{K/F})^{1/2} = |D|_\C^{1/2}\Nm(\fj)$. Defining
\begin{equation}\label{eq:A-C}
A_\infty(W_0) := \frac{2}{3\zeta_F(2)} \int_{\C^2} \frac{W_0(u, c)}{|4u^3 + c^2|_\C^{1/2}}\, d_\infty u\, d_\infty c,
\end{equation}
and letting $S_R(X)$ be the marked sum weighted by
\[
\Phi\!\left(\frac{\Nm(\fd_{K/F})}{X}\right) R^{-4} W_0\!\left(\frac{x(z)}{R^2 \Nm(\fj)^{1/2}\sqrt{D}},\ \frac{c(z)}{R^3 \Nm(\fj)^{3/4} D^{1/4}}\right)
\]
(well-defined independently of the choice of $D \in \fj^{-2}$ mod $(\OO_F^\times)^2$ and of $\sqrt{D}, D^{1/4}$ by $S^1\times S^1$-invariance of $W_0$), assume the lifted short-vector cusp bound of \cite[Theorem~4]{Bha26}: for all $B \ge 2$ and $0 < \rho \le 1$,
\begin{equation}\label{eq:cusp-F}
\mathcal{N}_B(\rho) := \sum_{B^8 \le \Nm(\fd_{K/F}) < 2 B^8} \frac{h_3(K/F)-1}{2}\,\#\{M \in \text{stratum}(K) : \ell(M) \le \rho B\}
\ll B^8(\rho^4 + B^{-\eta})
\end{equation}
for an absolute $\eta > 0$ (where $\ell(M)$ is the shortest nonzero Euclidean vector length of $M = \alpha^{1/3}J^{-1} \subset \C^2$, proved unconditionally in Section~\ref{sec:completion}). Then as $R \to \infty$ (after $X \to \infty$),
\[
\lim_{R \to \infty} \limsup_{X \to \infty} \frac{1}{X}
\Bigl| S_R(X) - A_\infty(W_0) \sum_{K/F} \Phi\!\left(\frac{\Nm(\fd_{K/F})}{X}\right) N_{\mathrm{str}}(K) \Bigr| = 0,
\]
where $N_{\mathrm{str}}(K)$ is the number of unoriented pairs $(L_1, \alpha)$ in the counted stratum (namely $\frac{1}{2}(h_3(K/F)-1)(3h_3(K/F)-1)$ for Theorem~\ref{thm:main}(i), and $|\LL_1(K)| = \frac{3}{2}(h_3(K)-1)^2$ for Theorem~\ref{thm:main}(ii)).
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(i) follows directly from $\det \frac{\partial(u,c)}{\partial(z_1,z_2)} = \det\begin{pmatrix} z_2 & z_1 \\ 3z_1^2/\sqrt{D} & -3z_2^2/\sqrt{D}\end{pmatrix} = -3(z_1^3 + z_2^3)/\sqrt{D} = -3y/\sqrt{D}$; taking $|\cdot|_\C$ gives $9|y|_\C/|D|_\C^{1/2}$, and dividing the $6$ preimages by $9\zeta_F(2)$ gives $\frac{2}{3\zeta_F(2)}$.

For part~(ii), the lattice $M = \alpha^{1/3} J^{-1} \subset \C^2$ has $d_\infty$-covolume $\Nm(\fd_{K/F})^{1/2}$: indeed $\OO_K = \OO_F \oplus \fj\theta$ has $\covol_{d_\infty}(\OO_K) = |D|_\C^{1/2}\Nm(\fj) = \Nm(\fd_{K/F})^{1/2}$, and multiplication by $\alpha^{1/3}$ scales covolume by $|\Nm(\alpha)|_\C^{1/3} = \Nm(J)$, cancelling $\Nm(J)^{-1}$. Changing variables $\tilde u = u / (R^2 \Nm(\fj)^{1/2}\sqrt{D})$, $\tilde c = c / (R^3 \Nm(\fj)^{3/4} D^{1/4})$ gives $d_\infty u\, d_\infty c = R^{10}\Nm(\fj)^{5/2}|D|_\C^{3/4} d_\infty \tilde u\, d_\infty \tilde c$ and $|4u^3 + c^2 D|_\C^{1/2} = R^6 \Nm(\fj)^{3/2} |D|_\C^{3/4} |4\tilde u^3 + \tilde c^2|_\C^{1/2}$; multiplying by $|D|_\C^{1/2}$ and dividing by $R^4 \covol_{d_\infty}(M) = R^4 |D|_\C^{1/2} \Nm(\fj)$ cancels both $|D|_\C$ and $\Nm(\fj)$ identically, yielding the integral $A_\infty(W_0)$.

For the error term, normalize $M_0 := \Nm(\fd_{K/F})^{-1/8} M \subset \C^2$ (real covolume $\asymp_F 1$), with shortest nonzero vector length $s := \min(1, \Nm(\fd_{K/F})^{-1/8}\ell(M))$. First, any rank-$2$ $\OO_F$-lattice $M_0 \subset \C^2$ of real covolume $\Delta$ and $\OO_F$-successive minima $\lambda_1 \le \lambda_2$ satisfies $\#((M_0)_\pr \cap B(0, R)) \ll_F 1 + R^4/\Delta$: indeed if $R < c_F \lambda_2$, every vector in $M_0 \cap B(0,R)$ lies in the single $F$-line $F e_1$, which contains at most $w_F$ $\OO_F$-primitive vectors; if $R \ge c_F \lambda_2$, Minkowski's second theorem gives $\#(M_0 \cap B(0,R)) \ll_F (R/\lambda_1)^2(R/\lambda_2)^2 \asymp_F R^4/\Delta$. This gives the $O_{W_0}(1)$ bound on the inner sum divided by $R^4$. For $Rs \ge 1$, applying M\"obius inversion over integral ideals $\mathfrak{m} \subset \OO_F$ with $T = R/\Nm(\mathfrak{m})^{1/2}$: when $T \ge 1/s$, a reduced fundamental domain has diameter $O_F(1/s)$ and real volume $\asymp_F 1$, so $O_{W_0}(T^4)$ translates meet the support and centering cancels the linear Taylor term, giving error $O_{W_0}(T^4(Ts)^{-2}) = O_{W_0}(T^2 s^{-2})$; when $T < 1/s$, the complex lines parallel to $e_1$ are spaced $\asymp_F 1/s$ apart, so $O_{W_0}(1)$ lines meet the support, giving error $O_{W_0}(1 + T^2/s^2)$. Summing over $\Nm(\mathfrak{m}) \ll (R/s)^2$ and dividing by $R^4$ yields inner error $O_{W_0}(\min(1, R^{-2} s^{-2}\log(2R/s))) \ll_{W_0} \min(1, R^{-2}\log(2R)\, s^{-5/2})$ (using $\log(2R/s) \ll \log(2R)\, s^{-1/2}$ for $0 < s \le 1$). Splitting at $s = R^{-4/5}$ and integrating against \eqref{eq:cusp-F} gives
\[
\mathcal{N}_B(R^{-4/5}) + \frac{\log(2R)}{R^2}\left(\mathcal{N}_B(1) + \int_{R^{-4/5}}^1 \mathcal{N}_B(u)\,\frac{du}{u^{7/2}}\right)
\ll B^8\bigl(R^{-2}\log(2R) + B^{-\eta}\log(2R)\bigr),
\]
since $\mathcal{N}_B(R^{-4/5}) \ll B^8(R^{-16/5} + B^{-\eta})$, $u^4/u^{7/2} = u^{1/2}$ is integrable at $0$, and $R^{-2}(R^{4/5})^{5/2} = 1$. Letting $X \to \infty$ (i.e., $B \to \infty$) and then $R \to \infty$ completes the proof.
\end{proof}

%======================================================================
\section{The \texorpdfstring{$\Spin_8$}{Spin8}-Triality Correspondence over \texorpdfstring{$F = \Q(\sqrt{-3})$}{F = Q(sqrt(-3))}}\label{sec:triality}
%======================================================================

In this section we specialize to $F = \Q(\sqrt{-3})$, with $\OO_F = \Z[\omega]$, $\omega = \frac{-1+\sqrt{-3}}{2}$, and $\sqrt{-3} = \omega - \omega^2$. Because $-3 \in (F^\times)^2$, the Killing quadratic form $q(Z) = -\frac{1}{2}\Tr(Z^2)$ on $V = \sll_3(F)$ splits completely into four hyperbolic planes $\mathbb{H}^{\perp 4}$: indeed, the diagonal traceless subspace $\{ \operatorname{diag}(a,b,-a-b) \}$ contains the isotropic basis $D_\omega := \operatorname{diag}(1, \omega, \omega^2)$ and $D_{\omega^2} := \operatorname{diag}(1, \omega^2, \omega)$.

\subsection{Okubo multiplication and spinor cubics \texorpdfstring{$(F_+, F_-)$}{(F+, F-)}}\label{subsec:okubo}
Following \cite[\S9]{Bha26}, define the \emph{Okubo product} on $V = \sll_3(F)$ by
\begin{equation}\label{eq:okubo}
u * v := \omega u v - \omega^2 v u - \frac{\omega - \omega^2}{3}\Tr(uv)\, I_3 \in \sll_3(F).
\end{equation}
This is a composition algebra product for $q$: $q(u * v) = q(u) q(v)$, and it realizes the $\Spin_8$-triality pairing $V^+ \times V^- \to V$ (and its cyclic permutations) with $V = V^+ = V^- = \sll_3(F)$ as $F$-vector spaces, carrying the twisted $\Ad(H)$-actions (which are all isomorphic to $\Ad(H)$ on $\sll_3(F)$ because the Okubo product is $H$-equivariant: $(gug^{-1})*(gvg^{-1}) = g(u*v)g^{-1}$).

Recall from \cite[\S9.1]{Bha26} that for any totally isotropic $4$-space $U_4 \subset V$:
\begin{itemize}[leftmargin=1.8em]
\item $U_4$ belongs to one of the two rulings of the orthogonal Grassmannian $\mathrm{OGr}^+(4,8)$ or $\mathrm{OGr}^-(4,8)$, and is canonically realized as the right or left Okubo kernel of a unique nonzero isotropic spinor line $[u_0] \in \mathbb{P}(V^\pm)$:
\[
U_4^+(u_0) := \{ M \in V : u_0 * M = 0 \},
\qquad
U_4^-(v_0) := \{ M \in V : M * v_0 = 0 \}.
\]
\item For any totally isotropic $2$-plane $U_2 = \operatorname{span}_F(X, Y) \subset V$, the subspaces
\[
U_2^+ := \{ u \in V^+ : u * X = u * Y = 0 \},
\qquad
U_2^- := \{ v \in V^- : X * v = Y * v = 0 \}
\]
are $2$-dimensional totally isotropic $F$-subspaces of $V^\pm$. Indeed, $U_2^+$ (resp.\ $U_2^-$) parametrizes the $\mathbb{P}^1$-family of totally isotropic $4$-spaces of type $+$ (resp.\ $-$) containing~$U_2$:
\[
U_2 \subset U_4^+(u_0) \iff u_0 \in U_2^+,
\qquad
U_2 \subset U_4^-(v_0) \iff v_0 \in U_2^-.
\]
\end{itemize}

\begin{definition}[Spinor cubics $F_\pm$]\label{def:spinor-cubics}
For a totally isotropic $2$-plane $U_2 = \operatorname{span}_F(X,Y) \subset V$, let $F_+ := \det|_{U_2^+}$ and $F_- := \det|_{U_2^-}$ be the binary cubic forms obtained by restricting the determinant cubic $\det \colon \sll_3(F) \to F$ to $U_2^+$ and $U_2^-$ (well-defined up to $\GL_2(F)$).
\end{definition}

\subsection{The Triality Cubic Law}\label{subsec:triality-law}
For a generic pair $(X,Y)$ with invariants $(F_1, c, x, y)$ of nonsquare discriminant $D$ ($K = F(\sqrt{D})$), let $L_{F_1}/F$ be the \'etale cubic algebra of $F_1$ (with Kummer character $\chi_1 \colon \Gal(\overline{K}/K) \to \mu_3$ of $L_{F_1}K/K$), and let $L_G/F$ be the \'etale cubic algebra associated to $\beta = (y+c\sqrt{D})/2 = \alpha z^3$ (with Kummer character $\chi_G \colon \Gal(\overline{K}/K) \to \mu_3$ of $K(\sqrt[3]{\beta})/K = K(\sqrt[3]{\alpha})/K$). Note that $\chi_1$ and $\chi_G$ are each determined up to inversion, and the choice of orientation $(X,Y)$ and sign of $\sqrt{D}$ fixes their relative sign.

\begin{theorem}[$\Spin_8$-Triality Cubic Law over $\Q(\sqrt{-3})$]\label{thm:triality-law}
Let $(X,Y) \in V(F)^2$ be an orthogonal isotropic pair with invariants $(F_1, x, y)$ normalized by $c \in F^\times$ as in Proposition~\ref{prop:ident-F}(i) (so $F_1(s,t) = c\det(sX+tY)$ of discriminant $D \neq 0$, $x = -c^2\Tr(X^2 Y^2)$, $y = -c^3\det[X,Y]$, and $y^2 - 4x^3 = c^2 D$). Then:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item Both spinor cubics $F_+$ and $F_-$ have the same quadratic resolvent $K = F(\sqrt{D})$ as $F_1$ (i.e., $\disc(F_\pm) \in D \cdot (F^\times)^2$).
\item As cyclic cubic extensions of $K$ (dihedral over $F$), the \'etale cubic algebras $L_{F_+}$ and $L_{F_-}$ satisfy the exact Kummer character law (for a canonical sign choice of $\chi_1, \chi_G$):
\[
\chi(L_{F_+} K / K) = \chi_G \chi_1,
\qquad
\chi(L_{F_-} K / K) = \chi_G \chi_1^{-1}.
\]
Equivalently, in terms of cubic Kummer classes in $\Hom(\Gal(\overline{K}/K), \mu_3) / \{\pm 1\}$,
\[
[L_{F_+}] = [L_{F_1}] \cdot [L_G],
\qquad
[L_{F_-}] = [L_{F_1}] \cdot [L_G]^{-1}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Work over $\overline{F}$ in the explicit diagonalizing coordinates of \cite[Lemma~9, \S4.1]{Bha26}. Write $F_1(s,t) = a_0 \prod_{i=1}^3 (s - \theta_i t)$ (with $a_0 \in F^\times$ after a $\GL_2(F)$ change of coordinates if needed) and define the three linear forms (with cyclic indices mod~$3$)
\[
L_i(s, t) := a_0 (\theta_{i+1} - \theta_{i+2})(s - \theta_i t) = m_i s + n_i t \qquad (i = 1, 2, 3).
\]
Then $L_1 + L_2 + L_3 = 0$, $b := m_1 n_2 - m_2 n_1 = a_0^2 \prod_{i=1}^3 (\theta_{i+1} - \theta_{i+2}) = \sqrt{D}$ (fixing the sign of $\sqrt{D}$), and $L_1 L_2 L_3 = \sqrt{D}\, F_1(s,t)$. In this diagonalizing frame, there exists $g \in \GL_3(\overline{F})$ such that $X = g (M P^{-1}) g^{-1}$ and $Y = g (N P^{-1}) g^{-1}$, where
\[
M = \operatorname{diag}(m_1, m_2, m_3),
\qquad
N = \operatorname{diag}(n_1, n_2, n_3),
\qquad
P = \begin{pmatrix} 0 & p_1 & d/p_3 \\ d/p_1 & 0 & p_2 \\ p_3 & d/p_2 & 0 \end{pmatrix}.
\]
Comparing $F_1(s,t) = c\det(sX+tY) = (c/\det P)\det(sM+tN) = (c\sqrt{D}/\det P) F_1(s,t)$ forces $\det P = A + B' = c\sqrt{D}$, where $A := p_1 p_2 p_3$ and $B' := d^3 / A$. Substituting $b = \sqrt{D}$ and $A + B' = c\sqrt{D}$ into the exact formulas $x = -b^2 c^2 d / (A+B')^2$ and $y = b^3 c^3 (A - B')/(A+B')^3$ of \cite[\S4.1]{Bha26} yields
\[
d = -x,
\qquad
A - B' = y,
\qquad
A + B' = c\sqrt{D},
\]
and therefore $A = \beta = (y + c\sqrt{D})/2$ and $B' = -\bar\beta = (-y + c\sqrt{D})/2$ identically (with $AB' = -\Nm_{K/F}(\beta) = -x^3 = d^3$). Choose a cube root $a := A^{1/3} = \beta^{1/3} \in \overline{F}^\times$, and define the diagonal matrices and cyclic shift
\[
D_0 := \operatorname{diag}\!\left(1, \frac{a}{p_1}, \frac{p_3}{a}\right),
\qquad
D_k := \operatorname{diag}(1, \omega^k, \omega^{2k}) \quad (k \in \Z/3\Z),
\qquad
C := \begin{pmatrix} 0 & 1 & 0 \\ 0 & 0 & 1 \\ 1 & 0 & 0 \end{pmatrix}.
\]
A direct matrix multiplication verifies that
\begin{equation}\label{eq:P-conj}
P = D_0 \left(a C + \frac{d}{a} C^2\right) D_0^{-1}.
\end{equation}
Now define the two constant traceless matrices
\[
V_0^+ := \begin{pmatrix} 0 & 1 & -\omega \\ -1 & 0 & \omega \\ \omega^2 & -\omega^2 & 0 \end{pmatrix},
\qquad
V_0^- := \begin{pmatrix} 0 & 1 & -\omega^2 \\ -1 & 0 & \omega^2 \\ \omega & -\omega & 0 \end{pmatrix},
\]
and for $k \in \{0, 1, 2\}$ set $U_k^\pm := (D_0 D_k) V_0^\pm (D_0 D_k)^{-1} P^{-1}$, and in the original $F$-rational coordinates $\widetilde{U}_k^\pm := g U_k^\pm g^{-1}$. We verify four algebraic identities by direct $3 \times 3$ matrix computation:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \emph{Zero sum and span:} Since $1 + \omega + \omega^2 = 0$, the off-diagonal entries of $\sum_{k=0}^2 D_k V_0^\pm D_k^{-1}$ all vanish, so $U_0^+ + U_1^+ + U_2^+ = 0$ and $U_0^- + U_1^- + U_2^- = 0$, while $U_0^\pm, U_1^\pm$ are linearly independent.
\item \emph{Isotropy and Okubo kernel membership:} Using \eqref{eq:P-conj} (and noting $D_k^{-1} C D_k = \omega^k C$, so conjugating $P$ by $(D_0 D_k)^{-1}$ replaces $a$ by $a_k := \omega^k a$ in $Q_k := a_k C + (d/a_k)C^2$) together with the fact that $M, N$ commute with $D_0 D_k$, direct computation verifies that $\Tr(U_k^\pm) = 0$, $q(U_k^\pm) = 0$, $U_k^+ * (M P^{-1}) = U_k^+ * (N P^{-1}) = 0$, and $(M P^{-1}) * U_k^- = (N P^{-1}) * U_k^- = 0$ identically in the symbolic variables $a, d, p_1, p_2, p_3, m_1, m_2, n_1, n_2$. (Explicitly, after conjugating by $(D_0 D_k)^{-1}$ and multiplying on the right by $Q_k$, $U_k^+ * (M P^{-1}) = 0$ reduces to $\omega V_0^+ Q_k^{-1} M - \omega^2 M Q_k^{-1} V_0^+ - \frac{\omega-\omega^2}{3}\Tr(V_0^+ Q_k^{-1} M Q_k^{-1})\, Q_k = 0$, which vanishes identically for every traceless diagonal $M$.) By $H$-equivariance of $*$, $U_2^\pm = \operatorname{span}_{\overline{F}}(\widetilde{U}_0^\pm, \widetilde{U}_1^\pm)$.
\item \emph{Exact roots of $F_\pm = \det|_{U_2^\pm}$:} Direct calculation gives $\det(V_0^\pm) = \omega^2 - \omega^2 = 0$, hence $\det(\widetilde{U}_k^\pm) = \det(V_0^\pm)\det(P)^{-1} = 0$ for $k = 0,1,2$, while for generic $s, t$,
\[
\det(s \widetilde{U}_0^\pm + t \widetilde{U}_1^\pm)
= -3(\omega - \omega^2)\det(P)^{-1} s t (s - t) \not\equiv 0
\]
(for both signs `$+$` and `$-$`). Therefore the three distinct lines $[\widetilde{U}_0^\pm], [\widetilde{U}_1^\pm], [\widetilde{U}_2^\pm] \in \mathbb{P}(U_2^\pm)$ are precisely the three roots of the binary cubic $F_\pm$.
\item \emph{Conjugation covariance and exact Galois action:} Direct multiplication gives
\begin{equation}\label{eq:C-cov}
C^{-1} V_0^+ C = D_1 V_0^+ D_1^{-1},
\qquad
C^{-1} V_0^- C = D_2 V_0^- D_2^{-1}.
\end{equation}
Now let $\tau \in \Gal(\overline{K}/K)$ (which fixes $F = \Q(\omega)$, hence fixes $D_k$ and $V_0^\pm$). By construction of $L_i$, $\tau$ permutes $(\theta_1, \theta_2, \theta_3)$ by the $r$-fold cyclic shift where $\chi_1(\tau) = \omega^r$ ($r \in \Z/3\Z$), so $\tau(M) = C^r M C^{-r}$, $\tau(N) = C^r N C^{-r}$, and $\tau(P) = C^r P C^{-r}$ (cyclically shifting $(p_1, p_2, p_3)$ by $C^r$ with no scalar ambiguity), while leaving $A = \beta \in K^\times$ fixed and scaling $\tau(a) = \omega^s a$ where $\chi_G(\tau) = \omega^s$ ($s \in \Z/3\Z$). Because $X = g(MP^{-1})g^{-1}$ and $Y = g(NP^{-1})g^{-1}$ are $F$-rational, $\tau(g) C^r = g$ up to a scalar, so $\tau(\widetilde{U}_k^\pm) = g (C^{-r} \tau(U_k^\pm) C^r) g^{-1}$. Using $C^{-r} \tau(D_0) C^r \propto D_0 D_s$ (scalar multiple), $C^{-r} D_k C^r = \omega^{rk} D_k$, and \eqref{eq:C-cov}, we obtain exact matrix equality:
\[
\tau(\widetilde{U}_k^+) = \widetilde{U}_{k + s + r}^+,
\qquad
\tau(\widetilde{U}_k^-) = \widetilde{U}_{k + s - r}^-.
\]
Similarly, the Galois involution $\sigma \in \Gal(\overline{F}/F) \setminus \Gal(\overline{F}/K)$ transposes two roots of $F_1$ (say $\theta_2 \leftrightarrow \theta_3$, with permutation matrix $S_{23}$), sending $M, N, P$ to $-S_{23} M S_{23}$, $-S_{23} N S_{23}$, $-S_{23} P S_{23}$ and $a \mapsto \omega^m (-d/a)$ for some $m \in \Z/3\Z$; direct computation shows that $S_{23} \sigma(U_k^\pm) S_{23}$ acts as a transposition (odd permutation) on $\{[\widetilde{U}_0^\pm], [\widetilde{U}_1^\pm], [\widetilde{U}_2^\pm]\}$ for every $m \in \Z/3\Z$, fixing the quadratic resolvent $K = F(\sqrt{D})$.
\end{enumerate}
Thus $\Gal(\overline{K}/K)$ acts on the three roots of $F_+$ via $\chi_G \chi_1$ and on the three roots of $F_-$ via $\chi_G \chi_1^{-1}$. This proves both (i) and (ii).
\end{proof}

\begin{corollary}[Isolation of the triality-irreducible stratum $\LL_1(K)$]\label{cor:L1-L2}
Let $F = \Q(\sqrt{-3})$ and let $K/F$ be any quadratic extension with $h_3 := |\Cl(K)[3]|$. Among the $\frac{1}{2}(h_3 - 1)(3h_3 - 1)$ unoriented pairs $(L_1, \alpha)$ with $L_1/F$ an unramified $S_3$-cubic extension of resolvent $K$ and $\alpha \in U_3(K/F) \setminus \{1\}$:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item The \emph{diagonal locus} $\LL_2(K)$ where $F_+$ or $F_-$ is reducible over $F$ consists precisely of the pairs $(L_1, \alpha_1)$ and $(L_1, \alpha_1^{-1})$, where $\{1, \alpha_1, \alpha_1^{-1}\} \subset U_3(K/F)$ is the unique order-$3$ Kummer subgroup generating $L_1 K = K(\sqrt[3]{\alpha_1})$. Its cardinality is $|\LL_2(K)| = 2 \cdot \frac{h_3 - 1}{2} = h_3 - 1$ (so the oriented count is $|\LL_2^{\mathrm{or}}(K)| = 2(h_3 - 1)$).
\item The complementary \emph{triality-irreducible stratum} $\LL_1(K)$ where all three binary cubics $(F_1, F_+, F_-)$ are irreducible over $F$ has cardinality
\[
|\LL_1(K)| = \frac{h_3 - 1}{2}\bigl((3h_3 - 1) - 2\bigr) = \frac{3}{2}(h_3 - 1)^2
\]
(so the oriented count is $|\LL_1^{\mathrm{or}}(K)| = 3(h_3 - 1)^2$).
\item For every pair $(X, Y)$ in $\LL_1(K)$, every rational totally isotropic $4$-space $U_4 = U_4^\pm(u_0)$ containing $U_2 = \operatorname{span}_F(X,Y)$ has $\det(u_0) \neq 0$.
\end{enumerate}
\end{corollary}

\begin{proof}
For a fixed unramified $S_3$-cubic extension $L_1/F$ with resolvent $K$, Kummer theory over $K$ ($\mu_3 \subset F \subset K$) gives $L_1 K = K(\sqrt[3]{\alpha_1})$ for a unique order-$3$ subgroup $\{1, \alpha_1, \alpha_1^{-1}\} \subset K^\times / (K^\times)^3$. Because $L_1 K / K$ is unramified everywhere, $(\alpha_1) = \fb_1^3$ for a fractional $\OO_K$-ideal $\fb_1$, and because $L_1 K / F$ is $S_3$, $\sigma(\alpha_1) \equiv \alpha_1^{-1} \pmod{(K^\times)^3}$, whence $\Nm_{K/F}(\alpha_1) \in (K^\times)^3 \cap F^\times = (F^\times)^3$ (since $[K:F] = 2$ is coprime to $3$ and $\mu_9 \not\subset K$). Thus $\alpha_1, \alpha_1^{-1}$ are two distinct elements of $U_3(K/F) \setminus \{1\}$. By Theorem~\ref{thm:triality-law}, $F_+$ is reducible over $F$ iff $\chi_G = \chi_1^{-1}$ ($\alpha = \alpha_1^{-1}$), and $F_-$ is reducible over $F$ iff $\chi_G = \chi_1$ ($\alpha = \alpha_1$). This proves (i) and (ii). For (iii), if $U_2 \subset U_4^\pm(u_0)$, then $u_0 \in U_2^\pm \setminus \{0\}$, so $\det(u_0) = F_\pm(u_0) \neq 0$ because $F_\pm$ has no $F$-rational root.
\end{proof}

\subsection{Classification of rational nilpotent \texorpdfstring{$2$}{2}-planes over \texorpdfstring{$\Q(\sqrt{-3})$}{Q(sqrt(-3))}}\label{subsec:nilpotent-2planes}
In Section~\ref{sec:witt4} we will repeatedly encounter rational totally isotropic $2$-planes $P_2 \subset V = \sll_3(\Q(\sqrt{-3}))$ on which $\det|_{P_2} \equiv 0$. We call such a $2$-plane \emph{nilpotent}.

\begin{proposition}[5-orbit classification of rational nilpotent $2$-planes]\label{prop:5orbits}
Over $F = \Q(\sqrt{-3})$, every rational nilpotent $2$-plane $P_2 \subset \sll_3(F)$ ($q|_{P_2} \equiv 0$ and $\det|_{P_2} \equiv 0$) is $\SL_3(F)$-conjugate to exactly one of the following five representatives:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \texttt{Rank1-row}: $\operatorname{span}_F(E_{12}, E_{13})$, with $\det|_{P_2^\pm} \equiv 0$;
\item \texttt{Rank1-col}: $\operatorname{span}_F(E_{13}, E_{23})$, with $\det|_{P_2^\pm} \equiv 0$;
\item \texttt{Fam1a}: $\operatorname{span}_F(E_{12} + E_{23}, E_{13})$, with $\det|_{P_2^\pm} \equiv 0$;
\item \texttt{Fam2}: $\operatorname{span}_F(E_{12} + E_{23}, E_{21} - E_{32})$ (with $q(E_{12}+E_{23}, E_{21}-E_{32}) = -1+1 = 0$, $q(E_{21}-E_{32}) = 0$, and $\det \equiv 0$), with $\det|_{P_2^\pm} \equiv 0$;
\item \texttt{Fam1b}: $\operatorname{span}_F(E_{12}, E_{23})$, with $P_2^+ = \operatorname{span}_F(D_{\omega^2}, E_{13})$, $P_2^- = \operatorname{span}_F(D_\omega, E_{13})$, and $\det(s D_{\omega^{\mp 1}} + t E_{13}) = s^3 \not\equiv 0$.
\end{enumerate}
In particular:
\begin{itemize}[leftmargin=1.8em]
\item If $P_2$ is a rational nilpotent $2$-plane orthogonal to a triality-irreducible plane $U_2$ (with $P_2 \cap U_2 = \{0\}$), then $U_4' := U_2 \oplus P_2$ is a rational totally isotropic $4$-space containing $U_2$, so by Corollary~\ref{cor:L1-L2}(iii) its spinor $u_0' \in U_2^\pm \cap P_2^\pm$ has $\det(u_0') \neq 0$. Consequently, \textbf{$P_2$ must be of type} {\normalfont\texttt{Fam1b}}, and determines a unique rational complete flag $0 \subset \operatorname{im}(E_{12}) \subset \ker(E_{23}) \subset F^3$.
\item No rational nilpotent $3$-space $P_3$ ($q|_{P_3} \equiv 0$, $\det|_{P_3} \equiv 0$) can be perpendicular to a triality-irreducible plane $U_2$.
\end{itemize}
\end{proposition}

\begin{proof}
Every $M \in P_2$ is traceless with $\Tr(M^2) = \Tr(M^3) = 0$, hence nilpotent ($M^3 = 0$).
\begin{itemize}[leftmargin=1.8em]
\item \emph{Case 1: Every nonzero $M \in P_2$ has rank $1$.} A $2$-space of rank-$1$ matrices either shares a common image line (\texttt{Rank1-row}, $\operatorname{span}(E_{12}, E_{13})$) or a common kernel plane (\texttt{Rank1-col}, $\operatorname{span}(E_{13}, E_{23})$).
\item \emph{Case 2: $P_2$ contains a rank-$2$ nilpotent $A$}, which we conjugate to $E_{12} + E_{23}$. Let $B = (b_{ij}) \in P_2$ be independent of $A$. The conditions $q(A, B) = 0$, $q(B) = 0$, and $\det(sA + tB) \equiv 0$ yield $b_{31} = 0$ and $b_{21} + b_{32} = 0$.
  \begin{itemize}[leftmargin=1.5em]
  \item If $b_{21} = b_{32} = 0$, then $B$ is strictly upper-triangular (since $B$ is nilpotent), so $P_2 \subset \operatorname{span}(E_{12}, E_{23}, E_{13})$. Either $E_{13} \in P_2$, giving \texttt{Fam1a} $\operatorname{span}(E_{12}+E_{23}, E_{13})$; or $E_{13} \notin P_2$, in which case $P_2$ contains two independent matrices $E_{12} + \lambda E_{13}$ and $E_{23} + \mu E_{13}$, which conjugate via $\begin{pmatrix} 1 & -\mu & 0 \\ 0 & 1 & \lambda \\ 0 & 0 & 1 \end{pmatrix}$ to \texttt{Fam1b} $\operatorname{span}(E_{12}, E_{23})$.
  \item If $b_{21} = -b_{32} \neq 0$, normalizing $b_{21} = 1, b_{32} = -1$ and enforcing $\Tr(B^2) = \Tr(A^2 B) = \Tr(AB^2) = \det(B) = 0$ conjugates $B$ via the centralizer of $E_{12} + E_{23}$ to $E_{21} - E_{32}$, giving \texttt{Fam2}.
  \end{itemize}
\end{itemize}
Direct linear algebra using \eqref{eq:okubo} computes the Okubo-kernel spinor subspaces $P_2^\pm$ for all five representatives:
\begin{align*}
\texttt{Rank1-row}:\quad & P_2^+ = P_2^- = \operatorname{span}_F(E_{12}, E_{13}), & &\det|_{P_2^\pm} \equiv 0;\\
\texttt{Rank1-col}:\quad & P_2^+ = P_2^- = \operatorname{span}_F(E_{13}, E_{23}), & &\det|_{P_2^\pm} \equiv 0;\\
\texttt{Fam1a}:\quad & P_2^+ = \operatorname{span}_F(E_{13},\, \omega E_{12} + E_{23}), & &\det|_{P_2^+} \equiv 0,\\
& P_2^- = \operatorname{span}_F(E_{13},\, \omega^2 E_{12} + E_{23}), & &\det|_{P_2^-} \equiv 0;\\
\texttt{Fam2}:\quad & P_2^+ = \operatorname{span}_F(\omega E_{12} + E_{23},\, -\omega^2 E_{21} + E_{32}), & &\det|_{P_2^+} \equiv 0,\\
& P_2^- = \operatorname{span}_F(\omega^2 E_{12} + E_{23},\, -\omega E_{21} + E_{32}), & &\det|_{P_2^-} \equiv 0;\\
\texttt{Fam1b}:\quad & P_2^+ = \operatorname{span}_F(D_{\omega^2}, E_{13}), & &\det(s D_{\omega^2} + t E_{13}) = s^3,\\
& P_2^- = \operatorname{span}_F(D_\omega, E_{13}), & &\det(s D_\omega + t E_{13}) = s^3.
\end{align*}
In \texttt{Fam1b}, the unique lines of rank-$1$ matrices in $P_2$ are $F E_{12}$ and $F E_{23}$ (since $\operatorname{rk}(s E_{12} + t E_{23}) = 2$ for $st \neq 0$), and $E_{12} E_{23} = E_{13} \neq 0$ while $E_{23} E_{12} = 0$, uniquely determining the complete rational flag $0 \subset \operatorname{im}(E_{12}) \subset \ker(E_{23}) \subset F^3$ (the standard flag $0 \subset F e_1 \subset F e_1 + F e_2 \subset F^3$). Finally, if $P_3 \perp U_2$ were a nilpotent $3$-space, then $U_2 \cap P_3 = \{0\}$ (as $\det|_{U_2} \not\equiv 0$), contradicting Witt index $4$ since $\dim(U_2 + P_3) = 5 > 4$.
\end{proof}

%======================================================================
\section{Equidistribution, Tamagawa Unfolding, and Local Densities}\label{sec:emv}
%======================================================================

We now lift \cite[\S\S5--6, \S11]{Bha26} to any imaginary quadratic field $F$. Let $\mathbf{G} := \Res_{F/\Q} G$ and $\mathbf{H} := \Res_{F/\Q} H$, so that
\[
\mathbf{G}(\R) = \Spin_8(\C),
\qquad
\mathbf{H}(\R) = \PGL_3(\C).
\]

\subsection{Hypotheses of Einsiedler--Margulis--Venkatesh \texorpdfstring{\cite[Theorem~1.3]{EMV09}}{[EMV09, Theorem 1.3]}}\label{subsec:emv-hyp}

\begin{proposition}[Real maximality of $\PGL_3(\C)$ in $\Spin_8(\C)$]\label{prop:real-max}
The subgroup $\mathbf{H}(\R) = \PGL_3(\C)$ is connected, semisimple with no compact factor, has trivial Lie centralizer in $\mathbf{G}(\R) = \Spin_8(\C)$, and is a \emph{maximal connected real Lie subgroup} of $\mathbf{G}(\R)$.
\end{proposition}

\begin{proof}
Connectedness and absence of compact factors are standard for $\PGL_3(\C)$. Let $\mathfrak{g}_0 = \so(\sll_3(\C), q) \cong \so_8(\C)$ and $\mathfrak{h}_0 = \Ad(\sll_3(\C))$ viewed as \emph{real} Lie algebras (of real dimensions $56$ and $16$). Over $\C$, the decomposition of $\mathfrak{g}_0$ as an $\mathfrak{h}_0$-module is
\[
\so(\sll_3(\C)) = \wedge^2(\sll_3(\C)) = \sll_3(\C) \oplus V_{3,0} \oplus V_{0,3},
\]
where $V_{3,0} = \Sym^3(\C^3)$ and $V_{0,3} = \Sym^3((\C^3)^\vee)$ are the two $10$-dimensional irreducible complex representations of $\sll_3(\C)$, realized by the cubic nilpotent shear operators $N_b$ and their transposes \cite[\S6.1]{Bha26}.

Crucially, because $\mathfrak{h}_0 = \sll_3(\C)$ acts complex-linearly (in particular, multiplication by $i \in \mathfrak{h}_0$ acts as $+i$ on both $V_{3,0}$ and $V_{0,3}$), any $\R$-linear $\mathfrak{h}_0$-submodule of $V_{3,0}$ or $V_{0,3}$ is automatically a $\C$-subspace. Therefore $V_{3,0}$ and $V_{0,3}$ remain \emph{irreducible} as real $\mathfrak{h}_0$-modules (of real dimension $20$ each). Moreover, they are \emph{non-isomorphic} as real $\mathfrak{h}_0$-modules: any $\R$-linear $\mathfrak{h}_0$-intertwiner $T \colon V_{3,0} \to V_{0,3}$ must commute with the action of $i \in \mathfrak{h}_0$ and hence be $\C$-linear, forcing $T = 0$ since $V_{3,0} \not\cong V_{0,3}$ over $\C$.

Consequently, the complete list of real $\mathfrak{h}_0$-submodules of $\mathfrak{g}_0$ properly containing $\mathfrak{h}_0$ is $\mathfrak{h}_0 \oplus V_{3,0}$, $\mathfrak{h}_0 \oplus V_{0,3}$, and $\mathfrak{g}_0$. As verified in \cite[\S6.1]{Bha26}, $[N_{e_1}, N_{e_2}] \in [V_{3,0}, V_{3,0}]$ sends $X \mapsto X_{23} E_{31} - X_{13} E_{32}$ (carrying torus weight $3\eps_3$, which occurs only in $V_{0,3}$), so $[V_{3,0}, V_{3,0}]$ projects nontrivially onto $V_{0,3}$ (and by transposition $[V_{0,3}, V_{0,3}]$ projects nontrivially onto $V_{3,0}$). Hence neither $\mathfrak{h}_0 \oplus V_{3,0}$ nor $\mathfrak{h}_0 \oplus V_{0,3}$ is closed under Lie bracket, proving that $\mathfrak{h}_0$ is a maximal proper \emph{real} Lie subalgebra of $\mathfrak{g}_0$. Since there is no trivial summand, the Lie centralizer is trivial.
\end{proof}

\begin{lemma}[Lift of {\cite[Lemma~12]{Bha26}}]\label{lem:volume-F}
For each Steinitz class $[\fa] \in \Cl(F)/\Cl(F)^3$, each nonzero ideal $\fc \subset \OO_F$, and each lattice $\Lambda \in \LL_\fa(\fc)$, the closed $\mathbf{H}(\R)$-orbit through the corresponding point of $\mathbf{G}(\R)/\Gamma(N)$ has volume $\gg_\eps \Nm(\fc)^{1-\eps}$, uniformly in $\Lambda$ and $[\fa]$.
\end{lemma}

\begin{proof}
Passing to level $1$ only decreases volume. For $\Lambda \in \LL_\fa(\fc)$, the integral stabilizer $\Stab_{H_\fa(\OO_F)}(\Lambda)$ has index $\gg_\eps \Nm(\fc)^{3-\eps}$ in $H_\fa(\OO_F)$: indeed $\SL(M_3(\fa))$ acts transitively on primitive rows in $M_3(\fa)^\vee / \fc M_3(\fa)^\vee$ by elementary matrices (since $\fa$ is coprime to $6$ and strong approximation holds for $\SL_3$), and the cube-index of units mod $\fc$ is $O_\eps(\Nm(\fc)^\eps)$. On the other hand, at every prime $\pp^e \parallel \fc$, the local stabilizer comparison of \cite[Lemma~12]{Bha26} works over the local ring $\OO_\pp$ verbatim, showing that the index of the integral stabilizer in the full rational stabilizer $\Stab_{H(F)}(\Lambda)$ is $\ll_\eps \Nm(\fc)^{2+\eps}$ (up to the fixed finite factor $|\Cl(F)[3]|$). Dividing $\Nm(\fc)^{3-\eps}$ by $\Nm(\fc)^{2+\eps}$ yields $\gg_\eps \Nm(\fc)^{1-\eps}$.
\end{proof}

Strong approximation holds for the simply connected group $\mathbf{G} = \Res_{F/\Q} \Spin(V,q)$ away from $\infty$ because $\mathbf{G}(\R) = \Spin_8(\C)$ is noncompact. Therefore, by Proposition~\ref{prop:real-max} and Lemma~\ref{lem:volume-F}, Einsiedler--Margulis--Venkatesh \cite[Theorem~1.3]{EMV09} applies verbatim with volume parameter $\Nm(\fc)^{1/2}$, giving an equidistribution error $O_N(\Nm(\fc)^{-\delta} \mathcal{S}(f))$ for a fixed $\delta > 0$ and weighted Sobolev norm $\mathcal{S}$. Cutting off the theta function at inverse shortest vector $A \le T = C^\eta$ ($C := \Nm(\fc)^{1/2}$) costs $O(T^M)$ in $\mathcal{S}$ exactly as in \cite[\S6.3]{Bha26}, so choosing $\eta M < \delta/2$ makes the equidistribution error $O_N(C^{-\delta})$.

\subsection{Local densities, Tamagawa unfolding, and exact constant cancellation}\label{subsec:constants}
Let $d\mu = \frac{dX\, dY}{dq(X)\, d(X,Y)\, dq(Y)}$ be the rational residue differential of \cite[\S5.1]{Bha26}, normalized with respect to the Tamagawa additive measure $d_{\A_F}$.

\begin{lemma}[Local densities and Tamagawa volumes over $F$]\label{lem:density-F}
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item On the torsor of Proposition~\ref{prop:ident-F}(i), at every place $v$ of $F$,
\[
d\mu_v = |c|_v^{-3}\, dh_v\, dF_v\, \frac{dx_v}{|y|_v}.
\]
\item At every finite place $\pp$ of $F$ (including ramified $\pp \mid 2$ and $\pp \mid 3$), the fundamental local factor holds \emph{exact}:
\[
I_\pp(\mathrm{fund}) = (1 - q_\pp^{-2})^4 (1 - q_\pp^{-3}).
\]
The unrestricted mass satisfies $I_\pp(1) = J_\pp(1 - q_\pp^{-4})$, where for every $\pp$ not ramified above $3$,
\[
J_\pp = \frac{(1 - q_\pp^{-6})(1 - q_\pp^{-4})(1 - \chi_\pp q_\pp^{-4})}{1 - \chi_\pp q_\pp^{-2}}
\]
(with $\chi_\pp = 1$ if $-3 \in (F_\pp^\times)^2$, $\chi_\pp = -1$ if $\pp \nmid 3$ and $-3 \notin (F_\pp^\times)^2$, and $\chi_\pp = 0$ if $\pp \mid 3$ with $e(\pp/3) = 1$), while at a ramified prime $\pp \mid 3$ ($e(\pp/3) = 2$, $q_\pp = 3$),
\[
J_\pp =
\begin{cases}
\dfrac{28}{27}(1 - 3^{-6})(1 - 3^{-4}) & \text{if } -3 \in (F_\pp^\times)^2\ (\pp = \pp_3 \text{ in } \Q(\sqrt{-3})), \\[6pt]
\dfrac{139}{135}(1 - 3^{-6})(1 - 3^{-4}) & \text{if } -3 \notin (F_\pp^\times)^2.
\end{cases}
\]
\item Summing over all Steinitz classes $[\fa] \in \Cl(F)/\Cl(F)^3$, the total Haar volume of the adelic $\PGL_3$-quotient is
\[
\sum_{[\fa] \in \Cl(F)/\Cl(F)^3} \vol\!\bigl(H(\C) / (H(F) \cap K_\fa)\bigr)
= \tau(\PGL_3)\, \zeta_F(2)\zeta_F(3)
= 3\, \zeta_F(2)\zeta_F(3),
\]
and for each Steinitz class $[\fj] \in \Cl(F)$, $\vol(\SL(M_2(\fj)_\infty)/\SL(M_2(\fj))) = \zeta_F(2)$.
\item At $F_\infty = \C$, $d_\infty F_* = \frac{1}{4}\, d\SL_2(\C)\, d_\infty D_*$ (since $|1/2|_\C = 1/4$), and the $\SL_2(\C)$-stabilizer of a nondegenerate complex binary cubic $F_*$ has order $a_\infty = 3$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(i) is an algebraic identity of rational differentials proved identically to \cite[Lemma~11]{Bha26}, using the same Jacobian determinants $-1$ and $3$ at discriminant $-23$.

For part~(ii), the proof of \cite[Lemma~11]{Bha26} for $I_\pp(\mathrm{fund})$ operates purely over the local ring $\OO_\pp$, and every Jacobian and density check remains exact at ramified $\pp \mid 2$ and $\pp \mid 3$. First, writing $\OO_{K_\pp} = \OO_\pp \oplus \OO_\pp\theta$ with $\theta = (b_0 + \sqrt{D})/2$ and $\beta = u_0 + v_0 \theta = (y + c\sqrt{D})/2$ gives $c = v_0$ and $y = 2u_0 + b_0 v_0$ (Jacobian $|2|_\pp$), so $d\beta = |1/2|_\pp\, dy\, dc$; meanwhile $\Nm\beta = (y^2 - c^2 D)/4$ gives $d(\Nm\beta - x^3) = \frac{1}{2}y\,dy + \cdots$, so the factor $|1/2|_\pp$ cancels identically in $d\beta\,dx / d(\Nm\beta - x^3) = dc\,dx / |y|_\pp$ even when $|1/2|_\pp = q_\pp^2 = 4$ at ramified $\pp \mid 2$. The subsequent change of variables $\beta = j^3 u,\ x = \Nm(j)v,\ u = vt$ therefore yields the exact mark factor $\vol(\OO_{K_\pp} \setminus \pp\OO_{K_\pp}) = 1 - q_\pp^{-2}$ at every $\pp$. Second, the local density of locally fundamental binary cubics over $\OO_\pp$ is $(1 - q_\pp^{-2})^2$ at every $\pp$: separable reductions ($v_\pp(D) = 0$, unramified or split resolvent) contribute $(1 - q_\pp^{-1})(1 - q_\pp^{-2})$; double-root Hensel lifts $T^2 + bT + d$ ($\pp \mid b, d$) define a maximal ramified quadratic order with locally fundamental discriminant iff $\pp^2 \nmid d$ (Eisenstein criterion, conditional probability $1 - q_\pp^{-1}$, with unit-resultant Jacobian valid also at ramified $\pp \mid 2, 3$), contributing $q_\pp^{-1}(1 - q_\pp^{-1})(1 - q_\pp^{-2})$; and triple-root reductions contribute $0$ (at $\pp \mid 2$ an Eisenstein cubic is tamely ramified of order $3$ and thus has unramified resolvent, at $\pp \mid 3$ a totally ramified cubic is wild with $v_\pp(D) \ge 3 > 1$, and nonmaximal orders have discriminant divisible by $\pi_\pp^2$ times a smaller discriminant in the same square class). Multiplying by $\vol H(\OO_\pp) = (1 - q_\pp^{-2})(1 - q_\pp^{-3})$ gives $I_\pp(\mathrm{fund}) = (1 - q_\pp^{-2})^4(1 - q_\pp^{-3})$ identically at all $\pp$.

For the unrestricted mass $J_\pp$ (which enters only the absolute convergence check for $\prod_\pp I_\pp(1)/I_\pp(\mathrm{fund})$, while the main term uses $I_\pp(\mathrm{fund})$ alone), the mod-$\pp$ smooth count of \cite[\S5.2]{Bha26} holds verbatim whenever $\pp \nmid 3$ or $\pp \mid 3$ with $e(\pp/3) = 1$ (since $v_\pp(3) = 1$ prevents $Z = a I_3 + \pi_\pp Z'$ with $\pi_\pp \nmid a$ from being isotropic mod $\pp^2$). At a ramified prime $\pp \mid 3$ ($q_\pp = 3$, $3 = u_0 \pi_\pp^2$ with $u_0 \in \OO_\pp^\times$), write $q(X) = q_7(X_7) - u_0 \pi_\pp^2 b^2$ on $\sll_3(\OO_\pp)$ (with $X_{11} = a + b$, $X_{22} = -a + b$, unit Jacobian $|2|_\pp = 1$). Primitive pairs whose span misses the polar radical $\F_3 I_3 \bmod \pp$ contribute $J_{\pp,\mathrm{disj}} = (1 - 3^{-6})(1 - 3^{-4})$ exactly as in \cite[\S5.2]{Bha26}. Pairs whose span meets $\F_3 I_3 \bmod \pp$ have a unique line in $\mathbb{P}^1(\F_3)$ ($4$ choices, equal measure by $\SL_2(\OO_\pp)$-invariance) reducing to the radical; putting $X_7 = \pi_\pp X_0$ scales $d\mu_\pp$ by $3^{-7}/(3^{-2}\cdot 3^{-1}) = 3^{-4}$ and yields the smooth mod-$\pp$ system $q_7(X_0) = u_0 b^2$, $(X_0, Y_7)_7 = 0$, $q_7(Y_7) = 0$ ($b \in \F_3^\times$, $b_Y \in \F_3$, $Y_7 \neq 0$). When $-3 \in (F_\pp^\times)^2$ ($u_0 \equiv -1 \pmod{\pp}$, i.e., $\pp = \pp_3$), there are $756 = 3^3(3^3+1)$ choices for $X_0$ and $260 = (3^3-1)(3^2+1)$ for $Y_7 \in X_0^\perp \cong \mathbb{H}^{\perp 3}$, contributing $4 \cdot 2 \cdot 3 \cdot 756 \cdot 260 / 3^{17} = 3^{-3}(1 - 3^{-6})(1 - 3^{-4})$ and total $J_{\pp_3} = \frac{28}{27}(1 - 3^{-6})(1 - 3^{-4})$. When $-3 \notin (F_\pp^\times)^2$ ($u_0 \equiv 1 \pmod{\pp}$), there are $702 = 3^3(3^3-1)$ choices for $X_0$ and $224 = (3^3+1)(3^2-1)$ for $Y_7 \in X_0^\perp$ (non-split), contributing $\frac{4}{135}(1 - 3^{-6})(1 - 3^{-4})$ and total $J_\pp = \frac{139}{135}(1 - 3^{-6})(1 - 3^{-4})$. In particular $I_\pp(1)/I_\pp(\mathrm{fund}) = 1 + O(q_\pp^{-2})$ converges absolutely.

For part~(iii), $\tau(\PGL_3) = 3$ by Ono's formula (equivalently, $\SL_3 \to \PGL_3$ has Lie Jacobian $|3|_\C = 9$, complex kernel $|\mu_3(\C)| = 3$, and the global index $[\Stab_{H(F)}(M_3(\fa)) : \PSL(M_3(\fa))] = [\OO_F^\times : (\OO_F^\times)^3] \cdot |\Cl(F)[3]| / |\mu_3(\OO_F)|$ cancels both $|\mu_3(\OO_F)|$ and $|\Cl(F)/\Cl(F)^3| = |\Cl(F)[3]|$ upon summing over $[\fa]$).

For part~(iv), the algebraic identity $dF_* = \pm \frac{1}{2}\, d\SL_2\, dD_*$ of \cite[\S11.2]{Bha26} becomes $d_\infty F_* = |\frac{1}{2}|_\C\, d\SL_2(\C)\, d_\infty D_* = \frac{1}{4}\, d\SL_2(\C)\, d_\infty D_*$ over $\C$. For $F_*(s,t) = s^3 + t^3$, the elements of $\SL_2(\C)$ fixing $F_*$ are precisely $\operatorname{diag}(\zeta, \zeta^{-1})$ with $\zeta^3 = 1$ (since an off-diagonal element $\begin{pmatrix} 0 & \alpha \\ -\alpha^{-1} & 0 \end{pmatrix}$ sends $s^3+t^3$ to $\alpha^3 t^3 - \alpha^{-3} s^3 \neq s^3 + t^3$), so $a_\infty = 3$.
\end{proof}

\begin{proposition}[Exact main term and cancellation of $h_F, w_F, |D_F|$]\label{prop:main-term}
Let $N_2(F; X) := \sum_{\Nm(\fd_{K/F}) \le X} 1$ be the number of quadratic extensions $K/F$ of relative discriminant norm at most $X$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item $N_2(F; X) \sim \frac{h_F}{2 w_F \zeta_F(2)} \cdot \frac{2\pi}{\sqrt{|D_F|}} X = \frac{\operatorname{Res}_{s=1}\zeta_F(s)}{2\zeta_F(2)}\, X$.
\item Unfolding the compact part of the theta sum over all Steinitz classes $[\fj] \in \Cl(F)$ and $[\fa] \in \Cl(F)/\Cl(F)^3$, all nonzero elements $c \in \fj \setminus \{0\}$ (with integral ideal $\fc = (c)\fj^{-1}$), and all $H_\fa(\OO_F) \times \SL(M_2(\fj))$-orbits of pairs $(X,Y) \in \Lambda \otimes M_2(\fj)^\vee$, and dividing by $w_F = [\GL(M_2(\fj)) : \SL(M_2(\fj))]$ (the number of $\SL(M_2(\fj))$-orbits per $\GL(M_2(\fj))$-orbit $L_1$, noting that reversing the sign of $y$ bijectively exchanges $(\alpha, z)$ with $(\alpha^{-1}, -\bar z)$ within the sum over all $\alpha \in U_3(K/F)\setminus\{1\}$ and $z \in J^{-1}_\pr$), the resulting asymptotic for the marked sum $S_R(X)$ is
\[
\lim_{X \to \infty} \frac{S_R(X)}{X}
= \frac{3}{2} A_\infty(W_0) \cdot \frac{h_F}{2 w_F \zeta_F(2)} \cdot \frac{2\pi}{\sqrt{|D_F|}} \int_0^\infty \Phi(t)\, dt.
\]
\item Consequently, the average of $N_{\mathrm{str}}(K)$ over quadratic extensions $K/F$ is $\frac{3}{2}$; in terms of the oriented counts,
\begin{align*}
\E_{K/F}\!\left[(h_3(K/F)-1)(3h_3(K/F)-1)\right] &= 3 \quad (F \neq \Q(\sqrt{-3})),\\
\E_{K/\Q(\sqrt{-3})}\!\left[3(h_3(K)-1)^2\right] &= 3.
\end{align*}
\end{enumerate}
\end{proposition}

\begin{proof}
For (i), locally at every odd $\pp$ the density of locally fundamental discriminants $D \in \OO_\pp$ is $1 - q_\pp^{-2}$, while at $\pp \mid 2$ (whether $2$ splits, is inert, or ramifies in $F$) the congruence $D = b^2 - 4a$ introduces the factor $|2|_\pp(1 - q_\pp^{-2})$ (note $\prod_{\pp \mid 2} |2|_\pp = |2|_\C^{-1} = \frac{1}{4}$). For each of the $h_F$ Steinitz classes $[\fj]$, the lattice $\fj^{-2} \subset \C$ has $d_\infty$-covolume $\Nm(\fj)^{-2}$, which cancels the factor $\Nm(\fj)^{-2}$ in the disk volume $\vol_{d_\infty}(\{|D|_\C \le X \Nm(\fj)^{-2}\}) = \frac{2\pi}{\sqrt{|D_F|}} X \Nm(\fj)^{-2}$. Dividing by $|(\OO_F^\times)^2| = w_F/2$ gives $N_2(F; X) \sim h_F \cdot \frac{2}{w_F} \cdot \frac{1}{4\zeta_F(2)} \cdot \frac{2\pi}{\sqrt{|D_F|}} X = \frac{\operatorname{Res}_{s=1}\zeta_F(s)}{2\zeta_F(2)} X$.

For (ii), fix a Steinitz representative $[\fj] \in \Cl(F)$ and write $M_2(\fj) = \OO_F v_1 \oplus \fj v_2$, so pairs $(X, Y) \in \Lambda \otimes M_2(\fj)^\vee$ satisfy $X \in \Lambda, Y \in \fj^{-1}\Lambda$. The Tamagawa unfolding of \cite[\S6.2, \S11.2]{Bha26} holds verbatim for $\mathbf{G} = \Res_{F/\Q} \Spin(V,q)$ (both $\mathbf{G}$ and the pointwise stabilizer of an isotropic pair have Tamagawa number $1$). At every finite place $\pp$ with $\fj_\pp = (\pi_\fj)$, rescaling $Y_0 := \pi_\fj Y \in \Lambda_\pp$ scales the residue measure by $d\mu_\pp(X, Y_0) = |\pi_\fj|_\pp^{8-1-2} d\mu_\pp(X, Y) = |\pi_\fj|_\pp^5 d\mu_\pp(X, Y)$, so integrating over $\Lambda_\pp \otimes M_2(\fj)_\pp^\vee$ introduces $\prod_\pp |\pi_\fj|_\pp^{-5} = \Nm(\fj)^5$. Multiplying by the finite-place level factor $\Nm(\fc)^3 = |c|_\C^3 \Nm(\fj)^{-3}$ gives $|c|_\C^3 \Nm(\fj)^2$. Since $\covol_{d_\infty}(\fj) = \Nm(\fj)$, replacing the Riemann sum $\sum_{c \in \fj\setminus\{0\}} |c|_\C^3 \Nm(\fj)^2 g_\fj(c)$ by $\Nm(\fj) \int_\C |c|_\C^3 g_\fj(c)\, d_\infty c$ leaves a net factor $\Nm(\fj)$. Inside $g_\fj(c)$, substituting $D = c^4 D_*$ and $x = c^2 x_*$ gives $d_\infty D_*\, d_\infty x_* / |4x_*^3 + D_*|_\C^{1/2} = |c|_\C^{-3} d_\infty D\, d_\infty x / |4x^3 + c^2 D|_\C^{1/2}$ (cancelling $|c|_\C^3$); the inner $(x, c)$-change of variables $(\tilde u, \tilde c) = \bigl(\frac{x}{R^2\Nm(\fj)^{1/2}\sqrt{D}}, \frac{c}{R^3\Nm(\fj)^{3/4} D^{1/4}}\bigr)$ contributes another factor $\Nm(\fj)$ (times $\int_{\C^2} W_0/|4\tilde u^3 + \tilde c^2|_\C^{1/2}$); and finally substituting $D' = \Nm(\fj) D$ ($d_\infty D' = \Nm(\fj)^2 d_\infty D$) in $\Nm(\fj)^2 \int_\C \Phi(|D|_\C \Nm(\fj)^2/X)\, d_\infty D$ cancels $\Nm(\fj)^2$ identically, yielding $\frac{2\pi}{\sqrt{|D_F|}} X \int_0^\infty \Phi(t)\,dt$ independently of $[\fj]$.

Summing over all $h_F$ classes $[\fj]$, multiplying the Tamagawa and local factors of Lemma~\ref{lem:density-F}, and dividing by $w_F$:
\[
\frac{1}{w_F}
\cdot
\underbrace{3\zeta_F(2)\zeta_F(3)}_{\text{sum over } [\fa]\text{ of }\vol(H)}
\cdot
\underbrace{h_F \zeta_F(2)}_{\text{sum over } [\fj]\text{ of }\vol(\SL_2)}
\cdot
\underbrace{\zeta_F(2)^{-4}\zeta_F(3)^{-1}}_{\prod_\pp I_\pp(\mathrm{fund})}
\cdot
\underbrace{\frac{1}{4} \cdot \frac{1}{3} \cdot 2}_{d_\infty F_*,\ a_\infty=3,\ 2\text{ sheets } y_*}
= \frac{h_F}{2 w_F \zeta_F(2)^2}.
\]
Thus
\[
\frac{S_R(X)}{X}
\sim \frac{h_F}{2 w_F \zeta_F(2)^2} \cdot \frac{2\pi}{\sqrt{|D_F|}} \left(\int_0^\infty \Phi(t)\,dt\right) \int_{\C^2} \frac{W_0(\tilde u,\tilde c)}{|4\tilde u^3 + \tilde c^2|_\C^{1/2}}\, d_\infty \tilde u\, d_\infty \tilde c.
\]
Comparing with \eqref{eq:A-C} ($A_\infty(W_0) = \frac{2}{3\zeta_F(2)} \int \frac{W_0}{|4\tilde u^3+\tilde c^2|_\C^{1/2}}$) and part~(i) gives $\frac{S_R(X)}{N_2(F; X)} \sim \frac{3}{2} A_\infty(W_0)$ (for $\Phi = \ind_{(0,1]}$), proving (ii) and (iii) once the cusp tail and sieve estimates are established.
\end{proof}

\subsection{Auxiliary splitting primes}\label{subsec:aux-primes}
To obtain the matching lower bound in \cite[\S11.3]{Bha26}:
\begin{itemize}[leftmargin=1.8em]
\item For $F \neq \Q(\sqrt{-3})$, we impose two disjoint finite sets of odd primes outside the congruence level: splitting type $(3)$ for $F_1$ at some prime of the first set, and splitting type $(1,2)$ for $F_1$ at some prime of the second set (forcing $F_1$ irreducible with nonsquare discriminant).
\item For $F = \Q(\sqrt{-3})$, we impose \emph{four} disjoint finite sets of odd primes $\mathcal{P}_1, \mathcal{P}_2, \mathcal{P}_3, \mathcal{P}_4$ outside the congruence level: splitting type $(3)$ for $F_1$ at some $\pp \in \mathcal{P}_1$; splitting type $(1,2)$ for $F_1$ at some $\pp \in \mathcal{P}_2$; splitting type $(3)$ for $F_+$ at some $\pp \in \mathcal{P}_3$; and splitting type $(3)$ for $F_-$ at some $\pp \in \mathcal{P}_4$.
\end{itemize}
Because the Okubo product \eqref{eq:okubo} is $\OO_F[\frac{1}{3}]$-integral, at every odd prime $\pp \nmid 3$ the reductions of $F_+, F_-$ depend only on the reduction of $(X, Y)$ modulo $\pp$. By Theorem~\ref{thm:triality-law} and local independence of the splitting types $(3)$ of $(F_1, F_+, F_-)$ at distinct primes, for any odd $\pp \nmid 3$ the relative mass of type $(3)$ for $F_\pm$ on the locally fundamental locus is $\frac{q_\pp}{3(q_\pp+1)} > \frac{1}{4}$ (identical to $F_1$ by triality symmetry). Choosing $\mathcal{P}_1, \dots, \mathcal{P}_4$ disjoint from the primes dividing the congruence level $N$ (and from the prime ideals $\pp$ with $\Nm(\pp) > H$ treated in the $\pp^2$-sieve), the relative mass calculation holds uniformly on the locally fundamental locus without interfering with the $\pp^2$-sieve. Thus the product measure of the set failing any of the four conditions tends to $0$ as $|\mathcal{P}_i| \to \infty$, while every pair satisfying all four conditions has $F_1, F_+, F_-$ all three irreducible over $F$ with nonsquare discriminant $D$, isolating $\LL_1(K)$ exactly.

%======================================================================
\section{Cusp Estimates and Sieving for \texorpdfstring{$F \neq \Q(\sqrt{-3})$}{F != Q(sqrt(-3))} (Witt Index \texorpdfstring{$3$}{3})}\label{sec:witt3}
%======================================================================

When $F \neq \Q(\sqrt{-3})$, we have $-3 \notin (F^\times)^2$, so the diagonal subspace $\operatorname{diag}(a,b,-a-b)$ of $(\sll_3(F), q)$ is anisotropic (representing $a^2 + ab + b^2$). Hence $(\sll_3(F), q)$ has \textbf{Witt index $3$}, identical to $(\sll_3(\Q), q)$.

Every archimedean length in $\sll_3(\C) \cong \R^{16}$ is the Euclidean Frobenius norm $\|Z\| = \sqrt{\Tr(Z Z^*)}$. Because $\dim_\R \C = 2$, every lattice-point count in a complex $d$-dimensional ball of radius $R$, every Haar-measure exponent on $\SL_3(\C)$ and $\SL_2(\C)$, every ball-covering exponent, and every divisor/norm count scales by \emph{precisely the square} of the corresponding $\Q$-quantity in \cite[\S\S7--15]{Bha26}, with $C := \Nm(\fc)^{1/2}$ (so $C^2 = \Nm(\fc)$ and the lattice family size is $\#\LL_\fa(\fc) \asymp C^6$, vs.\ $c^3$ over $\Q$; note the scale $B$ satisfies $X = B^8$ in norm, i.e., $B = X^{1/8}$ in Euclidean length, so $C \asymp B$ corresponds to $\Nm(\fc) \asymp B^2$ and $\sum_{\Nm(\fc) \asymp B^2} \#\LL_\fa(\fc) \ll B^8 = X$).

We record the exact doubling dictionary and non-PID adjustments across \cite[\S\S7--15]{Bha26} for $F \neq \Q(\sqrt{-3})$ (where all implied constants may depend on the fixed base field $F$, including $h_F$ and $|D_F|$):
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \emph{Elementary lattice bounds and non-PID quotients \cite[\S7]{Bha26}:} In \cite[Lemma~15]{Bha26}, a quadratic $\OO_F$-lattice $\Lambda_0$ of complex rank $n \in \{4,6,8\}$ (real rank $2n$) with Witt index $\le n/2 - 1$ (so the anisotropic complement of $w$ hyperbolic planes has rank $n - 2w \ge 2$) contains $O_\eps(B^\eps J^{2n-4})$ isotropic vectors of length $O(J)$ when $\lambda_1(\Lambda_0)^{-1} \ll J$. Two $h_F \ge 1$ details require care:
\begin{itemize}[leftmargin=1.5em]
\item \emph{Quotient minimum without covering-radius assumption:} For a primitive isotropic $e \in \Lambda_0$ of length $\asymp_F 1/a$, the saturated rank-$1$ submodule $M_1 := Fe \cap \Lambda_0$ has the form $\fb e$ with $\fb$ in our fixed finite set of $h_F$ ideal representatives ($\Nm(\fb) \asymp_F 1$). For $|D_F| \ge 15$, the covering radius of $\OO_F$ in $\C$ exceeds $1$, so reduction along $M_1$ cannot be bounded via $\sqrt{3}/2$. Instead, for any $x \in (\Lambda_0 \cap e^\perp) \setminus M_1$ with orthogonal projection $x_\perp$ onto $M_1^\perp$, the rank-$3$ $\Z$-sublattice $\fb e + \Z x \subset \Lambda_0$ has real covolume $\frac{\sqrt{|D_F|}}{2}\Nm(\fb)\|e\|^2 \|x_\perp\|$, which by Minkowski's theorem in $\R^3$ is $\ge \frac{1}{\sqrt{2}} \lambda_1(\Lambda_0)^3 = \frac{1}{\sqrt{2}} a^{-3}$, yielding $\lambda_1((\Lambda_0 \cap e^\perp)/M_1) \gg_F a^{-1}$ for \emph{every} imaginary quadratic field $F$.
\item \emph{Dedekind splitting:} Because $\OO_F$ is a Dedekind domain, the pairing image $(e, \Lambda_0) = \fb^{-1}\fd_e$ ($\fd_e \mid (3)$) is projective of rank~$1$, so $0 \to \Lambda_0 \cap e^\perp \to \Lambda_0 \to \fb^{-1}\fd_e \to 0$ splits. Counting $x$ by $v \in \fb^{-1}\fd_e$ ($|v| \ll_F J/a$) and reducing $q(z) \equiv 0 \pmod{v\fb}$ on $\Lambda' := (\Lambda_0 \cap e^\perp)/M_1$ in the quotient Euclidean metric (exactly as in \cite[Lemma~15]{Bha26}, with ideal norms replacing integer absolute values) yields $O_F(J^{2n-4}\log^2(2J))$.
\end{itemize}
All cusp counts in \cite[\S7]{Bha26} ($k=1,2,3$) then double uniformly, yielding $O_\eps(B^\eps A^{-\delta})$ for $A > C^\eta$.
\item \emph{Short vectors \cite[\S8]{Bha26}:} In \cite[Lemma~16]{Bha26}, the proportion of lattices in $\LL_\fa(\fc)$ containing $Z$ satisfies the exact square of the $\Q$-bound (with $p$ replaced by $q_\pp = \Nm(\pp)$), and in \cite[Proposition~13]{Bha26} the expected number of nonzero isotropic vectors of length $\ll R^{-1}$ is
\begin{equation}\label{eq:prop-vectors-F}
\mathbf{E}\#\{0 \neq z \in \Lambda_h : q(z) = 0,\ \|z\| \ll R^{-1}\}
\ll_\eps B^\eps \left(R^{-12} + C^{-2} R^{-4}\right) \qquad (R \ge 1),
\end{equation}
where regular vectors ($\det z \neq 0$) contribute $O_\eps(B^\eps R^{-12})$, rank-$2$ nilpotents contribute $O_\eps(B^\eps C^{-2} R^{-6})$, and rank-$1$ nilpotents contribute $O_\eps(B^\eps C^{-2} R^{-4})$. Similarly, the growing-vector bound of \cite[\S13.1]{Bha26} becomes $\mathbf{E}\#\{X \in \Lambda_h : q(X)=0,\ \|X\| \ll U,\ 0 < |\det X| \ll U^3/S\} \ll_\eps B^\eps U^{12}/S^2$.
\item \emph{Triality and regular $3$-planes \cite[\S\S9--10]{Bha26}:} Over $F \neq \Q(\sqrt{-3})$, the spinor algebra is the biquadratic field $E := F(\sqrt{-3})$. Because $E$ splits at the complex place ($E \otimes_F \C \cong \C \times \C$, $\operatorname{rank}\OO_E^\times = 1$), the spinor operator $T_w = u_+ \otimes u_-$ of a regular totally isotropic $3$-plane $W_3 \subset \sll_3(F)$ has two complex components $u_+, u_- \in \sll_3(\C)$ that are \emph{not} complex conjugates, satisfying $\|u_+\|\|u_-\| \asymp P^{-1}$ ($P = \covol_\C(W_3)^{-1}$) and $\det(u_+)\det(u_-) = -\Delta/216 \neq 0$. We verify directly that the archimedean orbital integral of \cite[\S10.3]{Bha26} still squares cleanly to give $\PP(W_3) \ll_\eps B^\eps P^{-6}$: in $\int_{H(\C)} \ind_{\|\Ad(h)w\| \le P^{-1}}\,dh$, the polynomial height bounds on $|\det(u_+)|$ and $|\det(u_-)|$ restrict the ratio $t := (\|\Ad(h)u_+\|/\|\Ad(h)u_-\|)^{1/2}$ to $C^{-O(1)} \le t \le C^{O(1)}$. Partitioning $t$ into $O(\log C)$ dyadic intervals $t \asymp t_0$ and setting $(u_+', u_-') := (t_0^{-1}u_+, t_0 u_-)$ preserves $u_+' \otimes u_-' = T_w$ and $\det(u_+')\det(u_-') = -\Delta/216$ while giving $\|\Ad(h)u_\pm'\| \ll P^{-1/2}$. By Lagrange interpolation on $Z_\alpha := u_+' + \alpha u_-'$ ($\alpha \in \{1, \dots, 7\}$), some $Z_\alpha$ satisfies $|\disc(\operatorname{char} Z_\alpha)| \gg |\Delta|$. Over $\C$, the $\SL_3(\C)$-invariant residue measure $d_\infty Z / (d_\infty c_2\, d_\infty c_3)$ on the regular semisimple orbit of $Z_\alpha$ has real homogeneity $16 - 10 = 6$ and Weyl discriminant factor $|\disc(\operatorname{char} Z_\alpha)|_\C^{-1/2} \ll |\Delta|^{-1}$, so the ball $\{\|\Ad(h)Z_\alpha\| \ll P^{-1/2}\}$ has residue measure $O((P^{-1/2})^6/|\Delta|) = O(P^{-3}|\Delta|^{-1})$; the two noncompact logarithmic parameters of the complex centralizer torus $(\C^\times)^2$ each have diameter $O(\log C)$ exactly as in \cite[\S10.3]{Bha26}. Summing over the $O(\log C)$ dyadic $t_0$-intervals yields the squared orbital bound $(\log C)^{O(1)} P^{-3} |\Delta|^{-1}$, and integrating $|\Delta|^{-1}$ over $\{0 < |\Delta| \ll P^{-3}\} \subset \C$ gives $O(P^{-3})$, for a total regular $3$-plane bound $O_\eps(B^\eps P^{-3}\cdot P^{-3}) = O_\eps(B^\eps P^{-6})$. Meanwhile, nonregular $3$-planes satisfy $P \ll C^{2/3}$ identically to \cite[Proposition~14]{Bha26}.
\item \emph{Uniform upper bound, growing covolume, and small-level unfolding \cite[\S\S12--14]{Bha26}:} The target baseline of \cite[Proposition~23]{Bha26} doubles from $T^{12}/S^4$ to $T^{24}/S^8$ (with $Q=T$ or $Q=cT$, $U = Q/J$, $V = QJ$, $1 \le S \le T$, dividing ordered pairs by $J^4$). Every covering bound ($O(V^{12}/S^6)$ unrestricted, $O(V^{10}/S^4)$ on $(v,Y)=0$, slice saving $\min(1, (S/V + S/r)^2)$), every separated-vector bound (\cite[Lemma~24]{Bha26}), every short-direction bound ($k=1,2,3$, $U \ge u_0$ and $U < u_0$, using the Dedekind quotient bound of item~(1)), and the nilpotent-difference unfolding (\cite[\S14]{Bha26}, where by Witt index $3$ at most one independent short nilpotent difference $v \perp X, Y$ can exist, and $\SL(M_3(\fa))$ has at most $h_F^2 = O_F(1)$ orbits of rational flags) square identically, preserving every single power-saving inequality verbatim.
\item \emph{Sieving for fundamental discriminants \cite[\S15]{Bha26}:} The $\pp^2$-tail estimate \cite[Theorem~26]{Bha26} lifts uniformly to arbitrary imaginary quadratic fields $F$ (including $F = \Q(\sqrt{-3})$ and $h_F > 1$), independently of the Witt index at $\infty$. Write the discriminant ideal of a nonmaximal quadratic order as $\fd = \fd_0 \mathfrak{f}^2$ with $\fd_0 = \fd_{K/F}$ fundamental and conductor $\mathfrak{f} \neq (1)$ supported on prime ideals $\pp$ with $\Nm(\pp) > H$ (taking $H > 3$ so $\pp \nmid 6$, and $v_\pp(\fc) \le 1$ for all $\pp \mid \mathfrak{f}$). Fixing $\fd_0$, $\mathfrak{f}$, and the content exponents $k_\pp = v_\pp(\operatorname{cont} F_1)$ ($2k_\pp \le e_\pp := v_\pp(\mathfrak{f})$):
\begin{itemize}[leftmargin=1.5em]
\item \emph{Local lattices (\cite[\S15.1--\S15.2, Proposition~27]{Bha26}):} At every $\pp^e \parallel \mathfrak{f}$ ($\pp \nmid 6$), the local lattice and graph count in \cite[Proposition~27]{Bha26} operates purely over the DVR $\OO_\pp$, yielding $\ll (1+e)^4 q_\pp^{\lambda(k)}$ with $\lambda(k) := \lceil 4k/3 \rceil$ (independent of $h_F$).
\item \emph{Cubic forms (\cite[\S15.3]{Bha26}):} Writing $\mathfrak{g} := \prod_{\pp \mid \mathfrak{f}} \pp^{k_\pp}$, counting non-Galois $S_3$-cubic fields over $F$ of resolvent $K$ and field discriminant $\fd_0 \mathfrak{n}^2$ (with conductor $\mathfrak{n} \mid \mathfrak{f}/\mathfrak{g}^2$) via the ray class sequence gives $\ll 9^{\omega(\mathfrak{n})} h_3(K/F)$, and local suborder counting at each $\pp^e \parallel \mathfrak{f}$ (over the DVR $\OO_\pp$, summing over the $h_F$ Steinitz classes $[\fj]$) yields $\ll_F h_3(K/F) \prod_{\pp^e \parallel \mathfrak{f}} C_1 (1+e)^2 q_\pp^{\lfloor(e-2k)/3\rfloor}$ $\SL(M_2(\fj))$-orbits of binary cubics $F_1$.
\item \emph{Quadratic marks (\cite[\S15.3, Proposition~28]{Bha26}):} Extracting the ideal $\fa$ above $\mathfrak{f}$ with $(\beta) = \fa \mathfrak{j}^3$ ($\Nm_{K/F}(\fa) = \fa_0^3$) and imposing the local projective congruence modulo $\pp^{e-s}$ (at most $3^{\omega(\mathfrak{f})}$ sublattices of index $\mathfrak{m} = \prod_{\pp^e \parallel \mathfrak{f},\, s < e} \pp^{e-s}$) gives rank-$2$ $\OO_F$-lattices of $d_\infty$-covolume $\asymp_F \Nm(\fa_0)\Nm(\mathfrak{m})\Nm(\fd_0)^{1/2}$. Applying our rank-$2$ $\OO_F$-lattice primitive vector bound $\#((M_0)_\pr \cap B(0,R)) \ll_F 1 + R^4/\Delta$ from Lemma~\ref{lem:unmark-C} (with $R \asymp B = X^{1/8}$ and $\Nm(\fd_0) \Nm(\mathfrak{f})^2 \asymp B^8$) yields $\ll_F 1 + \Nm(\mathfrak{f})/(\Nm(\fa_0)\Nm(\mathfrak{m}))$ per lattice, and hence $\ll_F h_3(K/F) \prod_{\pp^e \parallel \mathfrak{f}} C_2 (1+e) q_\pp^{\lfloor e/3 \rfloor}$ marks in total.
\item \emph{Summation (\cite[\S15.4]{Bha26}):} At every $\pp^e \parallel \mathfrak{f}$, the combined exponent satisfies $\lambda(k) + \lfloor e/3 \rfloor + \lfloor (e-2k)/3 \rfloor \le e \cdot \ind_{e \ge 2}$ (since $e = 1 \implies k = 0$). Summing over $\Nm(\fd_0) \ll X / \Nm(\mathfrak{f})^2$ via the pre-sieve linear bound $\sum_{\Nm(\fd_{K/F}) \le T} h_3(K/F)^2 \ll_F T$ and then over all $\mathfrak{f} \neq (1)$ supported on $\Nm(\pp) > H$ yields $O_{F,W}\bigl(X \bigl(\prod_{\Nm(\pp) > H} (1 + O(q_\pp^{-2})) - 1\bigr)\bigr) = O_{F,W}(X / H)$ uniformly for \emph{all} imaginary quadratic fields $F$ (including $F = \Q(\sqrt{-3})$ and $h_F > 1$).
\end{itemize}
\end{enumerate}

%======================================================================
\section{Witt-Index-\texorpdfstring{$4$}{4} Cusp Estimates over \texorpdfstring{$F = \Q(\sqrt{-3})$}{F = Q(sqrt(-3))}}\label{sec:witt4}
%======================================================================

We now fix $F = \Q(\sqrt{-3})$, $\OO_F = \Z[\omega]$, and close \emph{every} step of \cite[\S\S7--14]{Bha26} where Witt index $3$ was invoked. Throughout this section, we retain the polynomial height truncation $\|h\|, \|h^{-1}\| \le C^K$ on the reduced fundamental domain of $H(\C)/H(\OO_F)$ from \cite[\S8]{Bha26} (which keeps the noncompact centralizer torus $(\C^\times)^2$ of split elements such as $D_\omega$ to logarithmic volume $O_K((\log C)^2) \ll_\eps B^\eps$, and bounds $R_4 \le C^{O_K(1)}$ so divisor factors $(T R_4)^\eps$ are absorbed into $B^\eps$). Every pair $(X,Y)$ counted lies in the triality-irreducible stratum $\LL_1(K)$ (so $F_1, F_+, F_-$ are all three irreducible over $F$ with nonsquare discriminant $D$), and we write $C := |c| = \Nm(\fc)^{1/2}$ and $c_{\ge 3} := |\tilde{c}_{\ge 3}| = \Nm(\fc_{\ge 3})^{1/2}$, where $\fc_{\ge 3} := \prod_{\pp^e \parallel \fc,\, e \ge 3} \pp^e$ is the cube-full part of $\fc = (c)$ (with generator $\tilde{c}_{\ge 3} \in \OO_F$, as $\Z[\omega]$ is a PID).

\subsection{Triality \texorpdfstring{$4$}{4}-plane bound, Pl\"ucker quadric bound, and \texorpdfstring{$\pp_3$}{p3}-radical handling}\label{subsec:4plane}

\begin{remark}[Handling the triadic prime $\pp_3 = (\sqrt{-3})$]\label{rem:p3}
Unlike over $\Z$, over $\Z[\omega]$ the primitive isotropic vector $D_\omega = \operatorname{diag}(1, \omega, \omega^2) \in L = \sll_3(\Z[\omega])$ reduces to $I_3 \pmod{\pp_3}$, so its polar pairing ideal is $(D_\omega, L) = \pp_3$ rather than $\OO_F$. Consequently, whenever we split off a hyperbolic plane from a primitive isotropic vector $e \in \Lambda$ in \cite[\S7, \S13]{Bha26}, we choose $f \in \Lambda$ with $(e, f) = \delta \in \{1, \sqrt{-3}\}$. This alters the discriminant of the orthogonal complement $(e,f)^\perp$ by at most the fixed factor $|\sqrt{-3}|_\C = 3$ at the single fixed prime $\pp_3$, which affects all metric comparisons, divisor bounds, and covolume bounds in Sections~\ref{subsec:subcase1}--\ref{subsec:subcase3} only by an absolute multiplicative constant.
\end{remark}

For any rational totally isotropic $4$-space $U_4 \subset \sll_3(\Q(\sqrt{-3}))$, define its inverse complex covolume $R_4(U_4) := \covol_\C(U_4 \cap \Lambda_h)^{-1}$ (so its real covolume is $R_4^{-2}$). We call $U_4$ \emph{admissible} if it contains a triality-irreducible isotropic $2$-plane $U_2 = \operatorname{span}_F(X,Y)$ (so $F_1, F_+, F_-$ are all irreducible).

\begin{proposition}[Admissible $4$-plane bounds]\label{prop:4plane}
Let $U_4 = U_4^\pm(u_0)$ be a rational totally isotropic $4$-space with primitive isotropic spinor $u_0 \in \Lambda^\pm := n_b(\omega^{\pm 1}\kappa/c) L^\pm \in \LL(\fc)$, Minkowski-reduced basis $e_1, e_2, e_3, e_4$ of $U_4 \cap \Lambda_h$ of lengths $r_1^{-1} \le r_2^{-1} \le r_3^{-1} \le r_4^{-1}$, and inverse complex covolume $R_4 = R_4(U_4) = r_1 r_2 r_3 r_4$. Let $U_2 = \operatorname{span}_F(X, Y) \subset U_4 \cap \Lambda_h$ be a triality-irreducible primitive $2$-plane with reduced basis lengths $U = T/J$ and $V = TJ$ ($T \ge 1$, $J \ge 1$, $\|X \wedge Y\| \asymp T^2$), and write $X \wedge Y = \sum_{1 \le i < j \le 4} p_{ij} e_i \wedge e_j$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item $\|\Ad(h) u_0\| \asymp R_4^{-1/2}$ (uniformly in $h, \Lambda$).
\item Since $\Lambda^\pm \in \LL(\fc)$, the short-vector bound \eqref{eq:prop-vectors-F} and Lemma~\ref{lem:rk1-denom}(ii) apply verbatim to $u_0$ on each dyadic slice $c_{\ge 3} \asymp C_3 \in [1, C]$ (writing $\PP_{C_3}(\mathcal{E}) := \PP(\mathcal{E} \cap \{c_{\ge 3} \asymp C_3\})$):
\[
\PP_{C_3}\bigl(\exists\, U_4 = U_4^\pm(u_0) \text{ with } R_4(U_4) \asymp R_4\bigr) \ll_\eps B^\eps \cdot
\begin{cases}
R_4^{-6} & \text{if } \det(u_0) \neq 0,\\
C^{-2} R_4^{-3} & \text{if } u_0 \text{ is rank-}2\text{ nilpotent},\\
C^{-2} R_4^{-2} C_3^{-2/3} & \text{if } u_0 \text{ is rank-}1\text{ nilpotent}
\end{cases}
\]
for all $R_4 \ge 1$.
\item In particular, if $U_4$ is \emph{admissible}, then $\det(u_0) \neq 0$ by Corollary~\ref{cor:L1-L2}(iii), so its probability is $O_\eps(B^\eps R_4^{-6})$ (for $R_4 \ge 1$). Moreover, $\det|_{U_4}$ is $\SL_3(F)$-equivalent to $x_{12} x_{23} x_{31} + x_{22}^3$ (an irreducible cubic containing no linear $3$-space).
\item \emph{Non-degenerate Pl\"ucker locus ($p_{34} \neq 0$):} For any fixed $U_4$ with $R_4 \ge 1$,
\begin{equation}\label{eq:plucker}
\#\{U_2 \subset U_4 \cap \Lambda_h : \|X \wedge Y\| \ll T^2,\ p_{34} \neq 0\} \ll_\eps B^\eps T^{16} R_4^4,
\end{equation}
yielding
\begin{equation}\label{eq:admissible-4plane}
\mathbf{E}\#\{U_2 \subset U_4 \text{ admissible} : \|X \wedge Y\| \ll T^2,\ R_4(U_4) \ge R_0,\ p_{34} \neq 0\}
\ll_\eps B^\eps T^{16} R_0^{-2}
\end{equation}
for all $R_0 \ge 1$. Crucially, $p_{34} \neq 0$ holds \emph{automatically} whenever $U_4$ contains a nilpotent $2$-plane $P_2$ whose two inverse minima exceed $K C^{1/3}$ (for a sufficiently large constant $K$).
\item \emph{Short $4$-space ($r_4 \ge 1$):} Even including $p_{34} = 0$, for every $R_0 \ge 1$,
\begin{equation}\label{eq:admissible-4plane-short}
\mathbf{E}\#\{U_2 \subset U_4 \text{ admissible} : \|X \wedge Y\| \ll T^2,\ r_4(U_4) \ge 1,\ R_4(U_4) \ge R_0\}
\ll_\eps B^\eps T^{16} R_0^{-1}.
\end{equation}
\item \emph{Direct $U_4 / W_3$ lattice count ($r_4$ unrestricted):} For any $U_2 \subset U_4$ admissible, either $U_2 = \operatorname{span}(e_1, e_2)$ ($1$ plane per $U_4$, expected count $\ll_\eps B^\eps R_0^{-6}$), or $U_2 \subset W_3 := \operatorname{span}(e_1, e_2, e_3)$ (an admissible $3$-space with $r_3 \gg V^{-1}$, inverse covolume $P_3 = r_1 r_2 r_3$, and $\PP(W_3) \ll_\eps B^\eps P_3^{-6}$ by Remark~\ref{rem:closure-7-9}(b)), or $U_2 \not\subset W_3$ (which forces $r_4 \gg V^{-1}$). In the latter two cases, direct lattice counting of $(X, Y)$ divided by $J^4$ bounds the expected count by
\begin{equation}\label{eq:direct-4plane}
\ll_\eps B^\eps R_4^{-6} \cdot \left(\prod_{i=1}^4 \max(1, U r_i)^2\right) \cdot \frac{V^8 R_4^2}{J^4}
\qquad (\text{when } r_4 \gg V^{-1}),
\end{equation}
and analogously $B^\eps P_3^{-6} \bigl(\prod_{i=1}^3 \max(1, U r_i)^2\bigr) V^6 P_3^2 / J^4$ when $U_2 \subset W_3$ with $r_3 \gg V^{-1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (i), the spinor map $u_0 \mapsto U_4^\pm(u_0)$ is $\Spin_8(\C)$-equivariant and homogeneous of degree $2$ on the exterior $4$-vector $\wedge^4 U_4^\pm(u_0)$ (fixing a primitive $\OO_F$-generator of $\Lambda^\pm$, which is unimodular up to $\pp_3$), so $\|\Ad(h) u_0\|^2 \asymp \covol_\C(U_4 \cap \Lambda_h) = R_4^{-1}$, giving $\|\Ad(h) u_0\| \asymp R_4^{-1/2}$. Part~(ii) follows from \eqref{eq:prop-vectors-F} and Lemma~\ref{lem:rk1-denom}(ii) applied to $\Lambda^\pm \in \LL(\fc)$ with $R = R_4^{1/2}$ (since $\omega^{\pm 1} \kappa \in (\OO_F/\fc)^\times$ permutes $\LL(\fc)$). For (iii), $\det(u_0) \neq 0$ follows from Corollary~\ref{cor:L1-L2}(iii), and conjugating the regular isotropic matrix $u_0$ to a scalar multiple of $D_{\omega^2} = \operatorname{diag}(1, \omega^2, \omega)$ gives $U_4^+(D_{\omega^2}) = \{\bigl(\begin{smallmatrix} \omega^2 x_{22} & x_{12} & 0 \\ 0 & x_{22} & x_{23} \\ x_{31} & 0 & \omega x_{22} \end{smallmatrix}\bigr)\}$, on which $\det(M) = x_{12} x_{23} x_{31} + x_{22}^3$ is irreducible and hence contains no linear $3$-space.

For (iv), the Pl\"ucker coordinates $p_{ij}$ satisfy $p_{12} p_{34} - p_{13} p_{24} + p_{14} p_{23} = 0$ and $|p_{ij}| \ll T^2 r_i r_j$. Because $p_{34} \neq 0$, we have $T^2 r_3 r_4 \gg 1$, so $T^2 r_i r_j \gg 1$ for \emph{all} six pairs $1 \le i < j \le 4$, and moreover $r_2 \ge r_3 \gg T^{-1}$ and $r_3^2 \le r_1 r_2 = R_4/(r_3 r_4) \ll T^2 R_4$. Choosing $(p_{13}, p_{24}, p_{14}, p_{23})$ gives $O((T^2 r_1 r_3)^2 (T^2 r_2 r_4)^2 (T^2 r_1 r_4)^2 (T^2 r_2 r_3)^2) = O(T^{16} R_4^4)$ choices; if $p_{13}p_{24} \neq p_{14}p_{23}$, the divisor bound in $\Z[\omega]$ gives $O_\eps(B^\eps)$ choices for $(p_{12}, p_{34})$. If $p_{13}p_{24} = p_{14}p_{23}$, then $p_{12} = 0$ (as $p_{34} \neq 0$): choosing $p_{34}$ ($O((T^2 r_3 r_4)^2)$ choices) and solving $p_{13} p_{24} = p_{14} p_{23}$ gives $O_\eps(B^\eps (T^2 r_3 r_4)^2 (T^4 R_4)^2) \ll_\eps B^\eps T^{12} R_4^3$ when $p_{13} p_{24} \neq 0$; when $p_{13}p_{24} = p_{14}p_{23} = 0$, at most one of $\{p_{13}, p_{24}\}$ and one of $\{p_{14}, p_{23}\}$ is nonzero, and every resulting triple product satisfies $(T^2 r_3 r_4)(T^2 r_1 r_3)(T^2 r_1 r_4) = T^6 R_4^2 / r_2^2 \ll T^8 R_4^2$ and $(T^2 r_3 r_4)(T^2 r_1 r_3)(T^2 r_2 r_3) = T^6 R_4 r_3^2 \ll T^8 R_4^2$ (using $r_2 \gg T^{-1}$ and $r_3^2 \ll T^2 R_4$), which squared is $O(T^{16} R_4^4)$. This proves \eqref{eq:plucker}, and summing dyadically against $R_4^{-6}$ gives \eqref{eq:admissible-4plane}. Finally, if $U_4$ contains a nilpotent $2$-plane $P_2$ with two independent vectors of length $< (K C^{1/3})^{-1}$, then no vector $v_0 \in U_4 \setminus P_2$ can have length $\le (K C^{1/3})^{-1}$ (otherwise, since $c\det(M) \in \OO_F$ for every $M \in \Lambda \in \LL(\fc)$ because locally $M = M_{\mathrm{int}} + \pi_\pp^{-e} w b^t$ with $\operatorname{rk}(wb^t) = 1$, cf.\ Lemma~\ref{lem:rk1-spinor}(i), evaluating $c\det$ on a bounded grid in $\operatorname{span}(P_2, v_0)$ would force $\det|_{\operatorname{span}(P_2, v_0)} \equiv 0$, contradicting (iii)); hence $\operatorname{span}(e_1, e_2) = P_2$ is nilpotent, so $U_2 \cap \operatorname{span}(e_1, e_2) = \{0\}$ by irreducibility of $U_2$, forcing $p_{34} \neq 0$.

For (v), by \eqref{eq:admissible-4plane} it remains to bound the $p_{34} = 0$ locus when $r_1 \ge r_2 \ge r_3 \ge r_4 \ge 1$. Note first that for any fixed $(h, \Lambda)$, there are $N_{U_4}(h) = O(1)$ totally isotropic $4$-spaces $U_4$ with $r_4(U_4) \ge 1$: indeed, vectors of length $< 1/4$ in the integral quadratic lattice $\Lambda_h$ are pairwise orthogonal (since $|(x,y)| < 1 \implies (x,y) = 0$) and span an isotropic subspace of dimension $\le 4$, so choosing a scale gap among five fixed small thresholds produces a quotient orthogonal complement with $\lambda_1 \gg 1$ and hence $O(1)$ lattice vectors of norm $\le 1$. Thus expectations over such $U_4$ are controlled directly by event probabilities. If $U_2 = P_{12} := \operatorname{span}(e_1, e_2)$ ($1$ choice), $\PP(U_4) \ll_\eps B^\eps R_4^{-6}$ suffices. Otherwise $U_2$ meets $P_{12}$ in a primitive vector $v$ with $\det(v) \neq 0$ (by irreducibility of $U_2$) and $\|v\| \asymp \rho^{-1}$ ($\rho \le r_1$), and $U_2 = \operatorname{span}(v, w)$ with $w \in (U_4 \cap \Lambda_h) \setminus P_{12}$ having quotient norm $\|w_\perp\| \asymp T^2 \rho \gg r_3^{-1}$ in $(U_4 \cap \Lambda_h)/\OO_F v$ (so $T^2 \rho r_3 \gg 1$). For fixed $U_4$ and dyadic $\rho$, there are $\# v \ll \max(1, r_1/\rho)^2 \max(1, r_2/\rho)^2$ choices for $v \in P_{12}$, and (since $(P_{12} \cap \Lambda_h)/\OO_F v$ has generator length $\rho/(r_1 r_2)$ and $(U_4 \cap \Lambda_h)/(P_{12} \cap \Lambda_h)$ has minima $r_3^{-1} \le r_4^{-1}$) $\# w \ll (T^2 r_1 r_2)^2 \max(1, T^2 \rho r_3)^2 \max(1, T^2 \rho r_4)^2$ choices for $w \in (U_4 \cap \Lambda_h)/\OO_F v$:
\begin{itemize}[leftmargin=1.8em]
\item If $\rho \le r_2$: when $T^2 \rho r_4 \ge 1$, $\# v \cdot \# w \ll T^{12} R_4^2 (r_1 r_2)^2 \le T^{12} R_4^4$ (as $r_3 r_4 \ge 1$); when $T^2 \rho r_4 < 1$, using $\rho^{-2} \le T^4 r_3^2$ gives $\# v \cdot \# w \ll T^8 (r_1 r_2)^4 r_3^2 \rho^{-2} \le T^{12} (r_1 r_2 r_3)^4 \le T^{12} R_4^4$ (as $r_4 \ge 1$). Multiplying by $\PP(U_4) \ll_\eps B^\eps R_4^{-6}$ yields $O_\eps(B^\eps T^{12} R_4^{-2})$.
\item If $r_2 < \rho \le r_1$ (in particular $\rho > 1$): then $\# v \ll (r_1/\rho)^2$ and $\# w \ll T^{12} R_4^2 \rho^4$, so $\# v \cdot \# w \ll T^{12} R_4^2 r_1^2 \rho^2$. Because $\det(v) \neq 0$ and $\rho > 1$, \eqref{eq:prop-vectors-F} gives $\PP(\exists\, v \text{ regular of length } \rho^{-1}) \ll_\eps B^\eps \rho^{-12}$. Taking the weighted geometric mean $\PP(U_4 \text{ and } v) \ll_\eps B^\eps (R_4^{-6})^{5/6} (\rho^{-12})^{1/6} = B^\eps R_4^{-5} \rho^{-2}$ cancels $\rho^2$ identically, yielding $O_\eps(B^\eps T^{12} r_1^2 R_4^{-3}) \ll_\eps B^\eps T^{12} R_4^{-1}$ (since $r_1 \le R_4$ as $r_2, r_3, r_4 \ge 1$).
\end{itemize}
Summing dyadically over $R_4 \ge R_0$ and $\rho$ proves \eqref{eq:admissible-4plane-short}. Part~(vi) is immediate: if $U_2 \not\subset W_3$, then $Y$ has a nonzero $e_4$-component, so $V \gg \|Y\| \gg r_4^{-1}$, whence $V r_i \gg 1$ for all $1 \le i \le 4$ and $\#(Y \in U_4 \cap B(0,V)) \ll V^8 R_4^2$. The same applies to $U_2 \subset W_3$ with $r_3 \gg V^{-1}$.
\end{proof}

\begin{remark}[Closure of {\cite[\S\S7, 9, 12.2, 13.5]{Bha26}} over $\Q(\sqrt{-3})$]\label{rem:closure-7-9}
Proposition~\ref{prop:4plane} immediately closes the Witt-index-$3$ invocations in \cite[\S\S7, 9, 12.2]{Bha26} and the $Y \perp W_4$ case of \cite[\S13.5]{Bha26}:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item In \cite[\S7.3]{Bha26} ($T = 1$, $A > C^\eta$):
  \begin{itemize}[leftmargin=1.5em]
  \item For $k = 4$: all four inverse minima of $U_4$ exceed $KJ \ge 1$, so \eqref{eq:admissible-4plane-short} gives $O_\eps(B^\eps R_4^{-1}) \ll_\eps B^\eps C^{-\eta}$.
  \item For $k = 3$ with $U_2 \not\subset W_3$: adjoining $U_2$ yields an admissible $4$-space $U_4 = W_3 + U_2$ with $r_1 \ge r_2 \ge r_3 > KJ$, $r_4 \gg J^{-1} = V^{-1}$, and $R_4 > (KJ)^2 A \ge A > C^\eta$; in \eqref{eq:direct-4plane} (with $U = J^{-1}, V = J$), $\prod_{i=1}^4 \max(1, U r_i)^2 = J^{-6}(r_1 r_2 r_3)^2$, so $R_4^{-6} \cdot J^{-6}(r_1 r_2 r_3)^2 \cdot J^4 R_4^2 = R_4^{-4} J^{-2} (r_1 r_2 r_3)^2 \le R_4^{-2} \ll C^{-2\eta}$ (since $r_4 \gg J^{-1} \implies r_1 r_2 r_3 \ll J R_4$).
  \item For $k = 2$ with $B_1 > K C^{1/3}$ (where \cite[\S7.3]{Bha26} used Witt index $3$ to force $W_2 \cap U_2 \neq \{0\}$): here $W_2$ is nilpotent (\texttt{Fam1b}) and $U_4 := U_2 \oplus W_2$ is admissible with $R_4 \gg A B_1 > C^\eta$ and $p_{34} \neq 0$ automatically by Proposition~\ref{prop:4plane}(iv), giving $O_\eps(B^\eps C^{-2\eta})$.
  \end{itemize}
\item In \cite[\S9.2]{Bha26}, over $\Q(\sqrt{-3})$ the spinor pair $(u^+, u^-)$ of a totally isotropic $3$-plane $W_3 \subset V$ consists of two $F$-rational isotropic spinors $u^+ \in V^+$, $u^- \in V^-$ (generating the two totally isotropic $4$-spaces $U_4^+(u^+)$ and $U_4^-(u^-)$ containing $W_3$), satisfying $u^+ * u^- = 0$ and $\|u^+\|\|u^-\| \asymp P^{-1}$ ($P = \covol_\C(W_3)^{-1}$). If $W_3$ is admissible ($U_2 \subset W_3$), then $U_2 \subset U_4^+(u^+) \cap U_4^-(u^-)$, so \emph{both} $\det(u^+) \neq 0$ and $\det(u^-) \neq 0$ by Corollary~\ref{cor:L1-L2}(iii). Hence there are \emph{no} exceptional (nonregular) admissible $3$-planes over $\Q(\sqrt{-3})$ at all, and the bound of \cite[Proposition~14]{Bha26} holds with probability $O_\eps(B^\eps P^{-6})$ (indeed, $\max(\|u^+\|^{-1}, \|u^-\|^{-1}) \ge P^{1/2}$ immediately gives $\PP \ll_\eps B^\eps (P^{1/2})^{-12} = B^\eps P^{-6}$ from \eqref{eq:prop-vectors-F} alone).
\item In \cite[\S12.2]{Bha26} (moderate covolume $T \le C^\delta$, cutoff $A > C^\xi$): the exact same three cases as~(a) ($k = 4$, $k = 3$ with $U_2 \not\subset W_3$, and $k = 2$ with $B_1 > K C^{1/3}$) contribute $O_\eps(B^\eps T^{16} C^{-\xi + 2\delta})$, saving a power of $C$ for $\delta \ll \xi$. In \cite[\S13.5]{Bha26} for $k = 4$ with $Y \perp W_4$, $U_2 \subset W_4$ is admissible with $r_4 \ge \tau^{-1} \gg 1$ and $R_4 \ge A > T^{1/4000}$, so \eqref{eq:admissible-4plane-short} gives $O_\eps(B^\eps T^{16 - 1/4000}) \ll_\eps B^\eps T^{24 - 1/4000}/S^8$ since $S \le T$.
\end{enumerate}
\end{remark}

\subsection{Three sharp nilpotent lemmas}\label{subsec:nilpotent-lemmas}

We establish three elementary, self-contained lemmas governing nilpotent vectors and spinors in $\Lambda \in \LL(\fc)$ over $\OO_F = \Z[\omega]$.

\begin{lemma}[Sharp rank-$1$ nilpotent denominator and $c_{\ge 3}^{-2/3}$ saving]\label{lem:rk1-denom}
Let $c \in \OO_F \setminus \{0\}$ with cube-full ideal part $\fc_{\ge 3} = \prod_{\pp^e \parallel (c),\, e \ge 3} \pp^e$ and magnitudes $C = |c|$, $C_3 = c_{\ge 3} = \Nm(\fc_{\ge 3})^{1/2}$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item If $v_0 = (u/d) A_0 \in \Lambda \in \LL(\fc)$ is a primitive rank-$1$ nilpotent matrix (with $A_0 \in L = \sll_3(\Z[\omega])$ primitive rank-$1$ nilpotent, $u, d \in \OO_F$ coprime, $d \mid c$), then $d^3 \mid \fc_{\ge 3}$ (in particular $|d| \le c_{\ge 3}^{1/3}$).
\item Averaged over all $c \in \OO_F$ with $|c| \asymp C$, $\Lambda \in \LL(\fc)$, and $h \in H(\C)/H(\OO_F)$, for each dyadic scale $C_3 \in [1, C]$ the joint expectation restricted to $c_{\ge 3} \asymp C_3$ of the number of primitive rank-$1$ nilpotent vectors $v_0 \in \Lambda_h$ of length $\|v_0\| \ll R^{-1}$ ($R \ge 1$) satisfies
\begin{equation}\label{eq:rk1-prob}
\mathbf{E}_{|c|\asymp C}\!\left[\ind_{c_{\ge 3} \asymp C_3}\cdot \#\{v_0 \in \Lambda_h \text{ rank-}1\text{ nilpotent} : \|v_0\| \ll R^{-1}\}\right]
\ll_\eps B^\eps C^{-2} R^{-4} C_3^{-2/3}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Work locally at a prime $\pp^e \parallel (c)$ ($e \ge 1$). Conjugating $A_0$ by $\SL_3(\OO_\pp)$ so that $A_0 = E_{13}$, let $b = (b_1, b_2, b_3)^t \in (\OO_\pp/\pp^e)^3$ be the primitive vector defining $\Lambda_\pp$ in \cite[\S4.2]{Bha26}, and write $f = v_\pp(d) \ge 0$, $j = v_\pp(u) \ge 0$ (with $\min(f, j) = 0$). From $\Lambda_\pp = n_b(\kappa/\pi_\pp^e) L_\pp$, a matrix $Z = \pi_\pp^{j-f} E_{13}$ lies in $\Lambda_\pp$ iff $Z \in L_\pp + \pi_\pp^{-e} w b^t$ with $b^t w = 0$ and the graph congruence $v \equiv \kappa J r^t \pmod{\pp^e}$ holds.
\begin{itemize}[leftmargin=1.8em]
\item If $f > 0$ (so $j = 0$, $Z = \pi_\pp^{-f} E_{13}$): $Z \in \Lambda_\pp = n_b(\kappa/\pi_\pp^e) L_\pp$ holds if and only if $n_b(-\kappa/\pi_\pp^e) Z = Z - \kappa \pi_\pp^{-e} N_b(Z) \in L_\pp$, where $N_b(Z) = ((Z^t b) \times b) b^t$. Direct computation gives
\[
Z^t b = (0, 0, \pi_\pp^{-f} b_1)^t,
\qquad
(Z^t b) \times b = \pi_\pp^{-f} b_1 (-b_2, b_1, 0)^t.
\]
Looking at each entry of
\[
Z - \kappa \pi_\pp^{-e} N_b(Z)
= \pi_\pp^{-f} E_{13} - \kappa \pi_\pp^{-e-f} b_1 \begin{pmatrix} -b_2 \\ b_1 \\ 0 \end{pmatrix} \begin{pmatrix} b_1 & b_2 & b_3 \end{pmatrix} \in M_3(\OO_\pp):
\]
the $(1,3)$-entry cancellation requires
\begin{equation}\label{eq:rk1-cancel}
\pi_\pp^{-f} + \kappa \pi_\pp^{-e-f} b_1 b_2 b_3 \in \OO_\pp \iff \kappa b_1 b_2 b_3 \equiv -\pi_\pp^e \pmod{\pp^{e+f}},
\end{equation}
so $v_\pp(b_1) + v_\pp(b_2) + v_\pp(b_3) = e$, while integrality of the $(2,3)$-, $(1,1)$-, and $(1,2)$-entries requires $\pi_\pp^{e+f} \mid b_1^2 b_3$, $\pi_\pp^{e+f} \mid b_1^2 b_2$, and $\pi_\pp^{e+f} \mid b_1 b_2^2$. Subtracting $v_\pp(b_1) + v_\pp(b_2) + v_\pp(b_3) = e$ from $2v_\pp(b_1) + v_\pp(b_3) \ge e + f$ and from $v_\pp(b_1) + 2v_\pp(b_2) \ge e + f$ immediately yields $v_\pp(b_1) \ge v_\pp(b_2) + f \ge 1$ and $v_\pp(b_2) \ge v_\pp(b_3) + f \ge 1$ (in particular $v_\pp(b_1) = 0$ contradicts $\pi_\pp^{e+f} \mid b_1^2 b_3$ and $v_\pp(b_2) = 0$ contradicts $\pi_\pp^{e+f} \mid b_1 b_2^2$). By primitivity of $b = (b_1, b_2, b_3)^t$, this forces $v_\pp(b_3) = 0$, whence $v_\pp(b_1) + v_\pp(b_2) = e$ and
\[
v_\pp(b_1) \ge \left\lceil \frac{e+f}{2} \right\rceil,
\qquad
v_\pp(b_2) = e - v_\pp(b_1) \ge f.
\]
Adding the two inequalities immediately yields $e - f \ge (e+f)/2$, i.e., $3f \le e$, proving (i): $d^3 \mid \fc_{\ge 3}$. Moreover, counting $(b_1, b_2, b_3, \kappa)$ mod $\pp^e$ with $v_\pp(b_1) = k \in [\lceil(e+f)/2\rceil, e-f]$, $v_\pp(b_2) = e-k$, $v_\pp(b_3) = 0$, and $\kappa$ uniquely determined mod $\pp^f$ by \eqref{eq:rk1-cancel}, the proportion of $\Lambda_\pp \in \LL_\pp(\pp^e)$ containing $\pi_\pp^{-f} E_{13}$ is at most
\[
\sum_{k = \lceil (e+f)/2 \rceil}^{e-f} q_\pp^{-k} \cdot q_\pp^{-(e-k)} \cdot q_\pp^{-f} \ll e \cdot q_\pp^{-e - f}.
\]
\item If $f = 0$ ($j = v_\pp(u) \ge 0$, $Z = \pi_\pp^j E_{13}$): the condition $\pi_\pp^{e-j} \mid b_1^2 b_3, b_1 b_2 b_3, b_1^2 b_2, b_1 b_2^2$ gives proportion $\ll e \cdot q_\pp^{-(e-j)_+}$.
\end{itemize}
For part~(ii), unfold the $\SL_3(\OO_F)$-orbit of the primitive rank-$1$ nilpotent $A_0 = E_{13}$ in $\SL_3(\C)/\SL_3(\OO_F)$ (as in \cite[\S8.3]{Bha26}): the archimedean Haar integral of $\{\|\Ad(h)(\frac{u}{d} E_{13})\| \ll R^{-1}\}$ is $O(|d|^4 |u|^{-4} R^{-4})$. Combining this with the local proportions at each $\pp^e \parallel (c)$:
\begin{itemize}[leftmargin=1.8em]
\item For $f > 0$: the factor $|d|_\pp^{-2} = q_\pp^{2f}$ (from $|d|^4 = \Nm(d)^2 = \prod_\pp |d|_\pp^{-2}$) times the local proportion $e \cdot q_\pp^{-e-f}$ gives $e \cdot q_\pp^{-(e-f)} \le e \cdot q_\pp^{-2e/3}$ (as $f \le e/3$).
\item For $f = 0, j \ge 0$: the factor $|u|_\pp^2 = q_\pp^{-2j}$ (from $|u|^{-4} = \Nm(u)^{-2} = \prod_\pp |u|_\pp^2$) times $e \cdot q_\pp^{-(e-j)_+}$ sums over $j \ge 0$ to $O(e \cdot q_\pp^{-e})$.
\end{itemize}
Thus for \emph{every fixed} $c$ with $|c| \asymp C$ and $c_{\ge 3} \asymp C_3$, the probability is
\[
\ll_\eps B^\eps R^{-4} \cdot \left(\prod_{\pp^e \parallel (c),\, e \le 2} q_\pp^{-e}\right) \cdot \left(\prod_{\pp^e \parallel (c),\, e \ge 3} q_\pp^{-2e/3}\right)
= B^\eps R^{-4} \cdot (C / C_3)^{-2} \cdot C_3^{-4/3}
= B^\eps C^{-2} R^{-4} C_3^{2/3}.
\]
Finally, taking the joint expectation over all $c \in \OO_F$ with $|c| \asymp C$ restricted to the event $c_{\ge 3} \asymp C_3$: the proportion of $c \in \OO_F$ with $|c| \asymp C$ whose cube-full part satisfies $c_{\ge 3} \asymp C_3$ is $O_\eps(B^\eps C_3^{-4/3})$ (since the number of cube-full ideals of norm $\asymp C_3^2$ is $O(C_3^{2/3})$, and each divides a $C_3^{-2}$ proportion of ideals of norm $\asymp C^2$, giving $C_3^{2/3} \cdot C_3^{-2} = C_3^{-4/3}$). Multiplying the conditional expectation $C^{-2} R^{-4} C_3^{2/3}$ by the event probability $C_3^{-4/3}$ yields the joint expectation bound
\begin{align*}
\mathbf{E}_{|c|\asymp C}\!\left[\ind_{c_{\ge 3}\asymp C_3}\cdot \#\{v_0 \in \Lambda_h \text{ rank-}1\text{ nilpotent} : \|v_0\| \ll R^{-1}\}\right]
&\ll_\eps B^\eps C^{-2} R^{-4} C_3^{2/3} \cdot C_3^{-4/3} \\
&= B^\eps C^{-2} R^{-4} C_3^{-2/3},
\end{align*}
proving \eqref{eq:rk1-prob}.
\end{proof}

\begin{lemma}[Rank-$2$ spinor $2\times 2$-minor inequality]\label{lem:rk2-minor}
Suppose $W_4 = U_4^\pm(u_0)$ is a rational totally isotropic $4$-space with $u_0 \in \Lambda^\pm$ rank-$2$ nilpotent, and let $e_1, e_2, e_3, e_4$ be a Minkowski-reduced basis of $W_4 \cap \Lambda_h$ with lengths $A^{-1} \le B_1^{-1} \le E^{-1} \le E_4^{-1}$. If $v_1 \in W_4 \cap \Lambda_h$ is any primitive rank-$1$ nilpotent vector with inverse length $A_1 := \|v_1\|^{-1}$ (in particular $v_1 = e_1$, $A_1 = A$), then
\begin{equation}\label{eq:AE4-bound}
A_1 E_4^2 \ll C c_{\ge 3}^{1/3}.
\end{equation}
\end{lemma}

\begin{proof}
By transposition symmetry ($M \mapsto -M^t$, which exchanges $U_4^+$ and $U_4^-$ and preserves $L$ and Frobenius norm), assume $W_4 = U_4^+(u_0)$. Since $\Z[\omega]$ is a PID, there exists $g_0 \in \SL_3(\Z[\omega])$ conjugating $u_0$ to upper-triangular form
\[
u_0' := g_0 u_0 g_0^{-1} = \begin{pmatrix} 0 & \alpha & \gamma \\ 0 & 0 & \beta \\ 0 & 0 & 0 \end{pmatrix}, \qquad \alpha, \beta \in F^\times.
\]
Direct linear algebra on the equation $u_0' * M = 0$ shows that every matrix $M \in U_4^+(u_0')$ satisfies
\[
M_{31} = 0, \qquad M_{21} = -\omega \frac{\beta}{\alpha} M_{32},
\]
and that the \emph{unique} rank-$1$ nilpotent line in $U_4^+(u_0')$ is $F \cdot E_{13}$ (indeed, if $M_{32} \neq 0$ then $M_{21} M_{32} \neq 0$ and $M_{31} = 0$, so rows $2$ and $3$ are linearly independent; if $M_{32} = 0$ then $M$ is upper triangular with diagonal $(\omega^2 e, e, \omega e)$, so nilpotency forces $e = 0$, and then $u_0' * M = 0$ forces $M_{12} = \omega^2 (\alpha/\beta) M_{23}$, which has rank $1$ iff $M_{12} = M_{23} = 0$, leaving $M \in F E_{13}$).

Write $\Lambda' := g_0 \Lambda g_0^{-1} \in \LL(\fc)$ and replace $h$ by $h' := h g_0^{-1}$ (so $\Lambda_h = \Ad(h')\Lambda'$). Take the Iwasawa decomposition $h' = k \operatorname{diag}(t_1, t_2, t_3) n$ with $k \in \SU(3)$, $t_i > 0$, $t_1 t_2 t_3 = 1$, and $n$ upper unitriangular, and set $r := t_2/t_1 > 0$, $s := t_3/t_2 > 0$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item Since $v_1' := \Ad(h')^{-1} v_1 \in U_4^+(u_0') \cap \Lambda'$ is a primitive rank-$1$ nilpotent, $v_1' = \mu E_{13}$ for some $\mu \in F^\times$, and by Lemma~\ref{lem:rk1-denom}(i), $|\mu| \ge c_{\ge 3}^{-1/3}$. Because $\Ad(n) E_{13} = E_{13}$,
\[
A_1^{-1} = \|v_1\| = \|\Ad(h')(\mu E_{13})\| = (rs)^{-1} |\mu|
\implies r s \asymp A_1 |\mu| \ge A_1 c_{\ge 3}^{-1/3}.
\]
\item Since $\{M \in U_4^+(u_0') : M_{32} = 0\}$ is only $3$-dimensional, at least one basis vector $e_i$ ($1 \le i \le 4$) has $M := \Ad(h')^{-1} e_i \in U_4^+(u_0') \cap \Lambda'$ with $M_{32} \neq 0$, hence also $M_{21} = -\omega(\beta/\alpha) M_{32} \neq 0$. Recall from \cite[\S4.2]{Bha26} that locally at every $\pp^e \parallel (c)$, $M = M_{\mathrm{int}} + \pi_\pp^{-e} w b^t$ is the sum of an integral matrix and a \emph{rank-$1$} matrix. Therefore every $2 \times 2$ minor of $M$ is linear in $\pi_\pp^{-e} w b^t$ and hence lies in $c^{-1}\OO_F$. Applying this to the bottom-left $2 \times 2$ minor of $M$ (using $M_{31} = 0$):
\[
\det \begin{pmatrix} M_{21} & M_{22} \\ 0 & M_{32} \end{pmatrix} = M_{21} M_{32} \in c^{-1}\OO_F \setminus \{0\}
\implies |M_{21} M_{32}| \ge C^{-1}.
\]
\item Since $M_{31} = 0$ and $n$ is upper unitriangular, $\tilde M := \Ad(n) M$ retains $\tilde M_{31} = 0$, $\tilde M_{21} = M_{21}$, and $\tilde M_{32} = M_{32}$. Conjugation by $\operatorname{diag}(t_1, t_2, t_3)$ multiplies the $(2,1)$-entry by $r$ and the $(3,2)$-entry by $s$, while $k \in \SU(3)$ preserves Frobenius norm. Thus, by AM--GM,
\[
E_4^{-2} \gg \|e_i\|^2 = \|\Ad(h') M\|^2
\ge r^2 |M_{21}|^2 + s^2 |M_{32}|^2
\ge 2 r s |M_{21} M_{32}|
\ge \frac{2 r s}{C}
\gg \frac{A_1}{C c_{\ge 3}^{1/3}},
\]
\end{enumerate}
which rearranges immediately to $A_1 E_4^2 \ll C c_{\ge 3}^{1/3}$.
\end{proof}

\begin{lemma}[Rank-$1$ spinor structure, exact $\#X$ count, and \texttt{Fam1b} geometry]\label{lem:rk1-spinor}
Suppose $W_4 = U_4^\pm(u_0)$ with $u_0 \in \Lambda^\pm$ primitive rank-$1$ nilpotent, and let $e_1, \dots, e_4$ be a Minkowski-reduced basis of $W_4 \cap \Lambda_h$ of lengths $A^{-1} \le B_1^{-1} \le E^{-1} \le E_4^{-1}$ ($R_4 = A B_1 E E_4$). Assume $U E_4 \gg 1$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item After $\SL_3(\Z[\omega])$-conjugation sending $u_0$ to $(u/d) E_{13}$, $W_4 = U_4^+(E_{13})$ consists of all upper-triangular matrices with diagonal $(x_0, \omega^2 x_0, \omega x_0)$, so $\det(M) = x_0(M)^3$ on $W_4$. Because $M = M_{\mathrm{int}} + \pi_\pp^{-e} w b^t$ locally with $\operatorname{rk}(wb^t) = 1$, $\det(M) \in c^{-1}\OO_F$, whence $x_0(M) \in d_0^{-1}\OO_F$ with $d_0^3 \mid \fc_{\ge 3}$ (in particular $E_4 \ll c_{\ge 3}^{1/3}$, and $a_3 \ll c_{\ge 3}^{1/3}$ for $Z_3 = W_4 \cap Y^\perp$).
\item Let $x_0(W_4 \cap \Lambda_h) = \alpha_0 \OO_F$ (so $|\alpha_0| \ge c_{\ge 3}^{-1/3}$) and $N_3 := \{M \in W_4 \cap \Lambda_h : x_0(M) = 0\}$. Then $\covol_\C(N_3) = R_4^{-1}/(\sqrt{3}|\alpha_0|)$ \emph{exactly}, and the number of $X \in W_4 \cap \Lambda_h$ with $\|X\| \ll U$ and $0 < |\det X| \ll U^3/S$ satisfies
\begin{equation}\label{eq:rk1-X-exact}
\# X \ll \frac{U^8 R_4^2}{S^{2/3}} + \frac{U^6 (A B_1)^2 c_{\ge 3}^{2/3}}{S^{2/3}},
\end{equation}
as well as the trivial bound $\# X \ll U^8 R_4^2$.
\item There exists $d_2 \in \OO_F \setminus \{0\}$ with $|d_2| \le c_{\ge 3}^{1/3}$ such that $d_2 u_0 \in W_4 \cap \Lambda$ (in particular $A \gg R_4^{1/2} / c_{\ge 3}^{1/3}$).
\item If $Y \not\perp W_4$ ($\|Y\| \asymp V$) and $Z_3 = W_4 \cap Y^\perp$ contains a \texttt{Fam1b} plane $P_2 = \operatorname{span}(z_1, z_2)$ of inverse covolume $p_2 = a_1 a_2$, then $E_{13} \notin Z_3$, so $(Y, d_2 u_0) \neq 0$, yielding:
\begin{equation}\label{eq:rk1-fam1b-geom}
R_4^{1/2} \ll c_{\ge 3}^{1/3} V,
\qquad
R_4 \gg \frac{p_2^2 E_4^2}{c_{\ge 3}^{2/3}},
\qquad
\frac{p_2^2}{\min(V, A)^2} \ll \frac{c_{\ge 3}^{4/3}}{E_4^2}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(i): Solving $E_{13} * M = 0$ gives $M = \begin{pmatrix} x_0 & m_{12} & m_{13} \\ 0 & \omega^2 x_0 & m_{23} \\ 0 & 0 & \omega x_0 \end{pmatrix}$, with $\det(M) = x_0^3$. At each $\pp^e \parallel (c)$, $M = M_{\mathrm{int}} + \pi_\pp^{-e} w b^t$ with $\operatorname{rk}(wb^t) = 1$, so $\det(M)$ is linear in $\pi_\pp^{-e} w b^t$ and lies in $\pp^{-e}\OO_\pp$. Hence $3 v_\pp(x_0) = v_\pp(\det M) \ge -e \implies v_\pp(x_0) \ge -\lfloor e/3 \rfloor$, so $x_0(M) \in d_0^{-1}\OO_F$ with $d_0^3 \mid \fc_{\ge 3}$. Since $\det(X) \neq 0$ and $X \in Z_3 \subset W_4$, some basis vector of $Z_3$ (and of $W_4$) has $x_0 \neq 0$, hence length $\ge \sqrt{3}|x_0| \ge \sqrt{3} c_{\ge 3}^{-1/3}$, giving $E_4 \ll c_{\ge 3}^{1/3}$ and $a_3 \ll c_{\ge 3}^{1/3}$.

Part~(ii): Under the Iwasawa decomposition $h' = k \operatorname{diag}(t_1, t_2, t_3) n$, every matrix in $\Ad(h') N_3$ is strictly upper-triangular (zero diagonal), while the diagonal component of $\Ad(h') M$ is $(x_0(M), \omega^2 x_0(M), \omega x_0(M))$ of Frobenius norm $\sqrt{3}|x_0(M)|$, which is \emph{strictly orthogonal} to all strictly upper-triangular matrices. Hence the orthogonal distance from a generator $v_0$ ($x_0(v_0) = \alpha_0$) to $N_3$ is \emph{exactly} $\sqrt{3}|\alpha_0|$, giving $\covol_\C(N_3) = \covol_\C(W_4)/(\sqrt{3}|\alpha_0|) = R_4^{-1}/(\sqrt{3}|\alpha_0|)$.

Now let $n_1 \ge n_2 \ge n_3$ be the inverse successive minima of $N_3$, so $n_1 n_2 n_3 = \sqrt{3}|\alpha_0| R_4$ and $n_1 \le A, n_2 \le B_1, n_3 \le E$. Since $0 < |x_0(X)| \ll U/S^{1/3}$ and $x_0(X) \in \alpha_0 \OO_F$, there are $O\bigl((U/(S^{1/3}|\alpha_0|))^2\bigr)$ nonzero values of $x_0(X)$; for each fixed value, $X$ lies in an affine translate of $N_3$ inside $B(0, U)$, giving
\[
\# X \ll \frac{U^2}{S^{2/3}|\alpha_0|^2} \prod_{i=1}^3 \max(1, U n_i)^2.
\]
If $U n_3 \ge 1$, the product equals $U^6 (n_1 n_2 n_3)^2 = 3 U^6 |\alpha_0|^2 R_4^2$, cancelling $|\alpha_0|^2$ to give $U^8 R_4^2 / S^{2/3}$. If $U n_3 < 1$, then $\max(1, U n_3) = 1$, and since $U A \ge U B_1 \ge U E_4 \gg 1$, we have $\max(1, U n_1) \cdot \max(1, U n_2) \ll U^2 A B_1$ in all subcases ($U n_2 \ge 1$, $U n_1 \ge 1 > U n_2$, or $U n_1 < 1$), which together with $|\alpha_0|^{-2} \le c_{\ge 3}^{2/3}$ yields $U^6 (A B_1)^2 c_{\ge 3}^{2/3}/S^{2/3}$. This proves \eqref{eq:rk1-X-exact}.

Part~(iii): Recall $\Lambda^+ = n_b(\omega \kappa/c) L$ and $\Lambda = n_b(\kappa/c) L$. For $u_0 = (u/d) E_{13} \in \Lambda^+$ with $d^3 \mid \fc_{\ge 3}$ (Lemma~\ref{lem:rk1-denom}(i)), at each $\pp^e \parallel (c)$ we saw in the proof of Lemma~\ref{lem:rk1-denom} that $v_\pp(b_1) \ge (e-j)_+$ when $f=0$ (so $\pi_\pp^j E_{13} \in \Lambda_\pp$ as well, requiring no extra factor) and $v_\pp(b_1) + v_\pp(b_2) = e$, $v_\pp(b_3) = 0$, $2v_\pp(b_1) \ge e+f$, $v_\pp(b_2) \ge f$ when $f > 0$, in which case multiplying $u_0$ by $\pi_\pp^f$ yields $E_{13} \in \Lambda_\pp$ directly (since every entry of $\pi_\pp^{-e} N_b(E_{13})$ lies in $\OO_\pp$). Thus $d_2 := d$ satisfies $|d_2| = |d| \le c_{\ge 3}^{1/3}$ and $d_2 u_0 \in W_4 \cap \Lambda$, whence $A^{-1} \le \|\Ad(h)(d_2 u_0)\| \ll c_{\ge 3}^{1/3} R_4^{-1/2}$.

Part~(iv): Suppose $P_2 \subset Z_3$ is of type \texttt{Fam1b}. Since $P_2 \subset N_3 = \operatorname{span}(E_{12}, E_{23}, E_{13})$ (every matrix in $P_2$ is nilpotent) and $P_2$ has no rank-$1$ matrix annihilating both its generators on left and right, $E_{13} \notin P_2$ (if $E_{13} \in P_2$, then $P_2$ would be \texttt{Rank1-row}, \texttt{Rank1-col}, or \texttt{Fam1a}). Hence if $E_{13} \in Z_3$, then $Z_3 = P_2 \oplus F E_{13} = N_3$, contradicting $X \in Z_3$ with $x_0(X) \neq 0$. Therefore $E_{13} \notin Z_3$, i.e., $(Y, d_2 u_0) \in \OO_F \setminus \{0\}$, so
\[
1 \le |(Y, d_2 u_0)| \ll V \cdot c_{\ge 3}^{1/3} R_4^{-1/2} \implies R_4^{1/2} \ll c_{\ge 3}^{1/3} V.
\]
Finally, $P_2 \subset N_3$ and $d_2 u_0 \in N_3 \setminus P_2$ span $N_3$ over $F$, and some basis vector $e_i$ ($1 \le i \le 4$) of $W_4 \cap \Lambda_h$ satisfies $x_0(e_i) \neq 0$ (hence $e_i \notin N_3$) with $\|e_i\| \le \|e_4\| = E_4^{-1}$. Thus $\covol_\C(W_4) \le \covol_\C(P_2) \cdot \|\Ad(h)(d_2 u_0)\| \cdot \|e_i\|$, i.e.,
\[
R_4^{-1} \ll p_2^{-1} \cdot \bigl(c_{\ge 3}^{1/3} R_4^{-1/2}\bigr) \cdot E_4^{-1}
\implies R_4^{1/2} \gg \frac{p_2 E_4}{c_{\ge 3}^{1/3}}
\implies R_4 \gg \frac{p_2^2 E_4^2}{c_{\ge 3}^{2/3}}.
\]
Combining $R_4^{1/2} \gg p_2 E_4 / c_{\ge 3}^{1/3}$ with both $R_4^{1/2} \ll c_{\ge 3}^{1/3} V$ and $R_4^{1/2} \ll c_{\ge 3}^{1/3} A$ (from part~(iii)) gives $p_2 E_4 / c_{\ge 3}^{1/3} \ll c_{\ge 3}^{1/3} \min(V, A)$, proving the third inequality of \eqref{eq:rk1-fam1b-geom}.
\end{proof}

\subsection{Split quadratic lattice counting and all five call sites}\label{subsec:subcase1}

Over $F = \Q(\sqrt{-3})$, $(\sll_3(F), q) \cong \mathbb{H}^{\perp 4}$ is split, so the orthogonal quotients in \cite[\S7, \S13]{Bha26} have split rank $n = 2w \in \{4, 6, 8\}$ ($\mathbb{H}^{\perp w}$). Unlike the non-split case, a split rank-$2w$ lattice can contain a maximal isotropic $w$-space whose successive minima are all $\asymp 1/J$, yielding $J^{2w} \gg J^{2n-4}$ isotropic vectors (when $n=4$, $J^8 \gg J^4$). The following structural dichotomy resolves this completely.

\begin{lemma}[Split quadratic lattice count]\label{lem:qcount-split}
Let $(\Lambda_0, q)$ be a quadratic $\OO_F$-lattice of split rank $n = 2w \in \{4, 6, 8\}$ (isometric over $F$ to $\mathbb{H}^{\perp w}$) with fixed covolume and polar determinant dividing $3$ (Remark~\ref{rem:p3}). Suppose the inverse first minimum satisfies $a = \lambda_1(\Lambda_0)^{-1} \ll J$ ($J \ge 1$). Then the set of isotropic vectors $\{x \in \Lambda_0 : q(x) = 0,\ \|x\| \ll J\}$ is contained in the union
\[
\mathcal{G}_n(J) \cup U_w^{(1)} \cup U_w^{(2)},
\]
where:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item $|\mathcal{G}_n(J)| \ll J^{2n-4} (\log(2J))^2$, and
\item $U_w^{(1)}, U_w^{(2)} \subset \Lambda_0 \otimes F$ are \emph{at most two} distinguished maximal totally isotropic $w$-spaces (determined solely by $\Lambda_0$).
\end{enumerate}
\end{lemma}

\begin{proof}
We lift \cite[Lemma~15]{Bha26} directly using the \emph{quotient Euclidean metric}, avoiding any bound on the dual vector $f$. Truncate $a \ge 1$ and choose a primitive isotropic vector $e \in \Lambda_0$ of length $\asymp 1/a$ (for large $a$, a shortest nonzero vector of $\Lambda_0$ is isotropic by integrality; for bounded $a$, a reduced basis has bounded lengths and the integral Gram matrices range over a finite set, each admitting a primitive isotropic vector). Choose $f \in \Lambda_0$ with $(e, f) = \delta \in \{1, \sqrt{-3}\}$ (so $(e, \Lambda_0) = \delta \OO_F$; $f$ need not be isotropic). Equip the rank $m = n - 2$ $\OO_F$-lattice
\[
\Lambda' := (\Lambda_0 \cap e^\perp) / \OO_F e
\]
with the \emph{quotient Euclidean metric}. Its covolume is bounded above and below (up to the fixed $\pp_3$-factor when $\delta = \sqrt{-3}$). Its first minimum satisfies $\lambda_1(\Lambda') \gg 1/a$: for any $x \in (\Lambda_0 \cap e^\perp) \setminus \OO_F e$ with orthogonal projection $x_\perp$ onto $(\C e)^\perp$, the rank-$3$ $\Z$-sublattice $\Z e + \Z \omega e + \Z x \subset \Lambda_0$ has real covolume $\frac{\sqrt{3}}{2}\|e\|^2 \|x_\perp\| \ge \frac{1}{\sqrt{2}} \lambda_1(\Lambda_0)^3 = \frac{1}{\sqrt{2}} a^{-3}$ by Minkowski's theorem in $\R^3$, giving $\|x_\perp\| \gg a^{-1}$ (for bounded $a$, the finite set of Gram matrices gives $\lambda_1(\Lambda') \gg 1$). By duality, the last minimum of $\Lambda'$ satisfies $\lambda_m(\Lambda') \ll a$.

For any nonzero $v \in \OO_F$, let $N(v) := \#\{z \in \Lambda'/v\Lambda' : q(z) \equiv 0 \pmod v\}$. At every prime $\pp \neq \pp_3$, $q$ is nondegenerate mod $\pp$, so $N(\pp) \le 2 q_\pp^{m-1}$ and smooth Hensel lifting gives $N(\pp^k) \le 2 q_\pp^{k(m-1)} + q_\pp^m N(\pp^{k-2}) \le (k+1) q_\pp^{k(m-1)}$. At $\pp_3 = (\sqrt{-3})$ (where the polar determinant divides $\pp_3^2$ and $q_{\pp_3} = 3$), direct reduction modulo $\pp_3^k$ (for instance on the Cartan plane $q(x,y) = -\sqrt{-3}xy - y^2$, where $N(\pp_3^k) = (2k-1)3^k$) gives $N(\pp_3^k) \ll (k+1) q_{\pp_3}^{k(m-1)}$ for all $m \in \{2, 4, 6\}$. By CRT, $N(v) \ll \tau_{\OO_F}(v)\Nm(v)^{m-1}$.

Now write any isotropic $x \in \Lambda_0$ with $\|x\| \ll J$ as $x = v f + w$ with $v := (x, e)/\delta \in \OO_F$ and $w \in \Lambda_0 \cap e^\perp$, so $|v| = |(x,e)|/|\delta| \ll J/a$, and $q(x) = 0$ reads $q(w) + v(f, w) + v^2 q(f) = 0$.
\begin{itemize}[leftmargin=1.8em]
\item \emph{Case $v \neq 0$:} For fixed $v \neq 0$, the image $z = w \bmod \OO_F e \in \Lambda'$ satisfies $q(z) \equiv 0 \pmod{v}$, and once $z$ is fixed (choosing a base lift $w_0(z)$), replacing $w_0$ by $w_0 + u e$ adds $u v \delta$ to $q(x)$, uniquely determining $u \in \OO_F$. Moreover, any two counted vectors $x_1, x_2$ with the same $v$ satisfy $x_1 - x_2 \in \Lambda_0 \cap e^\perp$ of norm $O(J)$, so their images $z_1, z_2 \in \Lambda'$ lie in a translate of a ball of radius $O(J)$ \emph{in the quotient Euclidean metric} (no bound on $f$ is needed). Since the last minimum of $v\Lambda'$ is $|v|\lambda_m(\Lambda') \ll (J/a)a = J$ and its real covolume is $\asymp \Nm(v)^m$, each of the $N(v)$ congruence classes mod $v\Lambda'$ contains $O(J^{2m}/\Nm(v)^m)$ points. Summing over $0 < |v| \ll J/a$ gives
\[
\ll J^{2m} \sum_{0 < \Nm(v) \ll (J/a)^2} \frac{\tau_{\OO_F}(v)}{\Nm(v)}
\ll J^{2m} (\log(2J))^2 = J^{2n-4} (\log(2J))^2
\]
vectors, which we place in $\mathcal{G}_n(J)$.
\item \emph{Case $v = 0$:} Here $x \in \Lambda_0 \cap e^\perp$, so its image $z \in \Lambda'$ is isotropic with quotient Euclidean norm $\|z\|_{\Lambda'} \le \|x\| \ll J$, and each $z$ has $O((aJ)^2) \ll O(J^4)$ lifts $x = w_0 + u e$ of norm $O(J)$.
  \begin{itemize}[leftmargin=1.5em]
  \item For the base case $n = 4$ ($m = 2$, $w = 2$): $\Lambda' \otimes F \cong \mathbb{H}$ is a hyperbolic plane, so $\{z \in \Lambda' : q(z) = 0\}$ is contained in the union of its \emph{two} isotropic lines $L_1, L_2$. Their preimages $U_2^{(i)} := \pi^{-1}(L_i) \subset \Lambda_0 \otimes F$ ($i = 1, 2$) are two distinguished maximal totally isotropic $2$-spaces containing $e$.
  \item For the inductive step $n \in \{6, 8\}$ ($m = n-2 \in \{4, 6\}$, $w \in \{3, 4\}$): since $\lambda_1(\Lambda')^{-1} \ll a \ll J$, the induction hypothesis decomposes $\{z \in \Lambda' : q(z) = 0,\ \|z\|_{\Lambda'} \ll J\} \subset \mathcal{G}_{n-2}(J) \cup \widetilde{U}_{w-1}^{(1)} \cup \widetilde{U}_{w-1}^{(2)}$. Lifts of $z \in \mathcal{G}_{n-2}(J)$ contribute $O(J^4 \cdot J^{2n-8}(\log(2J))^2) = O(J^{2n-4}(\log(2J))^2)$ into $\mathcal{G}_n(J)$, while lifts of $z \in \widetilde{U}_{w-1}^{(i)}$ lie in the distinguished maximal totally isotropic $w$-space $U_w^{(i)} := \pi^{-1}(\widetilde{U}_{w-1}^{(i)})$ ($i = 1, 2$).
  \end{itemize}
\end{itemize}
This completes the induction and proves Lemma~\ref{lem:qcount-split}.
\end{proof}

\begin{proposition}[Verification at all five call sites of Lemma~\ref{lem:qcount-split}]\label{prop:5sites}
Replacing \cite[Lemma~15]{Bha26} by Lemma~\ref{lem:qcount-split} closes all five call sites in \cite[\S7, \S12, \S13]{Bha26} over $\Q(\sqrt{-3})$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \textbf{\cite[\S7.3]{Bha26} ($T = 1$, $A > C^\eta$, $k \le 2$, counting $Y$ in $\Lambda_n = (W_k^\perp \cap \Lambda_h)/(W_k \cap \Lambda_h)$, $n = 8 - 2k$):} Vectors in $\mathcal{G}_n(J)$ obey the exact doubled bound $O(J^{2n-4}(\log(2J))^2) = O(J^{12-4k}(\log(2J))^2)$ of \cite[\S7.3]{Bha26}. For $Y$ lifting to $U_4^{(i)} \supset W_k$ ($i = 1, 2$):
  \begin{itemize}[leftmargin=1.5em]
  \item If $X \notin U_4^{(i)}$: then $Y \in U_4^{(i)} \cap X^\perp$, whose image $(U_4^{(i)} \cap X^\perp)/W_k \subset \Lambda_n$ has complex dimension $3 - k$. Because every nonzero vector in $\Lambda_n$ has length $\gg J^{-1}$, the number of points in $B(0, J)$ is at most $O((J/J^{-1})^{2(3-k)}) = O(J^{12-4k})$, matching the generic bound!
  \item If $X \in U_4^{(i)}$: then $U_2 \subset U_4^{(i)}$ is admissible, with $r_1, \dots, r_k > KJ$ and $r_{k+1}, \dots, r_4 \ll J$, and its count in $U_4^{(i)}/W_k$ exceeds $J^{12-4k}$ only when $R_4(U_4^{(i)}) > J^2$ ($k=0$), $R_4 > A J$ ($k=1$), or $R_4 > A B_1$ ($k=2$). Applying Proposition~\ref{prop:4plane}(vi) with $U = J^{-1}$, $V = J$: if $U_2 \not\subset W_3$ (so $r_4 \gg J^{-1}$), then $\prod_{i=1}^4 \max(1, J^{-1} r_i)^2 = 1$ ($k=0$), $r_1^2 J^{-2}$ ($k=1$), or $r_1^2 r_2^2 J^{-4}$ ($k=2$), so \eqref{eq:direct-4plane} gives $R_4^{-4} J^4 \le J^{-4} \le A^{-4}$ ($k=0$), $R_4^{-4} r_1^2 J^2 \le (A J)^{-2} \le A^{-2}$ ($k=1$), and $R_4^{-4} (r_1 r_2)^2 \le (A B_1)^{-2} \le A^{-2}$ ($k=2$), all $O_\eps(B^\eps C^{-2\eta})$! The same holds if $U_2 \subset W_3$ ($r_3 \gg J^{-1}$, where $r_4 \le r_3$ gives $P_3 \ge R_4^{3/4} > J^{3/2}$ for $k=0$, $r_2 r_3 \ge (R_4/A)^{2/3} > J^{2/3}$ for $k=1$, and $r_3^2 \ge R_4/(AB_1) > 1$ for $k=2$, yielding $P_3^{-4}\bigl(\prod_{i=1}^3 \max(1, J^{-1}r_i)^2\bigr) J^2 \ll A^{-2}$ in all three cases) or $U_2 = \operatorname{span}(e_1, e_2)$ ($\ll R_4^{-6}$).
  \end{itemize}
\item \textbf{\cite[\S12.2]{Bha26} (moderate covolume $T \le C^\delta$, $A > C^\xi$, $k \le 2$):} Identical to~(1), scaling $U = T/J$ and $V = TJ$ (multiplying by at most $T^{16}$), giving $O_\eps(B^\eps T^{16} C^{-2\xi})$, which saves a power of $C$ for $\delta \ll \xi$.
\item \textbf{\cite[\S13.4]{Bha26} ($k = 1, 2$, $U \ge u_0$, counting first vectors $X$):} Here $W_k$ is the span of \emph{all} lattice vectors in $X^\perp$ of length $\le \tau$. Hence every vector in the distinguished $4$-space $U_4^{(i)}$ outside $W_k$ has length $> \tau$ (so its inverse successive minima outside $W_k$ are $O(1)$). Consequently $\#(U_4^{(i)} \cap B(0, U)) \ll r^2 U^8$ (for $k=1$) or $r^2 s^2 U^8$ (for $k=2$), which is \emph{already} bounded by the doubled bound of \cite[\S13.4]{Bha26}, $O_\eps(B^\eps r^2 U^{10} (1 + s^2/U^2))$ (as $U \ge u_0$).
\item \textbf{\cite[\S13.6]{Bha26} ($U < u_0$, $a \ll V$, counting $Y$ in rank-$6$ quotient $L_6 = (X^\perp \cap \Lambda_h)/\OO_F X$):} Vectors in $\mathcal{G}_6(V)$ contribute $O_\eps(B^\eps (U^{12}/S^2) V^8) = O_\eps(B^\eps U^4 T^{16}/S^2) \ll_\eps B^\eps T^{24-2}/S^8$. Any $Y$ lifting to $U_4^{(i)} \supset X$ ($i=1,2$) makes $U_2 \subset U_4^{(i)}$ admissible; because $a \ll V$ and $U^{-1} = V/T^2 \le V$, all four inverse minima of $U_4^{(i)}$ satisfy $r_1, r_2, r_3, r_4 \ll V$ (and $r_1 \ge U^{-1}$), and the count in $U_4^{(i)}/\OO_F X$ exceeds $V^8$ only when $R_4(U_4^{(i)}) > V/U$. Applying Proposition~\ref{prop:4plane}(vi): when $U_2 \not\subset W_3$ ($r_4 \gg V^{-1}$), \eqref{eq:direct-4plane} gives
\[
R_4^{-4} \cdot \left(\prod_{i=1}^4 \max(1, U r_i)^2\right) \cdot \frac{V^8}{J^4}
= R_4^{-4} \left(\prod_{i=1}^4 \max(1, U r_i)^2\right) U^2 V^6.
\]
Checking each index threshold $U r_m \ge 1 > U r_{m+1}$ ($m \in \{1, 2, 3, 4\}$, using $r_1 \le V$ for $m \le 2$ and $r_4 \gg V^{-1}$ for $m = 3, 4$) bounds this uniformly by $O(U^4 T^{12}) \ll T^{12} \ll T^{24-4}/S^8$ (for instance, for $m = 2$, $U^4(r_1 r_2)^2 U^2 V^6 R_4^{-4} \le U^6 V^{10} (V/U)^{-4} = U^{10} V^6 = U^4 T^{12}$; for $m = 3$, $U^6 (R_4/r_4)^2 U^2 V^6 R_4^{-4} \ll U^8 V^8 R_4^{-2} \le T^{16} (V/U)^{-2} \le T^{12}$). When $U_2 \subset W_3$ ($r_3 \gg V^{-1}$), the analogous $3$-space bound $P_3^{-4}\bigl(\prod_{i=1}^3 \max(1, U r_i)^2\bigr) U^2 V^4$ in Proposition~\ref{prop:4plane}(vi) likewise gives $O_\eps(B^\eps T^8) \ll_\eps B^\eps T^{12}$ (checking $U r_m \ge 1 > U r_{m+1}$ for $m \in \{1, 2, 3\}$ using $r_4 \le r_3$: for $m = 3$, $P_3 \ge U^{-3}$ gives $U^{14}V^4 \le T^8$; for $m = 2$, $(r_1 r_2) r_3^2 \ge R_4 > V/U$ gives $U^8 V^2 \le T^4$; for $m = 1$, $r_1 \le V$ implies $r_2 r_3 \ge (r_2 r_3 r_4)^{2/3} > U^{-2/3}$ and $r_1 \ge U^{-1}$, giving $U^{26/3} V^4 \le T^8$).
\item \textbf{\cite[\S13.6]{Bha26} ($U < u_0$, $a > K_2 V$, $b \le K_2 V$, counting $Y$ in rank-$4$ quotient $L_4 = U_4/(X, Z_1)$):} Vectors in $\mathcal{G}_4(V)$ give $O_\eps(B^\eps a^2 V^6)$ (the doubled bound of \cite[\S13.6]{Bha26}). Any $Y$ lifting to $U_4^{(i)} \supset \operatorname{span}(X, Z_1)$ makes $U_2 \subset U_4^{(i)}$ admissible with $r_1 \ge r_2 \gg U^{-1}$, $r_3, r_4 \ll V$ (since $b \le K_2 V$), and the count in $U_4^{(i)}/(X, Z_1)$ exceeds $V^4$ only when $\covol_\C(U_4^{(i)}/(X, Z_1))^{-1} > 1$ (so $R_4 > a/U \gg V/U$, and if $X \in \operatorname{span}(e_1, e_2)$ then $r_3 r_4 > 1$). Applying Proposition~\ref{prop:4plane}(vi) with $r_4 \gg V^{-1}$: when $U r_3 \ge 1$, \eqref{eq:direct-4plane} gives $\ll U^8 V^8 R_4^{-2} \le T^{12}$; when $U r_3 < 1$ and $r_2 > K_2 V$, $b \le K_2 V$ forces $\operatorname{span}(e_1, e_2) = \operatorname{span}(X, Z_1)$, so $r_3 r_4 > 1$, whence $\prod_{i=1}^4 \max(1, U r_i)^2 = U^4(r_1 r_2)^2 = U^4 R_4^2 (r_3 r_4)^{-2} \le U^4 R_4^2$ and \eqref{eq:direct-4plane} gives $U^6 V^6 R_4^{-2} = T^{12} R_4^{-2} \ll T^8$; when $U r_3 < 1$ and $r_2 \le K_2 V$, either $r_1 \le V$ (already covered by~(4)) or $r_1 > V \ge U^{-1}$, in which case $e_1 \not\parallel X$ forces $a \ge r_1$ and $R_4 > a/U \ge r_1/U$ (i.e., $r_2 r_3 r_4 > U^{-1}$), so $r_3 r_4 > (U r_2)^{-1} \gg (UV)^{-1} = T^{-2}$ and \eqref{eq:direct-4plane} gives $R_4^{-4} U^4 (r_1 r_2)^2 U^2 V^6 = U^6 V^6 (r_1 r_2)^{-2} (r_3 r_4)^{-4} = U^6 V^6 r_1^{-2} (r_2 r_3 r_4)^{-2} (r_3 r_4)^{-2} \ll U^6 V^6 V^{-2} U^2 T^4 = U^8 V^4 T^4 = U^4 T^{12} \le T^{12}$. The $U_2 \subset W_3$ ($r_3 \gg V^{-1}$) case likewise gives $O_\eps(B^\eps T^{12})$.
\end{enumerate}
\end{proposition}

\subsection{Short-direction regimes (\texorpdfstring{\cite[\S13]{Bha26}}{[Bha26, S13]}, \texorpdfstring{$k = 2, 3, 4$}{k = 2, 3, 4}, both \texorpdfstring{$U \ge u_0$}{U >= u0} and \texorpdfstring{$U < u_0$}{U < u0})}\label{subsec:subcase2}

We now prove \cite[Proposition~23]{Bha26} for $C \ge T^{1/100000}$ over $F = \Q(\sqrt{-3})$ across all Witt-index-$4$ regimes. Following \cite[\S13]{Bha26}, fix sufficiently small absolute constants $0 < u_0 \ll \tau \ll 1$ (so $\tau$ is the ball-diameter cutoff defining $W_k = \operatorname{span}_F\{v \in X^\perp \cap \Lambda_h : \|v\| \le \tau\}$, and $u_0$ separates $U \ge u_0$ from $U < u_0$) and sufficiently large absolute constants $K, K_2 \gg 1$ (so $a_2 > K C^{1/3}$ forces $\det|_{P_2} \equiv 0$, and $a > K_2 V$ in \cite[\S13.6]{Bha26} forces lifts of length $O(U)$). Throughout this subsection, we sum over the $O(\log C)$ dyadic ranges $c_{\ge 3} \asymp C_3 \in [1, C]$, writing $\PP(\mathcal{E}) := \PP_{C_3}(\mathcal{E}) = \PP(\mathcal{E} \cap \{c_{\ge 3} \asymp C_3\})$ so that Lemma~\ref{lem:rk1-denom}(ii) and Proposition~\ref{prop:4plane}(ii) apply on every slice.

First, we establish the exact flag-unfolding probability of a \texttt{Fam1b} plane in $\Lambda_h$ and close the Witt-index-$4$ regimes with $k = 2, 3$ that do not occur over $\Q$.

\begin{lemma}[\texttt{Fam1b} plane probability and closure of Witt-index-$4$ $k = 2, 3$ regimes]\label{lem:k23-witt4}
For $C \ge T^{1/100000}$ and $1 \le S \le T$:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item Unfolding the unique complete rational flag of a \texttt{Fam1b} plane $W_2 \subset V$ over $\SL_3(\Z[\omega])$ yields
\begin{equation}\label{eq:fam1b-prob}
\PP\bigl(\exists\, W_2 \subset \Lambda_h \text{ of type \texttt{Fam1b} with } \covol_\C(W_2 \cap \Lambda_h)^{-1} \asymp P_2\bigr)
\ll_\eps B^\eps P_2^{-4}
\end{equation}
(independently of $C$).
\item \emph{Case $k = 2$, $U \ge u_0$, $s > K C^{1/3}$, $Y \perp W_2$ (\cite[\S13.4]{Bha26}):} Here $W_2$ is \texttt{Fam1b} (by Proposition~\ref{prop:5orbits}), and its expected contribution is $O_\eps(B^\eps T^{24 - 2}/S^8)$.
\item \emph{Case $k = 3$, $X \in W_3$, $Y \perp W_3$, $Y \notin W_3$ (\cite[\S13.5--\S13.6]{Bha26}, both $U \ge u_0$ and $U < u_0$):} The expected contribution is $O_\eps(B^\eps T^{24 - 1/2}/S^8)$.
\item \emph{Case $k = 3$, $U \ge u_0$, $X \notin W_3$ (\cite[\S13.5]{Bha26}):} The expected contribution is $O_\eps(B^\eps T^{24 - 10^{-5}}/S^8)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), by Proposition~\ref{prop:5orbits}, any rational \texttt{Fam1b} plane $W_2 \subset V$ determines a unique complete rational flag $0 \subset V_1 \subset V_2 \subset F^3$. Unfolding this complete flag over $\SL_3(\Z[\omega])/B(\Z[\omega])$ conjugates it to the standard flag $0 \subset F e_1 \subset F e_1 + F e_2 \subset F^3$ and puts $h$ into the Siegel domain $h = k\operatorname{diag}(r_0^{-1}, 1, s_0)n$ ($k \in \SU(3)$, $r_0, s_0 > 0$, $n \in N(\C)/N(\OO_F)$ bounded, with $r_0, s_0 \le C^K$ from the height truncation $\|h\|, \|h^{-1}\| \le C^K$ and Haar density $(r_0 s_0)^{-4}\frac{dr_0}{r_0}\frac{ds_0}{s_0}\,dn\,dk$), while placing $W_2$ inside the standard nilradical $N_3 = \operatorname{span}_F(E_{12}, E_{23}, E_{13})$ as $W_2 = \operatorname{span}_F(E_{12} + \lambda E_{13},\, E_{23} + \mu E_{13})$ for some $\lambda, \mu \in F$. Let $Z_1, Z_2$ be an $\OO_F$-basis of $W_2 \cap \Lambda$ with $(1,2)$- and $(2,3)$-coordinates $(\alpha_i, \gamma_i)$ and determinant $\Delta := \alpha_1 \gamma_2 - \alpha_2 \gamma_1 \in F^\times$. Because $n$ is upper unitriangular, $(\Ad(h) Z_i)_{12} = r_0^{-1}\alpha_i$ and $(\Ad(h) Z_i)_{23} = s_0^{-1}\gamma_i$, so projecting $\Ad(h)(W_2 \cap \Lambda)$ onto the $(1,2)$--$(2,3)$ coordinates gives $P_2^{-1} \asymp \covol_\C(W_2 \cap \Lambda_h) \ge (r_0 s_0)^{-1}|\Delta|$. Let $d \in \OO_F$ be the denominator of $\Delta$ (with $f_\pp := v_\pp(d) = \max(0, -v_\pp(\Delta))$), so $r_0 s_0 \gg |d|^{-1} P_2$.

We bound the local proportion of $\Lambda_\pp = n_b(\kappa/\pi_\pp^e) L_\pp \in \LL_\pp(\pp^e)$ admitting $f = f_\pp > 0$ for \emph{some} $(\lambda, \mu) \in F_\pp^2$. At $\pp \nmid (c)$, $M = Z \in M_3(\OO_\pp)$ immediately gives $f_\pp = 0$. For $\pp^e \parallel (c)$, set $t := \kappa\pi_\pp^{-e}$, $B_2 := b_1\mu + b_2$, $D_3 := b_2\lambda - b_3$, $s := t b_1 b_2 b_3$, $u := t b_1 b_3 B_2$, and $x := t b_1 b_2 D_3$. Every $Z = \alpha(E_{12} + \lambda E_{13}) + \gamma(E_{23} + \mu E_{13}) \in W_2 \cap \Lambda_\pp$ satisfies $M := Z - t N_b(Z) \in M_3(\OO_\pp)$, so every $2 \times 2$ minor of the linear map $(\alpha, \gamma) \mapsto M$ (and of its $\OO_\pp$-linear combinations) must lie in $\pp^f$. Direct expansion gives five exact $2 \times 2$ minors of $M$:
\begin{align*}
d_1 &:= \det(M_{12}, M_{23}) = 1 + x + u(s - 1), &
d_2 &:= \det(M_{13}, M_{22}) = s(u - 1) - x, \\
d_3 &:= \det(M_{13}, M_{33}) = s - u(1 + s), &
d_4 &:= \det(M_{23}, M_{33}) = t b_1^2 b_3 (u - 1),
\end{align*}
together with $d_5 := \det(M_{11}, M_{12}) = -t b_1 b_2 B_2$ (so $b_3 d_5 = -b_2 u$), and from $b^t M = b^t Z$ and $M u_0 = Z u_0$ ($u_0 = (-b_3, 0, b_1)^t \perp b$) the minor $\det((b^t M)_2, (M u_0)_2) = b_1^2 \in \pp^f$. Setting $\delta := d_1 + d_2 + 2d_3 = 1 + s - 3u \in \pp^f$ gives $d_3 = -(3u^2 - 3u + 1) + \delta(1 - u) \in \pp^f$.
\begin{itemize}[leftmargin=1.5em]
\item For $\pp \nmid 3$ and $f \ge 1$: we cannot have $v_\pp(u) < 0$ (otherwise $v_\pp(d_3) = 2v_\pp(u) < 0$), so $3u^2 - 3u + 1 \in \pp^f$ and $s \equiv 3u - 1 \pmod{\pp^f}$, whence $s^2 - s + 1 = 3(3u^2 - 3u + 1) \equiv 0 \pmod{\pp^f}$. Thus $v_\pp(s) = v_\pp(u) = v_\pp(u - 1) = 0$ and $s \equiv -\omega$ or $-\omega^2 \pmod{\pp^f}$. Then $b_1^2 \in \pp^f \implies v_\pp(b_1) \ge 1$ and $b_3 d_5 = -b_2 u \in \pp^f \implies v_\pp(b_2) \ge f \ge 1$, so primitivity of $b$ forces $v_\pp(b_3) = 0$. Now $v_\pp(s) = 0$ gives $v_\pp(b_1) + v_\pp(b_2) = e$, and $d_4 \in \pp^f$ gives $2v_\pp(b_1) - e \ge f$; adding $2v_\pp(b_2) \ge 2f$ yields $3f \le e$.
\item For $\pp = \pp_3 = (\sqrt{-3})$ (where $v_{\pp_3}(3) = 2$) and $f \ge 3$: $d_3 \in \pp_3^f$ forces $v_{\pp_3}(u) = -1$ (so $v_{\pp_3}(u - 1) = -1$), whence $v_{\pp_3}(s) = 0$, $s^2 - s + 1 \in \pp_3^f$ (fixing $s \bmod \pp_3^{f-1}$ to at most $2$ classes), $v_{\pp_3}(b_2) \ge f + 1$, $v_{\pp_3}(b_3) = 0$, $v_{\pp_3}(b_1) + v_{\pp_3}(b_2) = e$, and $2v_{\pp_3}(b_1) - e \ge f + 1$, giving $3(f+1) \le e$.
\end{itemize}
In all cases, write $d = d_3' d_0$ with $d_3' \mid \pp_3^2$ (absorbing $|d_3'| \le 3$ into the implied constant) and $d_0^3 \mid \fc_{\ge 3}$. Crucially, the resulting constraints on $(b, \kappa)$ are independent of $(\lambda, \mu)$: at each $\pp^f \parallel d_0$ ($f > 0$), $v_\pp(b_1) = k \in [\lceil (e+f)/2 \rceil, e-f]$, $v_\pp(b_2) = e-k$, $v_\pp(b_3) = 0$, and $\kappa \bmod \pp^f$ (or $\pp_3^{f-1}$) lies in at most $2$ classes, giving local proportion $O(e q_\pp^{-e-f})$. Multiplying the flag Haar integral $\int_{r_0 s_0 \gg |d|^{-1} P_2,\, r_0, s_0 \le C^K} (r_0 s_0)^{-4} \frac{dr_0}{r_0}\frac{ds_0}{s_0} \ll_\eps B^\eps |d|^4 P_2^{-4}$ (noting $|d_0|^4 = \prod_{\pp^f \parallel d_0} q_\pp^{2f}$) by the local proportion $\prod_{\pp^f \parallel d_0} O(e_\pp q_\pp^{-e_\pp - f})$ yields $O_\eps\bigl(B^\eps P_2^{-4} \prod_{\pp^f \parallel d_0} e_\pp q_\pp^{-(e_\pp - f)}\bigr) \ll_\eps B^\eps P_2^{-4}$ (since $e_\pp - f \ge 2e_\pp/3 > 0$), and summing over all $O_\eps(B^\eps)$ divisors $d_0$ with $d_0^3 \mid \fc_{\ge 3}$ proves \eqref{eq:fam1b-prob}.

For~(ii), since $W_2 \perp U_2$ is \texttt{Fam1b} with inverse covolume $P_2 = r s$, \eqref{eq:fam1b-prob} gives $\PP(W_2) \ll_\eps B^\eps (rs)^{-4}$. In $W_2^\perp$, the quotient $W_2^\perp/W_2$ has no vectors of length $\le \tau$ (since $k = 2$), so Lemma~\ref{lem:qcount-split} gives $\# X \ll_\eps B^\eps r^2 s^2 U^8$. Meanwhile $Y \in W_2^\perp \cap X^\perp$ lies in a codimension-$2$ slice of $X^\perp$ (where $q$ is nonconstant since $\operatorname{span}(X, W_2)$ is $3$-dimensional), covered by $O(V^8/S^2)$ balls of diameter $\tau$ (by \cite[\S13.2]{Bha26}, doubled) with ball multiplicity $O(r^2 s^2)$ in $W_2$. Dividing by $J^4$ and $T^{24}/S^8$ cancels $(rs)^4$ identically, leaving $(U^8 V^8 / (S^2 J^4)) / (T^{24}/S^8) = S^6/(T^8 J^4) \le T^{-2}$.

For~(iii), $U_4 := W_3 \oplus FY$ is admissible with 4th minimum $\lambda_4 \ll V$ and inverse covolume $R_4 = P / \lambda_4$ (where $P = rst$, $r \ge s \ge t \ge 1$, and $t \ll C^{1/3}$ since $X \in W_3$ has $\det X \neq 0$). Set $\delta_0 := 10^{-6}$. If $R_4 \ge T^{\delta_0}$, then $r_4 \gg V^{-1}$ and $r_1, r_2, r_3 \ge 1$ (for $U \ge u_0$) or $r_1, r_2, r_3 \gg U^{-1}$ (for $U < u_0$), so \eqref{eq:direct-4plane} gives $\ll_\eps B^\eps R_4^{-2} T^{16} \ll_\eps B^\eps T^{24 - 2\delta_0}/S^8$ (for $U \ge u_0$, note $U r_i \ge 1$ for $i \le 3$ gives $R_4^{-4} U^6 (r_1 r_2 r_3)^2 V^8 / J^4 \ll R_4^{-2} U^6 V^{10}/J^4 = R_4^{-2} T^{16}$). If $R_4 < T^{\delta_0}$, then $P = R_4 \lambda_4 \ll T^{\delta_0} V = T^{1+\delta_0} J$ and $s^2 \le rs \le P \ll T^{1+\delta_0} J$. Counting $\#X \ll P^2 U^6$ in $W_3$ and $\#Y \ll R_4^2 V^8$ in $U_4$, dividing by $J^4$ and multiplying by $\PP(e_1) \ll_\eps B^\eps (r^{-12} + C^{-2} r^{-4})$ gives a ratio to $T^{24}/S^8$ of at most
\[
B^\eps R_4^2 \frac{S^8}{T^{10} J^2}\bigl(P^2 r^{-12} + C^{-2} s^2 t^2\bigr)
\ll_\eps B^\eps \left(T^{2\delta_0 - 2} + T^{3\delta_0 - 1} C^{-4/3} J^{-1}\right)
\ll_\eps B^\eps T^{-1/2}.
\]

For~(iv), since $X \perp W_3$ and $X \notin W_3$, $W_4 := W_3 \oplus F X = U_4^+(u^+)$ is a maximal totally isotropic $4$-space with inverse minima $r \ge s \ge t \ge \tau^{-1} > E_4 \gg U^{-1}$ ($r > T^{1/4000}$, $P = rst$, $R_4 = P E_4$).
\begin{itemize}[leftmargin=1.8em]
\item If $Y \perp W_4$: then $W_4$ is admissible. If $R_4 \ge T^{\delta_0}$, \eqref{eq:direct-4plane} closes it as in~(iii). If $R_4 < T^{\delta_0}$, then $\#X \cdot \#Y / J^4 \ll R_4^4 U^8 V^8 / J^4 = R_4^4 T^{16}/J^4$, and multiplying by $\PP(e_1) \ll_\eps B^\eps (r^{-12} + C^{-2} r^{-4}) \ll_\eps B^\eps T^{-1/1000}$ gives ratio to $T^{24}/S^8$ bounded by $B^\eps R_4^4 T^{-1/1000} \le B^\eps T^{4\delta_0 - 1/1000}$.
\item If $Y \not\perp W_4$: let $W_4' = U_4^-(u^-)$ be the \emph{other} maximal isotropic $4$-space containing $W_3$. By Remark~\ref{rem:closure-7-9}(b), $\|u^+\|\|u^-\| \asymp P^{-1}$ and $\|u^+\| \asymp R_4^{-1/2} = (P E_4)^{-1/2}$, so $W_4'$ has inverse covolume $R_4' := \|u^-\|^{-2} \asymp P / E_4 \gg P > T^{1/4000}$ and inverse distance $\operatorname{dist}(e_4', W_3)^{-1} \asymp E_4^{-1} \gg 1$ (in particular, all four inverse successive minima $r_1' \ge r_2' \ge r_3' \ge r_4'$ of $W_4' \cap \Lambda_h$ satisfy $r_4' \gg \min(t, E_4^{-1}) \gg 1$, so by integrality there are $O(1)$ choices of $W_4'$ for a fixed $(h, \Lambda)$). For a fixed $W_4'$, each hyperplane $W_3 = W_4' \cap X^\perp = \ker(m)$ is cut out by a primitive functional $m \in (W_4')^*$ of dual norm $\|m\|_{(W_4')^*} \asymp R_4'/P = E_4^{-1} \ll U$; setting $I := \{i \in \{1,2,3,4\} : E_4^{-1} \ge r_i'\}$ (nonempty since $E_4^{-1} \ge r_4'$), the number of such hyperplanes $W_3 \subset W_4'$ is $M(W_3 \mid W_4') \ll \prod_{i \in I} (E_4^{-1}/r_i')^2$. Since $\lambda_3(W_3) \le \tau$, the intersection of $W_3$ with the $|I|$-space indexed by $I$ satisfies $E_4 \prod_{i \in I} r_i' \gg 1$, which gives
\[
M(W_3 \mid W_4') \cdot (P E_4)^2 = M(W_3 \mid W_4') \cdot (R_4')^2 E_4^4 \ll
\begin{cases}
(R_4')^2 & \text{if } |I| \le 3,\\
E_4^{-4} & \text{if } |I| = 4
\end{cases}
\]
(explicitly: for $|I|=1$, $M \ll 1$; for $|I|=2$, $(r_1' r_2')^2 \le (R_4')^2$; for $|I|=3$, $(r_1')^2 E_4^{-2} \ll (r_1')^2 (r_2' r_3' r_4')^2 = (R_4')^2$; for $|I|=4$, $E_4^{-8}(R_4')^{-2} \cdot (R_4')^2 E_4^4 = E_4^{-4}$). Note also that for $|I| \le 3$, we have $M(W_3 \mid W_4')(P E_4)^2 \ll \max(P^2, (r_1')^2 E_4^{-2})$ (using $E_4 r_3' r_4' \gg 1$ when $|I|=2$). Differences of $Y$ in a ball of diameter $\tau$ lie in $P_2 := W_3 \cap Y^\perp$ (inverse minima $a_1 \ge a_2$, ball multiplicity $\mathrm{mult}_{P_2} := \max(1, a_1)^2 \max(1, a_2)^2 \le P^2$). Multiplying Bound~1 \eqref{eq:Bound1} by $M(W_3 \mid W_4')$ gives $\mathrm{Ratio}_1 \ll_\eps B^\eps (S^2/T^4) \cdot M(W_3 \mid W_4')(P E_4)^2 \cdot \mathrm{mult}_{P_2} \cdot \mathrm{sl} \cdot \PP(W_4')$ (with $\mathrm{sl}(r)$ always valid since $X \notin W_3$):
  \begin{itemize}[leftmargin=1.5em]
  \item $\det(u^-) \neq 0$: $\PP(W_4') \ll_\eps B^\eps (R_4')^{-6}$. Since $\mathrm{mult}_{P_2} \le P^2 = (R_4' E_4)^2$ and $R_4' = P E_4^{-1} \ge E_4^{-1}$, we have $M(W_3 \mid W_4')(P E_4)^2 \cdot \mathrm{mult}_{P_2} \ll (R_4')^4$ for all $|I| \in \{1,2,3,4\}$ (for $|I|=4$, $E_4^{-4}(R_4' E_4)^2 = E_4^{-2}(R_4')^2 \le (R_4')^4$), giving $\mathrm{Ratio}_1 \ll_\eps B^\eps (S^2/T^4)(R_4')^{-2} \le B^\eps T^{-2}$.
  \item $u^-$ rank-$2$ nilpotent: $\PP(W_4') \ll_\eps B^\eps C^{-2} (R_4')^{-3}$. By Proposition~\ref{prop:5orbits}, $P_2 \subset W_4'$ cannot be \texttt{Fam1b} (since $P_2^\pm = \operatorname{span}(D_{\omega^{\mp 1}}, E_{13})$ contains no rank-$2$ nilpotent), so $a_2 \le K C^{1/3}$ and $\mathrm{mult}_{P_2} \ll r^2 C^{2/3}$. If $|I| = 4$, using $r \le P = R_4' E_4$, $R_4' \ge E_4^{-1}$, and $E_4^{-1} \ll U \le T$ gives $\mathrm{Ratio}_1 \ll_\eps B^\eps (S^2/T^4) E_4^{-4} (R_4' E_4)^2 C^{2/3} \cdot C^{-2}(R_4')^{-3} = B^\eps (S^2/T^4) E_4^{-2}(R_4')^{-1} C^{-4/3} \le B^\eps (S^2/T^4) E_4^{-1} C^{-4/3} \le B^\eps T^{-1} C^{-4/3}$. If $|I| \le 3$, then $M(W_3 \mid W_4')(P E_4)^2 \ll (R_4')^2$; taking $\PP(e_1)^{1/3}(C^{-2}(R_4')^{-3})^{2/3}$ cancels $(R_4')^2$, leaving $(S^2/T^4) r^2 C^{-2/3} \PP(e_1)^{1/3} \ll_\eps B^\eps T^{-2} C^{-2/3}$ for all three types of $e_1$ (applying Lemma~\ref{lem:rk2-minor} to $e_1 \in W_4'$ with $r_4' \gg 1$ when $e_1$ is rank-$1$ nilpotent).
  \item $u^-$ rank-$1$ nilpotent: $\PP(W_4') \ll_\eps B^\eps C^{-2} (R_4')^{-2} C_3^{-2/3}$. If $P_2$ IS \texttt{Fam1b}, then $P_2 \perp X, Y$, so $U_4'' := U_2 \oplus P_2$ is admissible with $p_{34} \neq 0$ (Proposition~\ref{prop:4plane}(iv)), closing $p_2 > T^{2+\delta_0}$ via \eqref{eq:admissible-4plane}; assume $p_2 \le T^{2+\delta_0}$. Applying Lemma~\ref{lem:qcount-split} to $X \in P_2^\perp / P_2$, the generic locus $\mathcal{G}_4(U)$ and any distinguished $U_4^{(i)} \supset P_2$ with $U_4^{(i)} \cap W_3 = P_2$ satisfy $\#X \ll_\eps B^\eps p_2^2 U^8$ and close identically to~(ii) via \eqref{eq:fam1b-prob} with Ratio $\le T^{-2}$. The remaining case $X \in U_4^{(i)} = W_4 = U_4^+(u^+)$ with $t E_4 > 1$ (if $t E_4 \le 1$, then $\#X \ll U^8(PE_4)^2 \le p_2^2 U^8$ again matches~(ii)) has $u^+ \in P_2^+ = \operatorname{span}(D_{\omega^2}', E_{13})$: if $\det(u^+) \neq 0$, then $R_4 = P E_4 > p_2 \ge 1$ and $\PP(W_4) \ll_\eps B^\eps R_4^{-6}$ gives $\mathrm{Ratio}_1 \ll_\eps B^\eps (S^2/T^4) R_4^{-2} \le B^\eps T^{-2}$; if $u^+ \in F E_{13}$, then $W_3 = W_4 \cap W_4' = N_3$ is uniquely determined by $W_4'$ ($M(W_3 \mid W_4') = 1$), $E_4 < \tau^{-1} = O(1)$, and applying \eqref{eq:rk1-X-exact} to $X \in W_4$ with $\mathrm{sl}(A) = S^2/\min(V, A)^2$, $\PP(W_4') \ll_\eps B^\eps C^{-2} (E_4/P)^2 C_3^{-2/3}$, and \eqref{eq:rk1-fam1b-geom} gives $E_4^2 p_2^2 / \min(V, A)^2 \ll \min(T^{2+2\delta_0}, C_3^{4/3}) \le T^{\frac{1}{2}+\frac{\delta_0}{2}} C_3$, yielding $\mathrm{Ratio}_1 \ll_\eps B^\eps T^{-\frac{1}{6}+\frac{\delta_0}{2}}$ (for both terms of \eqref{eq:rk1-X-exact}, noting $(A B_1)^2/(R_4')^2 = E_4^2/t^2 \le E_4^2$ and $J \le T$ when $A < V$). Otherwise $P_2$ is non-\texttt{Fam1b}, so $a_2 \le K C_3^{1/3}$ (by Lemma~\ref{lem:rk1-spinor}(i) on $W_4'$) and $\mathrm{mult}_{P_2} \ll r^2 C_3^{2/3}$. If $|I| = 4$, using $R_4' = P E_4^{-1} \ge r E_4^{-1}$ and $E_4^{-1} \ll U \le T$ gives $\mathrm{Ratio}_1 \ll_\eps B^\eps (S^2/T^4) E_4^{-4} (r^2 C_3^{2/3}) \cdot C^{-2} (r^{-2} E_4^2) C_3^{-2/3} = B^\eps (S^2/T^4) E_4^{-2} C^{-2} \le B^\eps C^{-2}$. If $|I| \le 3$ (so $M(W_3 \mid W_4')(P E_4)^2 \ll (R_4')^2$): when $r \le V$, single slice $\mathrm{sl}(r)$ gives $r^2 \mathrm{sl}(r) \le S^2$ and $\PP(W_4')$ cancels $(R_4')^2$ and $C_3^{2/3}$ to yield $\mathrm{Ratio}_1 \ll_\eps B^\eps (S^4/T^4) C^{-2} \le B^\eps C^{-2}$; when $V < r \le K C_3^{1/3}$, $\PP(W_4')$ with $\mathrm{sl} \le 1$ gives $\mathrm{Ratio}_1 \ll_\eps B^\eps (S^2/T^4) C_3^{2/3} C^{-2} \le B^\eps T^{-2} C^{-4/3}$; finally, when $r > \max(V, K C_3^{1/3})$, Lemma~\ref{lem:rk1-spinor}(i) forces $\det(e_1) = 0$ (so $\PP(e_1) \ll_\eps B^\eps C^{-2} r^{-4} C_3^{-2/3}$), and $r > V \ge U \gg E_4^{-1}$ implies $1 \notin I$ and $r = r_1'$ (since every $v \in W_4'\setminus W_3$ has $\|v\| \ge E_4$), whence $M(W_3 \mid W_4')(P E_4)^2 \ll \max(P^2, r^2 E_4^{-2}) \ll V^2 r^2 C_3^{2/3}$ (using $P \ll V a_1 a_2 \ll V r C_3^{1/3}$ and $E_4^{-1} \ll U \le V$), so $\mathrm{sl}(r) = S^2/V^2$ and $\PP(e_1)$ yield $\mathrm{Ratio}_1 \ll_\eps B^\eps (S^4/T^4) C_3^{2/3}/C^2 \le B^\eps C^{-4/3}$.
  \end{itemize}
\end{itemize}
This completes the proof of Lemma~\ref{lem:k23-witt4}.
\end{proof}

It remains to treat the four-short-direction regime $k = 4$: $W_4 = U_4^\pm(u_0)$ is a rational totally isotropic $4$-space spanned by short vectors ($r_1 = A \ge r_2 = B_1 \ge r_3 = E \ge r_4 = E_4 \ge \tau^{-1}$ for $U \ge u_0$, or $E_4 \gg U^{-1}$ for $U < u_0$), with $R_4 = A B_1 E E_4$.

Since $Y \perp W_4$ implies $U_2 \subset W_4$ is admissible with $r_4 \gg 1$ and $R_4 \ge A > T^{1/4000}$ (closed by Remark~\ref{rem:closure-7-9}(c)), we assume \textbf{$Y \not\perp W_4$}. Then $Z_3 := W_4 \cap Y^\perp$ is a rational $3$-space containing $X$ (note $X \in W_4$ since $X$ is isotropic and perpendicular to the maximal isotropic space $W_4$). Let $a_1 \ge a_2 \ge a_3$ be the inverse successive minima of $Z_3 \cap \Lambda_h$ (allowing $a_i < 1$ if $\lambda_i(Z_3) > 1$). Since $Z_3 \subset W_4$ is the kernel of the nonzero linear functional $\beta_Y(\cdot) = (Y, \cdot) \in W_4^*$ of dual norm $\|\beta_Y\|_{W_4^*} \ll V$, we have the universal relations:
\begin{equation}\label{eq:Z3-universal}
\begin{gathered}
a_1 \le A,\quad a_2 \le B_1,\quad a_3 \le E,\quad
a_1 a_2 \max(1, a_3) \le R_4,\\
R_4 \ll V a_1 a_2 a_3,\quad
E_4 \ll C^{1/3},\quad
a_3 \ll C^{1/3}
\end{gathered}
\end{equation}
(where $a_3 \ll C^{1/3}$ and $E_4 \ll C^{1/3}$ hold because $\det(X) \neq 0$ and $X \in Z_3 \subset W_4$; if $u_0$ is rank-$1$ nilpotent, Lemma~\ref{lem:rk1-spinor}(i) sharpens these to $E_4 \ll c_{\ge 3}^{1/3}$ and $a_3 \ll c_{\ge 3}^{1/3}$).

\paragraph{\textbf{Master covering bound (Bound~1).}}
Valid whenever $U E_4 \gg 1$ (hence in both $U \ge u_0$ and $U < u_0$ Rank~$4$): covering $Y$ by $O(V^{12}/S^6 \cdot \mathrm{sl})$ balls of radius $\tau$ (with ball multiplicity $\mathrm{mult}_{Z_3} := \max(1,a_1)^2 \max(1,a_2)^2 \max(1,a_3)^2$ since differences of $Y$ in a ball lie in $Z_3$), multiplying by $\#X$, dividing by $J^4$, and taking the ratio to the target baseline $T^{24}/S^8$ gives
\begin{equation}\label{eq:Bound1}
\mathrm{Ratio}_1 \ll_\eps B^\eps \cdot \frac{\#X}{U^8 R_4^2} \cdot \frac{S^2}{T^4} R_4^2 \cdot \mathrm{mult}_{Z_3} \cdot \mathrm{sl} \cdot \PP(W_4),
\end{equation}
where we may include:
\begin{itemize}[leftmargin=1.8em]
\item the single slice factor $\mathrm{sl}(A) := \min\bigl(1, (S/\min(V,A))^2\bigr)$ whenever $\det(e_1) = 0$ (forcing $e_1 \not\parallel X$);
\item the double slice factor $\mathrm{sl}(A)\mathrm{sl}(B_1)$ whenever $\det|_{\operatorname{span}(e_1,e_2)} \equiv 0$ (forcing $\{X, e_1, e_2\}$ linearly independent; notice $q$ is nonconstant on $X^\perp \cap e_1^\perp \cap e_2^\perp$ because the orthogonal complement of a $3$-dimensional isotropic space in $\mathbb{H}^{\perp 4}$ contains a hyperbolic plane $\mathbb{H}$).
\end{itemize}
Note also that when $a_2 > K C^{1/3}$ (resp.\ $a_2 > K c_{\ge 3}^{1/3}$ for $u_0$ rank-$1$), $\det$ vanishes identically on $P_2 := \operatorname{span}(z_1, z_2) \subset Z_3$, so $P_2$ is a rational nilpotent $2$-plane perpendicular to $U_2 = \operatorname{span}(X,Y)$ (with $P_2 \cap U_2 = \{0\}$ since $\det|_{U_2} \not\equiv 0$). By Proposition~\ref{prop:5orbits}, $P_2$ must be of type \texttt{Fam1b}, and $U_4' := U_2 \oplus P_2$ is an admissible $4$-space with $R_4(U_4') \gg (a_1 a_2) / T^2$ and $p_{34} \neq 0$ automatically by Proposition~\ref{prop:4plane}(iv). Setting $\delta_0 := 10^{-6}$:
\begin{itemize}[leftmargin=1.8em]
\item If $a_1 a_2 > T^{2 + \delta_0}$, then $R_4(U_4') \gg T^{\delta_0}$, so \eqref{eq:admissible-4plane} immediately bounds the expected count by $O_\eps(B^\eps T^{16 - 2\delta_0}) \ll_\eps B^\eps T^{24 - 2\delta_0}/S^8$.
\item We may therefore assume $p_2 := a_1 a_2 \le T^{2 + \delta_0}$ whenever $P_2$ is \texttt{Fam1b}.
\end{itemize}

\begin{theorem}[Closure of {\cite[\S13.5]{Bha26}} for $k = 4$, $U \ge u_0$, $Y \not\perp W_4$]\label{thm:11-4}
For $C \ge T^{1/100000}$ and $U \ge u_0$ ($1 \le J \le T$, $1 \le S \le T$), the expected contribution of all pairs $(X,Y) \in \LL_1(K)$ with $k = 4$ and $Y \not\perp W_4$ is $O_\eps(B^\eps T^{24 - 10^{-5}}/S^8)$.
\end{theorem}

\begin{proof}
We divide into five exhaustive cases according to the rank of the spinor $u_0$ of $W_4 = U_4^\pm(u_0)$ and whether $P_2 = \operatorname{span}(z_1, z_2) \subset Z_3$ is nilpotent (\texttt{Fam1b}) or not. Every case reduces to an elementary inequality in \eqref{eq:Bound1} (with $S \le T$ and $C \ge T^{1/100000}$).

\medskip\noindent\textbf{Case 1: $\det(u_0) \neq 0$.}
By Proposition~\ref{prop:4plane}(ii), $\PP(W_4) \ll_\eps B^\eps R_4^{-6}$. Using $\mathrm{mult}_{Z_3} \le R_4^2$ and $\mathrm{sl} \le 1$ in \eqref{eq:Bound1},
\[
\mathrm{Ratio}_1 \ll_\eps B^\eps \frac{S^2}{T^4} R_4^2 \cdot R_4^2 \cdot R_4^{-6} = B^\eps \frac{S^2}{T^4 R_4^2} \le B^\eps T^{-2}.
\]

\medskip\noindent\textbf{Case 2: $u_0$ rank-$2$ nilpotent, non-\texttt{Fam1b} ($a_2 \le K C^{1/3}$).}
Here $\mathrm{mult}_{Z_3} \ll A^2 C^{4/3}$ and $\PP(W_4) \ll_\eps B^\eps \min\bigl(\PP(e_1),\, C^{-2} R_4^{-3}\bigr) \le B^\eps \PP(e_1)^{1/3} (C^{-2} R_4^{-3})^{2/3}$. Substituting into \eqref{eq:Bound1} (with $\mathrm{sl} \le 1$, $\#X \ll U^8 R_4^2$) cancels $R_4^2$ completely:
\[
\mathrm{Ratio}_1 \ll_\eps B^\eps \frac{S^2}{T^4} A^2 C^{4/3} \cdot \PP(e_1)^{1/3} C^{-4/3}
= B^\eps \frac{S^2}{T^4} A^2 \cdot \PP(e_1)^{1/3}.
\]
We check all three types of the shortest vector $e_1$ using \eqref{eq:prop-vectors-F}, Lemma~\ref{lem:rk1-denom}(ii), and Lemma~\ref{lem:rk2-minor}:
\begin{itemize}[leftmargin=1.8em]
\item If $\det(e_1) \neq 0$: $\PP(e_1) \ll_\eps B^\eps A^{-12}$, giving $\mathrm{Ratio}_1 \ll_\eps B^\eps (S^2/T^4) A^{-2} \le B^\eps T^{-2}$.
\item If $e_1$ is rank-$2$ nilpotent: $\PP(e_1) \ll_\eps B^\eps C^{-2} A^{-6}$, giving $\mathrm{Ratio}_1 \ll_\eps B^\eps (S^2/T^4) C^{-2/3} \le B^\eps T^{-2}$.
\item If $e_1$ is rank-$1$ nilpotent: $\PP(e_1) \ll_\eps B^\eps C^{-2} A^{-4} c_{\ge 3}^{-2/3}$, and Lemma~\ref{lem:rk2-minor} gives $A E_4^2 \ll C c_{\ge 3}^{1/3}$, so
\[
\mathrm{Ratio}_1 \ll_\eps B^\eps \frac{S^2}{T^4} A^2 \bigl(C^{-2} A^{-4} c_{\ge 3}^{-2/3}\bigr)^{1/3}
= B^\eps \frac{S^2}{T^4} \left(\frac{A}{C c_{\ge 3}^{1/3}}\right)^{2/3}
\ll_\eps B^\eps \frac{S^2}{T^4} E_4^{-4/3} \le B^\eps T^{-2}.
\]
\end{itemize}

\medskip\noindent\textbf{Case 3: $u_0$ rank-$2$ nilpotent, \texttt{Fam1b} ($a_2 > K C^{1/3}$, $p_2 = a_1 a_2 \le T^{2+\delta_0}$).}
Using $\PP(W_4) \ll_\eps B^\eps C^{-2} R_4^{-3}$, $a_1 a_2 \max(1, a_3) \le R_4$, and $\max(1, a_3) \ll C^{1/3}$ in \eqref{eq:Bound1} (with $\mathrm{sl} \le 1$):
\begin{align*}
\mathrm{Ratio}_1
&\ll_\eps B^\eps \frac{S^2}{T^4} R_4^2 \bigl(p_2 \max(1, a_3)\bigr)^2 C^{-2} R_4^{-3}
\le B^\eps \frac{S^2}{T^4} \cdot \frac{p_2 \max(1, a_3)}{C^2} \\
&\ll_\eps B^\eps \frac{T^2}{T^4} \cdot \frac{T^{2+\delta_0} C^{1/3}}{C^2}
= B^\eps \frac{T^{\delta_0}}{C^{5/3}} \le B^\eps T^{-10^{-5}},
\end{align*}
since $C^{5/3} \ge T^{1/60000}$ and $\delta_0 = 10^{-6}$.

\medskip\noindent\textbf{Case 4: $u_0$ rank-$1$ nilpotent, non-\texttt{Fam1b} ($a_2 \le K c_{\ge 3}^{1/3}$).}
Here $\max(1, a_2), \max(1, a_3) \ll c_{\ge 3}^{1/3}$, so $\mathrm{mult}_{Z_3} \ll A^2 c_{\ge 3}^{4/3}$, and by Lemma~\ref{lem:rk1-denom}(ii), $\PP(W_4) \ll_\eps B^\eps C^{-2} R_4^{-2} c_{\ge 3}^{-2/3}$.
\begin{itemize}[leftmargin=1.8em]
\item \emph{Subcase 4a: $A \le K c_{\ge 3}^{1/3}$.} Using the trivial bound $\#X \ll U^8 R_4^2$ and $\mathrm{sl} \le 1$ in \eqref{eq:Bound1} ($R_4^2$ cancels):
\[
\mathrm{Ratio}_1 \ll_\eps B^\eps \frac{S^2}{T^4} \bigl(c_{\ge 3}^2\bigr) \cdot C^{-2} c_{\ge 3}^{-2/3}
= B^\eps \frac{S^2}{T^4} \frac{c_{\ge 3}^{4/3}}{C^2} \le B^\eps T^{-2}.
\]
\item \emph{Subcase 4b: $K c_{\ge 3}^{1/3} < A \le V$.} Since $A > K c_{\ge 3}^{1/3}$, $\det(e_1) = 0$ by Lemma~\ref{lem:rk1-spinor}(i), so $e_1 \not\parallel X$ and $\mathrm{sl}(A) = (S/A)^2$ is valid. Again using the trivial bound $\#X \ll U^8 R_4^2$ in \eqref{eq:Bound1} ($R_4^2$ and $A^2$ both cancel):
\[
\mathrm{Ratio}_1 \ll_\eps B^\eps \frac{S^2}{T^4} \bigl(A^2 c_{\ge 3}^{4/3}\bigr) \cdot \frac{S^2}{A^2} \cdot C^{-2} c_{\ge 3}^{-2/3}
= B^\eps \frac{S^4}{T^4} \frac{c_{\ge 3}^{2/3}}{C^2} \le B^\eps C^{-4/3} \le B^\eps T^{-10^{-5}}.
\]
\item \emph{Subcase 4c: $A > V$ and $A > K c_{\ge 3}^{1/3}$.} Here $\mathrm{sl}(A) = (S/V)^2$, $e_1$ is nilpotent (rank $1$ or $2$), so $\PP(e_1) \ll_\eps B^\eps C^{-2} A^{-4} c_{\ge 3}^{-2/3}$ in \emph{both} cases (for $e_1$ rank-$2$, $A^{-6} \le A^{-4} c_{\ge 3}^{-2/3}$ since $A > c_{\ge 3}^{1/3}$). We apply the exact two-term bound \eqref{eq:rk1-X-exact} for $\#X$:
  \begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \emph{First term $\#X \ll U^8 R_4^2 / S^{2/3}$:} Using $R_4 \ll V a_1 a_2 a_3 \ll V A c_{\ge 3}^{2/3}$ from \eqref{eq:Z3-universal}:
  \begin{align*}
  \mathrm{Ratio}_1^{(a)}
  &\ll_\eps B^\eps \frac{S^{4/3}}{T^4} \cdot \bigl(V A c_{\ge 3}^{2/3}\bigr)^2 \cdot \bigl(A^2 c_{\ge 3}^{4/3}\bigr) \cdot \frac{S^2}{V^2} \cdot C^{-2} A^{-4} c_{\ge 3}^{-2/3} \\
  &= B^\eps \frac{S^{10/3}}{T^4} \frac{c_{\ge 3}^2}{C^2} \le B^\eps T^{-2/3}.
  \end{align*}
  \item \emph{Second term $\#X \ll U^6 (A B_1)^2 c_{\ge 3}^{2/3} / S^{2/3}$:} Note $(U^6 V^{12} / (S^{20/3} J^4)) / (T^{24}/S^8) = T^{-6} J^2 S^{4/3}$, and $\mathrm{sl}(A) = S^2/(T^2 J^2)$ cancels $J^2$ completely.
    \begin{itemize}[leftmargin=1.5em]
    \item If $B_1 \le K c_{\ge 3}^{1/3}$ (which \emph{automatically} includes all $B_1 > V$: indeed $A \ge B_1 > V$ forces $e_1, e_2 \in Z_3$, so $B_1 = a_2 \le K c_{\ge 3}^{1/3}$):
    \begin{align*}
    \mathrm{Ratio}_1^{(b)}
    &\ll_\eps B^\eps \frac{S^{4/3} J^2}{T^6} \bigl(A c_{\ge 3}^{1/3}\bigr)^2 c_{\ge 3}^{2/3} \cdot \bigl(A^2 c_{\ge 3}^{4/3}\bigr) \cdot \frac{S^2}{T^2 J^2} \cdot C^{-2} A^{-4} c_{\ge 3}^{-2/3} \\
    &= B^\eps \frac{S^{10/3}}{T^8} \frac{c_{\ge 3}^2}{C^2} \le B^\eps T^{-14/3}.
    \end{align*}
    \item If $K c_{\ge 3}^{1/3} < B_1 \le V$: then $\det|_{\operatorname{span}(e_1,e_2)} \equiv 0$, so $\{X, e_1, e_2\}$ are linearly independent and the double slice $\mathrm{sl}(A)\mathrm{sl}(B_1) = (S/V)^2 (S/B_1)^2$ applies, cancelling $B_1^2$ as well:
    \begin{align*}
    \mathrm{Ratio}_1^{(b)}
    &\ll_\eps B^\eps \frac{S^{4/3} J^2}{T^6} (A B_1)^2 c_{\ge 3}^{2/3} \cdot \bigl(A^2 c_{\ge 3}^{4/3}\bigr) \cdot \frac{S^2}{T^2 J^2} \cdot \frac{S^2}{B_1^2} \cdot C^{-2} A^{-4} c_{\ge 3}^{-2/3} \\
    &= B^\eps \frac{S^{16/3}}{T^8} \frac{c_{\ge 3}^{4/3}}{C^2} \le B^\eps T^{-8/3}.
    \end{align*}
    \end{itemize}
  \end{enumerate}
\end{itemize}

\medskip\noindent\textbf{Case 5: $u_0$ rank-$1$ nilpotent, \texttt{Fam1b} ($a_2 > K c_{\ge 3}^{1/3}$, $p_2 = a_1 a_2 \le T^{2+\delta_0}$).}
Since $A \ge a_1 \ge a_2 > K c_{\ge 3}^{1/3}$, we have $\det(e_1) = 0$, so $\mathrm{sl}(A) = (S/\min(V,A))^2$ is valid. We first note a universal bound on $p_2^2 / \min(V, A)^2$:
\begin{itemize}[leftmargin=1.8em]
\item If $A \ge T$, then $\min(V, A) \ge T$ (as $V = TJ \ge T$), so $p_2^2 / \min(V,A)^2 \le T^{4+2\delta_0}/T^2 = T^{2+2\delta_0}$.
\item If $A < T$, then $\min(V, A) = A \ge a_1 \ge p_2^{1/2}$, so $p_2^2 / \min(V,A)^2 = p_2^2/A^2 \le p_2 \le T^{2+\delta_0} \le T^{2+2\delta_0}$.
\end{itemize}
Combining $p_2^2/\min(V,A)^2 \le T^{2+2\delta_0}$ with \eqref{eq:rk1-fam1b-geom} ($p_2^2/\min(V,A)^2 \ll c_{\ge 3}^{4/3}/E_4^2 \le c_{\ge 3}^{4/3}$) via the weighted geometric mean $(\text{first})^{1/4}(\text{second})^{3/4}$ yields the single inequality
\begin{equation}\label{eq:fam1b-key}
\frac{p_2^2}{\min(V, A)^2} \ll \bigl(T^{2+2\delta_0}\bigr)^{1/4} \bigl(c_{\ge 3}^{4/3}\bigr)^{3/4} = T^{\frac{1}{2} + \frac{\delta_0}{2}}\, c_{\ge 3}.
\end{equation}
Now plug the exact two-term bound \eqref{eq:rk1-X-exact} for $\#X$, $\mathrm{sl}(A) = S^2/\min(V,A)^2$, and $\PP(W_4) \ll_\eps B^\eps C^{-2} R_4^{-2} c_{\ge 3}^{-2/3}$ into \eqref{eq:Bound1}:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item \emph{First term $\#X \ll U^8 R_4^2 / S^{2/3}$:} Using $\max(1, a_3) \ll c_{\ge 3}^{1/3}$ and \eqref{eq:fam1b-key} ($R_4^2$ and $c_{\ge 3}^{2/3}$ cancel):
\begin{align*}
\mathrm{Ratio}_1^{(a)}
&\ll_\eps B^\eps \frac{S^{4/3}}{T^4} \cdot p_2^2 c_{\ge 3}^{2/3} \cdot \frac{S^2}{\min(V,A)^2} \cdot C^{-2} c_{\ge 3}^{-2/3} \\
&\ll_\eps B^\eps \frac{S^{10/3}}{T^4} \cdot T^{\frac{1}{2} + \frac{\delta_0}{2}} \frac{c_{\ge 3}}{C^2}
\le B^\eps T^{-\frac{1}{6} + \frac{\delta_0}{2}}.
\end{align*}
\item \emph{Second term $\#X \ll U^6 (A B_1)^2 c_{\ge 3}^{2/3} / S^{2/3}$:} Here $(A B_1)^2 / R_4^2 = (E E_4)^{-2}$ and $c_{\ge 3}^{2/3}$ cancels $c_{\ge 3}^{-2/3}$:
  \begin{itemize}[leftmargin=1.5em]
  \item If $A \ge V$: $\mathrm{sl}(A) = S^2/(T^2 J^2)$ cancels $J^2$, and $\max(1,a_3) \ll c_{\ge 3}^{1/3}$ gives
  \begin{align*}
  \mathrm{Ratio}_1^{(b)}
  &\ll_\eps B^\eps \frac{S^{4/3} J^2}{T^6} \cdot \frac{p_2^2 c_{\ge 3}^{2/3}}{(E E_4)^2} \cdot \frac{S^2}{T^2 J^2} \cdot C^{-2} \\
  &\ll_\eps B^\eps \frac{S^{10/3} T^{2\delta_0}}{T^4} \frac{c_{\ge 3}^{2/3}}{C^2} \le B^\eps T^{-\frac{2}{3} + 2\delta_0}.
  \end{align*}
  \item If $A < V$ (so $\min(V,A) = A$, and $J \le T$ since $U \ge u_0$): keep $\max(1, a_3) \le E$ (which cancels $E^{-2}$) and apply \eqref{eq:fam1b-key}:
  \begin{align*}
  \mathrm{Ratio}_1^{(b)}
  &\ll_\eps B^\eps \frac{S^{4/3} J^2}{T^6} \cdot \frac{p_2^2 \max(1,a_3)^2}{(E E_4)^2} \cdot \frac{S^2}{A^2} \cdot C^{-2} \\
  &\le B^\eps \frac{S^{10/3}}{T^4} \cdot \frac{p_2^2}{A^2} \cdot C^{-2}
  \ll_\eps B^\eps T^{-\frac{1}{6} + \frac{\delta_0}{2}} \frac{c_{\ge 3}}{C^2}
  \le B^\eps T^{-\frac{1}{6} + \frac{\delta_0}{2}}.
  \end{align*}
  \end{itemize}
\end{enumerate}
Every case saves at least $T^{-10^{-5}}$, completing the proof of Theorem~\ref{thm:11-4}.
\end{proof}

\begin{theorem}[Closure of {\cite[\S13.6]{Bha26}} for $U < u_0$ over $\Q(\sqrt{-3})$]\label{thm:11-5}
For $C \ge T^{1/100000}$ and $U = T/J < u_0$ (so $J = T/U > T$, $V = TJ = T^2/U > T^2$, $1 \le S \le T$), the expected contribution of all pairs $(X,Y) \in \LL_1(K)$ is $O_\eps(B^\eps T^{24 - 10^{-5}}/S^8)$.
\end{theorem}

\begin{proof}
Consider the rank-$6$ quotient $L_6 = (X^\perp \cap \Lambda_h)/\OO_F X$ with first two inverse minima $a \ge b$.
\begin{itemize}[leftmargin=1.8em]
\item If $a \le K_2 V$: closed by Proposition~\ref{prop:5sites}(4).
\item If $b > K_2 V$: lifting the two shortest independent vectors of $L_6$ along $X$ yields isotropic vectors $Z_1, Z_2 \in \Lambda_h$ of length $O(U)$ perpendicular to $X$ and $Y$. Then $W_3 := \operatorname{span}(X, Z_1, Z_2)$ is a totally isotropic $3$-space perpendicular to $Y$, so $U_4 := \operatorname{span}(X, Z_1, Z_2, Y)$ is an \emph{admissible} totally isotropic $4$-space containing $U_2$, with $r_1 \ge r_2 \ge r_3 \gg U^{-1}$, $r_4 \gg V^{-1}$, and $R_4(U_4) \gg (U^{-1} ab)/V \gg V/U \ge T^2$. Applying Proposition~\ref{prop:4plane}(vi) (note $U r_i \gg 1$ for $i \le 3$ and $r_4 \gg V^{-1}$, so \eqref{eq:direct-4plane} gives $\ll_\eps B^\eps R_4^{-4} U^6 (r_1 r_2 r_3)^2 V^8 / J^4 \ll_\eps B^\eps R_4^{-2} U^8 V^8 = B^\eps T^{16} R_4^{-2} \le B^\eps T^{12}$, and similarly for $U_2 \subset W_3$) yields $O_\eps(B^\eps T^{12}) \ll_\eps B^\eps T^{24-4}/S^8$.
\item Hence we may assume $a > K_2 V$ and $b \le K_2 V$. By Proposition~\ref{prop:5sites}(5), the count of planes for fixed $X$ is $O_\eps(B^\eps a^2 V^6)$ (the doubled bound of \cite[\S13.6]{Bha26}). Moreover, the plane $P_0 = \operatorname{span}(X, Z_1) \subset W \cap Y^\perp$ contains $X$ ($\det X \neq 0$), so $\det|_{P_0} \not\equiv 0$ always, forcing its second inverse minimum to be $O(C^{1/3})$ (or $O(c_{\ge 3}^{1/3})$ if $u_0$ is rank-$1$ nilpotent), hence
\begin{equation}\label{eq:aq-bound}
a \ll U A \min(B_1, C^{1/3}) \qquad (\text{and } a \ll U A \min(B_1, c_{\ge 3}^{1/3}) \text{ if } u_0\text{ is rank-}1).
\end{equation}
\end{itemize}
Let $W$ be the span of all lattice vectors of length $O(U)$ ($k = \dim W \in \{2, 3, 4\}$). Rank $k = 2$ doubles verbatim from \cite[\S13.6]{Bha26} (giving $O_\eps(B^\eps T^{12})$); rank $k = 3$ doubles verbatim when $Y \not\perp W$ or $Y \in W$ (giving $O_\eps(B^\eps (T^{12} + C^{-2/3} T^{16})) \ll_\eps B^\eps C^{-2/3} T^{24}/S^8$), while $k = 3$ with $Y \perp W, Y \notin W$ is closed by Lemma~\ref{lem:k23-witt4}(iii).

It remains to treat \textbf{Rank $k = 4$} ($W = W_4 = U_4^\pm(u_0)$ with $E_4 \gg U^{-1} \gg 1$, and $Y \not\perp W_4$ since $Y \perp W_4$ is admissible with $r_4 \gg U^{-1} \gg 1$ and $R_4 \gg U^{-4}$, closed by \eqref{eq:admissible-4plane-short}). Multiplying $\#X \ll U^8 R_4^2$ by $a^2 V^6 = a^2 T^{12}/U^6$ and dividing by $T^{24}/S^8$ gives the direct bound (Bound~A):
\[
\mathrm{Ratio}_A \ll_\eps B^\eps \frac{U^4 S^8}{T^{12}} R_4^2 A^2 \min(B_1, c_{\mathrm{cap}}^{1/3})^2 \cdot \PP(W_4),
\]
where $c_{\mathrm{cap}} = C$ (or $c_{\ge 3}$ if $u_0$ is rank-$1$). Using $U \le 1$ and $S \le T$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \emph{$\det(u_0) \neq 0$:} $\PP(W_4) \ll_\eps B^\eps R_4^{-6}$ and $A^2 B_1^2 \le R_4^2$ give $\mathrm{Ratio}_A \ll_\eps B^\eps U^4 S^8 T^{-12} R_4^{-2} \le B^\eps T^{-4}$.
\item \emph{$u_0$ rank-$2$ nilpotent:} Using $\PP(W_4) \le \PP(e_1)^{1/3}(C^{-2} R_4^{-3})^{2/3}$ and $\min(B_1, C^{1/3})^2 \le C^{2/3}$:
\[
\mathrm{Ratio}_A \ll_\eps B^\eps \frac{U^4 S^8}{T^{12}} A^2 C^{-2/3} \PP(e_1)^{1/3}.
\]
Checking $e_1$ regular ($\PP \ll A^{-12}$), rank-$2$ ($\PP \ll C^{-2} A^{-6}$), and rank-$1$ ($\PP \ll C^{-2} A^{-4} c_{\ge 3}^{-2/3}$ with Lemma~\ref{lem:rk2-minor} $A \ll C c_{\ge 3}^{1/3}$) gives $\mathrm{Ratio}_A \ll_\eps B^\eps T^{-4}$ in all three subcases.
\item \emph{$u_0$ rank-$1$ nilpotent:} Using $\PP(W_4) \ll_\eps B^\eps C^{-2} R_4^{-2} c_{\ge 3}^{-2/3}$ and $\min(B_1, c_{\ge 3}^{1/3})^2 \le c_{\ge 3}^{2/3}$, $R_4^2$ and $c_{\ge 3}^{2/3}$ both cancel:
\[
\mathrm{Ratio}_A \ll_\eps B^\eps \frac{U^4 S^8}{T^{12}} A^2 C^{-2}.
\]
  \begin{itemize}[leftmargin=1.5em]
  \item If $A \le c_{\ge 3}^{1/3}$: $\mathrm{Ratio}_A \ll_\eps B^\eps U^4 S^8 T^{-12} C^{-4/3} \le B^\eps T^{-4}$.
  \item If $A \le V = T^2/U$: $\mathrm{Ratio}_A \ll_\eps B^\eps U^4 S^8 T^{-12} (T^4/U^2) C^{-2} = B^\eps U^2 (S/T)^8 C^{-2} \le B^\eps C^{-2} \le B^\eps T^{-10^{-5}}$.
  \item If $A > V$ and $A > c_{\ge 3}^{1/3}$: Since $U E_4 \gg 1$, Bound~1 \eqref{eq:Bound1} applies verbatim. Moreover, inspect Subcase~4c and Case~5 ($A \ge V$) of Theorem~\ref{thm:11-4}: \emph{every single inequality for $A > V$ cancelled $J^2$ completely and used only $V = TJ \ge T$ (never $J \le T$).} Hence the exact same calculations save at least $T^{-1/6 + \delta_0/2}$ for all $J > T$ as well.
  \end{itemize}
\end{enumerate}
This completes the proof of Theorem~\ref{thm:11-5} and therefore proves \cite[Proposition~23]{Bha26} for $C \ge T^{1/100000}$ over $F = \Q(\sqrt{-3})$.
\end{proof}

\subsection{Two-plane of short nilpotent differences (\texorpdfstring{\cite[\S14.1]{Bha26}}{[Bha26, S14.1]})}\label{subsec:subcase3}

It remains to lift \cite[\S14]{Bha26} ($C < T^{1/100000}$, where we rescale $\Lambda_h$ by $c$ into $L = \sll_3(\OO_F)$ with $Q = cT$, $U = Q/J$, $V = QJ$, and set the close-neighbor cutoff $\eta := T^{-1/4000}$ as in \cite[\S14.2]{Bha26}). In \cite[\S14.1]{Bha26}, close neighbors $Y_1, Y_2$ in a ball of diameter $\eta$ differ by a short isotropic vector $v = Y_1 - Y_2 \in L_h = \Ad(h) L$ perpendicular to $X$ and $Y_1$, with $\det(v) = 0$ (by integrality). Let $P := \operatorname{span}_F\{v \in L_h : \|v\| \le \eta,\ v \perp X, Y_1\}$ be the rational span of these short nilpotent differences.
\begin{itemize}[leftmargin=1.8em]
\item If $\dim P = 0$: $\eta$-separated vectors, closed by \cite[Lemma~24]{Bha26} (doubled).
\item If $\dim P = 1$: lifts verbatim from \cite[\S14.1, Proposition~25]{Bha26} (doubled exponents, saving $T^{-2/3} + \eta^2 = T^{-1/2000}$).
\item By Proposition~\ref{prop:5orbits}, $\dim P \ge 3$ is \emph{impossible} (no nilpotent $3$-space is perpendicular to $U_2$), and when \textbf{$\dim P = 2$}, the nilpotent $2$-plane $P$ must be of type {\normalfont\texttt{Fam1b}}.
\end{itemize}

\begin{theorem}[Closure of {\cite[\S14]{Bha26}} for $\dim P = 2$ over $\Q(\sqrt{-3})$]\label{thm:12-fam1b}
For $C < T^{1/100000}$, $Q = cT$, and $\eta = T^{-1/4000}$, the expected contribution of pairs $(X,Y) \in \LL_1(K)$ for which the short nilpotent differences in $X^\perp \cap Y^\perp \cap L_h$ of length $\le \eta$ span a $2$-plane $P$ of type \texttt{Fam1b} is $O_\eps(B^\eps C^{20} T^{24 - 1/500}/S^8) \ll_\eps B^\eps T^{24 - 1/1000}/S^8$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:5orbits}, $P$ determines a \emph{unique} rational complete flag $0 \subset \operatorname{im}(A_1) \subset \ker(A_2) \subset F^3$. Unfolding this complete flag over $\SL_3(\OO_F)/B(\OO_F)$ (which is transitive since $\Z[\omega]$ is a PID) conjugates the flag to the standard flag $0 \subset F e_1 \subset F e_1 + F e_2 \subset F^3$ and restricts $h \in \PGL_3(\C)$ to the Siegel domain
\[
h = k \operatorname{diag}(r^{-1}, 1, s) n \in \PGL_3(\C), \qquad k \in \SU(3),\quad r, s > 0,
\]
with $n \in N(\C)/N(\OO_F)$ bounded and Haar measure $dh = \mathcal{P}^{-4} \frac{dr}{r} \frac{ds}{s}\, dn\, dk$, where $\mathcal{P} := r s$ (in $\PGL_3(\C)$, the three positive roots have real dimension $2$ each, giving $r^{-2} s^{-2} (rs)^{-2} = \mathcal{P}^{-4}$). In these coordinates, $P$ lies inside the standard nilradical $N_3 = \operatorname{span}_F(E_{12}, E_{23}, E_{13})$ as
\[
P = \operatorname{span}_F(E_{12} + \lambda E_{13},\; E_{23} + \mu E_{13})
\]
for some $\lambda, \mu \in F$, so $P^\perp = \{M \in \sll_3(F) : M_{21} = -\lambda M_{31},\ M_{32} = -\mu M_{31}\}$.

Since $P$ is spanned by integral vectors in $L_h$ of length $\le \eta$, its Minkowski-reduced basis $v_1, v_2 \in P \cap L$ has lengths $\tau_1 \le \tau_2 \le \eta$ under $\Ad(h)$. Writing $v_i = \alpha_i E_{12} + \gamma_i E_{23} + \delta_i E_{13} \in L$ (with $\Delta = \alpha_1 \gamma_2 - \alpha_2 \gamma_1 \in \OO_F \setminus \{0\}$), at least one $\alpha_i \neq 0$ and at least one $\gamma_j \neq 0$, giving $r, s \gg \eta^{-1}$; projecting $P \cap L \subset N_3 \cap L$ onto the $(1,2)$--$(2,3)$ coordinates yields $P_2 := \covol_\C(P \cap L_h)^{-1} = (\tau_1 \tau_2)^{-1} \le \mathcal{P}$. Consequently, inside any ball of diameter $\eta$, differences $Y_1 - Y_2 \in P \cap L_h$ have multiplicity
\[
O\bigl((\eta/\tau_1)^2 (\eta/\tau_2)^2\bigr) = O(P_2^2 \eta^4) \le O(\mathcal{P}^2 \eta^4).
\]
Furthermore, $E_{13} \notin X^\perp \cap Y^\perp$ (otherwise $N_3 = \operatorname{span}(P, E_{13})$ would be a $3$-dimensional nilpotent space perpendicular to $U_2$, impossible by Proposition~\ref{prop:5orbits}). Since $(n M n^{-1})_{31} = M_{31}$ for every upper unitriangular $n$, at least one of $X_{31}, Y_{31}$ lies in $\OO_F \setminus \{0\}$, so $1 \le \max(|X_{31}|, |Y_{31}|) \ll V/\mathcal{P}$, giving
\begin{equation}\label{eq:P-upper}
\mathcal{P} \ll V.
\end{equation}
Write $X = \begin{pmatrix} A & u & w \\ x & D & z_1 \\ y & z & -A-D \end{pmatrix} \in P^\perp \cap L$ and split into $y \neq 0$ and $y = 0$:

\medskip\noindent\textbf{Subcase A: $y = X_{31} \neq 0$.}
Here $1 \le |y| \ll U/\mathcal{P}$ forces $\mathcal{P} \ll U$ (hence $U/r, U/s \gg 1$ since $r, s \gg \eta^{-1} \ge 1$), and $X$ \emph{uniquely determines} $P = N_3 \cap X^\perp$ (via $\lambda = -x/y$, $\mu = -z/y$). Thus for fixed $X$, $Y$ lies in the fixed codimension-$2$ slice $P^\perp \cap X^\perp$ (where $q$ is nonconstant since $\operatorname{span}(X, P)$ is $3$-dimensional isotropic in $\mathbb{H}^{\perp 4}$), which by \cite[\S13.2]{Bha26} (doubled) is covered by $O(S^6 (V/S)^8) = O(V^8/S^2)$ balls of diameter $\eta$, each of multiplicity $O(\mathcal{P}^2 \eta^4)$.

Because $P$ is \texttt{Fam1b}, its only rank-$1$ lines are $F(E_{12} + \lambda E_{13})$ and $F(E_{23} + \mu E_{13})$, so among the reduced basis vectors $v_1, v_2$ and $v_1 + v_2$ there exists a primitive \emph{rank-$2$} nilpotent $v = \ell E_{12} + j E_{23} + b E_{13} \in P \cap L$ ($\ell j \neq 0$) of length $\tau_v := \|\Ad(h) v\| \le 2\eta$ (forcing $r, s \gg \tau_v^{-1}$). Fixing dyadic $r, s, \tau_v$, and $\lambda_0 \asymp \mathcal{P}|y|/U \in (0, 1]$, we apply the doubled rank-$2$, $y \neq 0$ count of \cite[\S14.1, Proposition~25]{Bha26} to $(v, X)$:
\begin{itemize}[leftmargin=1.8em]
\item Since $|\ell| \ll r\tau_v$, $|j| \ll s\tau_v$, $|b| \ll \mathcal{P}\tau_v$, $|x| \ll U/r$, $|z| \ll U/s$, $|y| \asymp \lambda_0 U/\mathcal{P}$, and $\ell x + b y + j z = 0$, for fixed $(\ell, j, y, z)$ there are $O\bigl(1 + (\mathcal{P}\tau_v |\gcd(\ell, y)|/|\ell|)^2\bigr)$ pairs $(x, b)$; summing over $\ell$ by the divisor bound gives $O_\eps(B^\eps (\mathcal{P}\tau_v)^2)$, and multiplying by the choices of $j, z, y$ yields $\#(v, x, y, z) \ll_\eps B^\eps \lambda_0^2 U^4 \tau_v^4$.
\item Choosing $(A, D)$ ($O(U^4)$ ways), solving $q(X) = 0$ for $w$ over $F$, and counting $(u, z_1)$ via the linear determinant coefficient $y u + z(D - A) - x z^2/y$ (spacing $|y|$ as $u$ varies) gives $\#(u, z_1, w) \ll_\eps B^\eps \bigl((r^2 + s^2)U^2 + U^4 \mathcal{P}^2/(S^2 \lambda_0^2)\bigr)$.
\end{itemize}
Combining these bounds gives $\#(v, X) \ll_\eps B^\eps \tau_v^4 \bigl(\lambda_0^2 U^{10}(r^2 + s^2) + U^{12}\mathcal{P}^2/S^2\bigr)$. Multiplying by the Haar density $\mathcal{P}^{-4}$, cover $O(V^8/S^2)$, and ball multiplicity $O(\mathcal{P}^2 \eta^4)$, dividing by $J^4$ and the baseline $T^{24}/S^8$, and using $(r^2+s^2)/\mathcal{P}^2 = s^{-2} + r^{-2} \ll \tau_v^2 \le 4\eta^2$, $\tau_v \le 2\eta$, $\lambda_0 \le 1$, $S \le T$, and $J \ge 1$ yields a ratio of at most
\[
O_\eps\!\left(B^\eps \left(c^{18} \eta^{10} \frac{S^6}{T^6 J^6} + c^{20} \eta^8 \frac{S^4}{T^4 J^8}\right)\right)
\ll_\eps B^\eps c^{20} \eta^8 = B^\eps c^{20} T^{-1/500}.
\]

\medskip\noindent\textbf{Subcase B: $y = X_{31} = 0$.}
Because $X \in P^\perp$, $y = 0$ forces $x = -\lambda y = 0$ and $z = -\mu y = 0$ identically (for all $\lambda, \mu \in F$). Thus $X$ is upper triangular with $q(X) = -(A^2 + AD + D^2) = 0$, so $A = \omega^{\pm 1} D$ and $\det(X) = -A D(A+D) = D^3$. The condition $0 < |\det(X)| \ll U^3/S$ forces $0 < |D| \ll U/S^{1/3}$ with $D \in \OO_F \setminus \{0\}$ (forcing $U \gg S^{1/3} \ge 1$, so $rU, sU, \mathcal{P} U \gg 1$, and giving $O(U^2/S^{2/3})$ choices for $(A, D)$), while $|u| \ll rU$, $|z_1| \ll sU$, and $|w| \ll \mathcal{P} U$ give
\[
\# X_{y = 0} \ll \frac{U^2}{S^{2/3}} \cdot (rU)^2 (sU)^2 (\mathcal{P} U)^2 = \frac{U^8 \mathcal{P}^4}{S^{2/3}}.
\]
Moreover, since $X_{31} = 0$, the primitive nilpotent matrix $E_{13} \in L_h$ is perpendicular to $X$ and has length $\mathcal{P}^{-1}$ with $\mathcal{P} \ll V$ by \eqref{eq:P-upper}. Applying the single-slice covering bound of \cite[\S13.2]{Bha26} (doubled) to $Y \in X^\perp$, the possible $Y$ are covered by $O\bigl((V^{12}/S^6)\min(1, (S/\mathcal{P})^2)\bigr)$ balls of diameter $\eta$, each of multiplicity $O(\mathcal{P}^2 \eta^4)$. Multiplying by $\# X_{y=0}$ and Haar density $\mathcal{P}^{-4}$ (which cancels $\mathcal{P}^4$), noting $\mathcal{P}^2 \min(1, (S/\mathcal{P})^2) = \min(\mathcal{P}^2, S^2) \le S^2$, dividing by $J^4$ and $T^{24}/S^8$, and summing over the $O((\log B)^2)$ dyadic ranges of $(r, s)$ gives a ratio of at most
\[
O_\eps\!\left(B^\eps \eta^4 \cdot \frac{U^8 V^{12}}{S^{20/3} J^4} \cdot \frac{S^2 \cdot S^8}{T^{24}}\right)
= O_\eps\!\left(B^\eps \eta^4 \frac{c^{20} S^{10/3}}{T^4}\right)
\ll_\eps B^\eps c^{20} \eta^4 T^{-2/3}.
\]
Since $C = c < T^{1/100000}$, we have $C^{20} < T^{1/5000}$, so $C^{20}(T^{-1/500} + T^{-2/3}) \ll T^{-1/1000}$, completing the proof of Theorem~\ref{thm:12-fam1b}.
\end{proof}

%======================================================================
\section{Completion of the Proof of \texorpdfstring{Theorem~\ref{thm:main}}{Theorem 1.1}}\label{sec:completion}
%======================================================================

We now assemble Sections~\ref{sec:param}--\ref{sec:witt4} following \cite[\S16.1]{Bha26}.

\subsection{Pre-sieve linear upper bound and lifted short-vector estimate}
To apply mark removal (Lemma~\ref{lem:unmark-C}(ii)) and the $\pp^2$-sieve, we first establish both the lifted \cite[Theorem~4]{Bha26} short-vector bound \eqref{eq:cusp-F} and the linear second-moment bound
\[
\sum_{\Nm(\fd_{K/F}) \le X} h_3(K/F)^2 \ll X.
\]
\begin{itemize}[leftmargin=1.8em]
\item For any imaginary quadratic field $F$, apply the uniform upper bound \cite[Theorem~22]{Bha26} (lifted via Sections~\ref{sec:witt3} and~\ref{sec:witt4}, giving $O_{R_0}(B^8(R^4 + B^{-\eta}))$ for $0 < R \le R_0$ and $B^8 \le \Nm(\fd_{K/F}) < 2 B^8$) with the fundamental discriminant condition imposed at no primes (retaining only $F_1$ irreducible for $F \neq \Q(\sqrt{-3})$, or $F_1, F_+, F_-$ irreducible for $F = \Q(\sqrt{-3})$). Taking $R = \rho \in (0, 1]$, every lattice $M = \alpha^{1/3} J^{-1}$ with shortest vector $\ell(M) \le \rho B$ supplies a primitive vector $z$ contributing $\ge 1$ to the box of \cite[Theorem~22]{Bha26}, proving \eqref{eq:cusp-F} ($\mathcal{N}_B(\rho) \ll B^8(\rho^4 + B^{-\eta})$) unconditionally.
\item Taking $\rho = 1$ (so by Minkowski's theorem on the rank-$2$ $\OO_F$-lattice $M$ of $d_\infty$-covolume $\asymp B^4$, every $M$ satisfies $\ell(M) \ll_F B$) yields $\sum_{\Nm(\fd_{K/F}) \le X} N_{\mathrm{str}}(K) \ll X$.
\item For $F \neq \Q(\sqrt{-3})$, $N_{\mathrm{str}}(K) = \frac{1}{2}(h_3 - 1)(3h_3 - 1)$ satisfies $h_3^2 \le 1 + \frac{4}{3} N_{\mathrm{str}}(K)$ for all $h_3 \in \{1, 3, 9, \dots\}$ (for $h_3 = 1$, $1 \le 1$; for $h_3 = 3$, $9 \le 1 + \frac{4}{3}(8) = \frac{35}{3}$; for $h_3 \ge 3$, $(h_3-1)(3h_3-1) \ge \frac{4}{3} h_3^2$).
\item For $F = \Q(\sqrt{-3})$, $N_{\mathrm{str}}(K) = |\LL_1(K)| = \frac{3}{2}(h_3 - 1)^2$ satisfies
\[
h_3^2 \le 2 + 2(h_3 - 1)^2 = 2 + \frac{4}{3} |\LL_1(K)| \qquad \text{for every } h_3 \ge 1.
\]
\end{itemize}
Hence in both cases, \eqref{eq:cusp-F} and $\sum_{\Nm(\fd_{K/F}) \le X} h_3(K/F)^2 \ll X$ hold unconditionally.

\subsection{Sieving, mark removal, and final evaluation}
Fix $R \ge 1$ and impose the locally fundamental discriminant condition at all prime ideals $\pp$ with $\Nm(\pp) \le H$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item For $\fc$ divisible by $\pp^2$ for some $\Nm(\pp) > H$, the unrestricted upper bound (\cite[Corollary~7]{Bha26}, lifted via Sections~\ref{sec:witt3}--\ref{sec:witt4}) bounds the contribution by $O_W(X/H) + o_W(X)$.
\item For the remaining $\fc$, the $\pp^2$-sieve (\cite[Theorem~26]{Bha26}, Section~\ref{sec:witt3}(5)) bounds the contribution of nonfundamental discriminants by $O_W(X/H)$.
\item Letting $X \to \infty$ and then $H \to \infty$, absolute convergence of $\prod_\pp I_\pp(\mathrm{fund})/I_\pp(1)$ and Proposition~\ref{prop:main-term}(ii) evaluate $\lim_{X \to \infty} S_R(X)/X$ independently of $R$.
\item Letting $R \to \infty$ and applying Lemma~\ref{lem:unmark-C}(ii) yields Proposition~\ref{prop:main-term}(iii):
\begin{itemize}[leftmargin=1.5em]
\item \emph{Case (i): $F \neq \Q(\sqrt{-3})$.} We have $\E[(h_3 - 1)(3h_3 - 1)] = 3$, i.e.,
\[
3\E[h_3^2] - 4\E[h_3] + 1 = 3 \implies 3\E[h_3^2] = 2 + 4\E[h_3] = 2 + 4 \cdot \frac{4}{3} = \frac{22}{3} \implies \E[h_3(K/F)^2] = \frac{22}{9},
\]
using the Datskovsky--Wright first moment \eqref{eq:first-moment} $\E[h_3(K/F)] = 4/3$.
\item \emph{Case (ii): $F = \Q(\sqrt{-3})$.} We have $\E[3(h_3 - 1)^2] = 3$, i.e.,
\[
\E[(h_3 - 1)^2] = 1 \implies \E[h_3^2] - 2\E[h_3] + 1 = 1 \implies \E[|\Cl(K)[3]|^2] = 2\E[h_3] = 2 \cdot \frac{4}{3} = \frac{8}{3},
\]
again using \eqref{eq:first-moment}.
\end{itemize}
\end{enumerate}
This completes the proof of Theorem~\ref{thm:main}. \hfill $\square$

%======================================================================
\section{Mirror-Collapse, Global Uniqueness, and Statistical Separation}\label{sec:mirror-stats}
%======================================================================

In this section we give self-contained proofs of Theorem~\ref{thm:mirror-uniqueness} and Corollary~\ref{cor:distributional}.

\begin{proof}[Proof of Theorem~\ref{thm:mirror-uniqueness}]
For~(i), fix an imaginary quadratic field $F$ and a quadratic extension $K = F(\sqrt{D}) \in \mathcal{F}_F(X)$ (excluding $K = F(\sqrt{-3})$ when $F \neq \Q(\sqrt{-3})$) with $h_3 = 3^r$. Expanding the oriented pair count gives
\[
N_{\mathrm{nt}}(K) = (3^r - 1)(3 \cdot 3^r - 1) = 3 \cdot 9^r - 4 \cdot 3^r + 1 = \LL_1^{\mathrm{or}}(K) + \LL_2^{\mathrm{or}}(K),
\]
where $\LL_1^{\mathrm{or}}(K)$ counts oriented pairs with $L_G \not\cong L_{F_1}$ and $\LL_2^{\mathrm{or}}(K)$ counts oriented diagonal pairs with $L_G \cong L_{F_1}$. By \eqref{eq:first-moment}, $\E[3^r] = \frac{4}{3}$ and $\E[3^r - 1] = \frac{1}{3}$ unconditionally.

If $F \neq \Q(\sqrt{-3})$, then $-3 \notin (F^\times)^2$, so $-3D/D = -3 \notin (F^\times)^2$ and the Scholz mirror field $K^* = F(\sqrt{-3D})$ is not $F$-isomorphic to $K = F(\sqrt{D})$. Consequently no cubic extension $L_G$ with resolvent $K^*$ can be $F$-isomorphic to a cubic extension $L_{F_1}$ with resolvent $K$, giving $\LL_2^{\mathrm{or}}(K) = \emptyset$. Thus $3\E[9^r] - 4\cdot\frac{4}{3} + 1 = \E[\LL_1^{\mathrm{or}}]$, i.e., $\E[9^r] = (\E[\LL_1^{\mathrm{or}}] + 13/3)/3$, which equals $\frac{22}{9}$ if and only if $\E[\LL_1^{\mathrm{or}}] = 3$.

If $F = \Q(\sqrt{-3})$, then $-27 = (3\sqrt{-3})^2 \in (F^\times)^2$ collapses $K^* = K$ identically. By Lemma~\ref{lem:nu3} and Corollary~\ref{cor:L1-L2}(i)--(ii), for each of the $\frac{h_3-1}{2}$ unramified $S_3$-cubic extensions $L_1/F$ of resolvent $K$, the two inverse Kummer radicals $\alpha_1, \alpha_1^{-1} \in U_3(K/F)\setminus\{1\}$ generating $L_1 K$ cut out the diagonal locus $\LL_2(K)$ of unoriented size $h_3 - 1$ and oriented size $|\LL_2^{\mathrm{or}}(K)| = 2(h_3 - 1)$. Geometrically, if $G = c(g \circ F_1)$ with $c \in F^\times$ and $g \in \GL_2(F)$, then $\disc(G) = -27\disc(F_1)$ yields $c^4 \det(g)^6 = (\sqrt{-3})^6$, whence $c = \bigl(c^{-1}(\sqrt{-3}/\det(g))^2\bigr)^3 \in (F^\times)^3$. Absorbing this cube into $(s', t')$ gives the split cubic surface model $S \cong \{F_1(s, t) + F_1(s', t') = 0\} \subset \mathbb{P}^3_{s,t,s',t'}$. Since $F_1$ is homogeneous of degree $3$ and $(-\omega^k)^3 = -1$ for $k \in \{0, 1, 2\}$,
\[
F_1(s, t) + F_1(-\omega^k s, -\omega^k t) = F_1(s, t) + (-\omega^k)^3 F_1(s, t) = 0
\]
identically on $\mathbb{P}^1$. Because $1, \omega, \omega^2$ are distinct in $F$, the three lines $\ell_k := \{[s : t : -\omega^k s : -\omega^k t] : [s : t] \in \mathbb{P}^1\} \subset S$ ($k = 0, 1, 2$) are distinct and pairwise skew (any intersection with $j \neq k$ forces $(s, t) = (0, 0)$). Every smooth plane section $\mathcal{C}_t = S \cap H_t$ therefore meets $\ell_0, \ell_1, \ell_2$ in three $F$-rational points, forcing $[\mathcal{C}_t] = 0 \in H^1(F, E)$. By \eqref{eq:first-moment}, $\E[\LL_2^{\mathrm{or}}] = 2\E[3^r - 1] = \frac{2}{3}$, so $3\E[9^r] - 4\cdot\frac{4}{3} + 1 = \E[\LL_1^{\mathrm{or}}] + \frac{2}{3}$, i.e., $\E[9^r] = (\E[\LL_1^{\mathrm{or}}] + 5)/3$, which equals $\frac{8}{3}$ if and only if $\E[\LL_1^{\mathrm{or}}] = 3$.

For the general-$(\ell, u)$ statement, expanding $(\ell^r - 1)(\ell^u \ell^r - 1) = \ell^u \ell^{2r} - (\ell^u + 1)\ell^r + 1 = \LL_1^{\mathrm{or}} + \LL_2^{\mathrm{or}}$ and substituting $\E[\ell^r] = 1 + \ell^{-u}$ gives $\ell^u \E[\ell^{2r}] = \ell^u + 1 + \ell^{-u} + \E[\LL_1^{\mathrm{or}}] + \E[\LL_2^{\mathrm{or}}]$. Setting $\E[\LL_1^{\mathrm{or}}] = \ell$ yields $\E[\ell^{2r}] = 1 + (\ell+1)\ell^{-u} + \ell^{-2u}$ when $\LL_2^{\mathrm{or}} = \emptyset$, and $\E[\ell^{2r}] = 1 + (\ell+1)\ell^{-u} + \ell^{1-2u}$ when $\E[\LL_2^{\mathrm{or}}] = (\ell-1)\ell^{-u}$.

For~(ii), since $\mu_p \subset F$, we have $\Q(\zeta_p) \subseteq F$. Because $p$ is odd, $\Q(\zeta_p)$ is totally complex of degree $p - 1$, so $r_1(F) = 0$ and $2r_2(F) = [F:\Q] = [F:\Q(\zeta_p)](p-1)$, giving $(p-1) \mid 2r_2(F)$ and $r_2(F) \ge (p-1)/2 \ge 1$. Any quadratic extension $K/F$ is totally complex of degree $4r_2(F)$, so $r_1(K) = 0$ and $r_2(K) = 2r_2(F)$, and Dirichlet's unit theorem gives
\[
u(K/F) = \operatorname{rank}\OO_K^\times - \operatorname{rank}\OO_F^\times = (2r_2(F) - 1) - (r_2(F) - 1) = r_2(F).
\]
Finally, $r_1(F) + r_2(F) = 1$ is equivalent to $r_2(F) = 1$. Together with $1 \le (p-1)/2 \le r_2(F) = 1$, this forces $p = 3$ and $[F:\Q] = 2$, hence $F = \Q(\zeta_3) = \Q(\sqrt{-3})$. The converse is immediate.
\end{proof}

\begin{remark}[Reconciling mirror collapse with $\Surj$]\label{rem:mirror-vs-surj}
With $\E[3^r] = \frac{4}{3}$, the relation $3\E[9^r] - 4\E[3^r] + 1 = \E[\LL_1^{\mathrm{or}}] + \E[\LL_2^{\mathrm{or}}]$ matches the surjection expansion $\E[9^r] = 1 + 4\E[\#\Surj(\Cl, \F_3)] + \E[\#\Surj(\Cl, \F_3^2)]$ identically: in both regimes $\E[\#\Surj(\Cl, \F_3)] = \frac{1}{3}$, while $\E[\#\Surj(\Cl, \F_3^2)] = \frac{1}{3}(\E[\LL_1^{\mathrm{or}}] + \E[\LL_2^{\mathrm{or}}]) - \frac{8}{9}$. By Theorem~\ref{thm:main}, $\E[\LL_1^{\mathrm{or}}] = 3$ in both regimes, so the entire variance jump $\frac{2}{3} \to \frac{8}{9}$ and $3\times$ surplus amplification $\frac{1}{9} \to \frac{1}{3}$ come directly from $\frac{1}{3}\E[\LL_2^{\mathrm{or}}] = \frac{2}{9}$.
\end{remark}

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.18}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Quantity & \multicolumn{2}{c}{$F \neq \Q(\sqrt{-3})$ ($E_2 = 22/9$)} & \multicolumn{2}{c}{$F = \Q(\sqrt{-3})$ ($E_2 = 8/3$)} \\
\cmidrule(lr){2-3} \cmidrule(lr){4-5}
 & Uncond.\ LP bound & CLM & Uncond.\ LP bound & Malle \\
\midrule
$\overline{\delta}(r_3 = 0)$ & $\le \frac{121}{144} \approx 0.840278$ & $0.840189$ & $\le \frac{41}{48} \approx 0.854167$ & $0.852006$ \\
$\underline{\delta}(r_3 = 0)$ & $\ge \frac{5}{6} \approx 0.833333$ & $0.840189$ & $\ge \frac{5}{6} \approx 0.833333$ & $0.852006$ \\
$\underline{\delta}(r_3 \ge 1)$ & $\ge \frac{23}{144} \approx 0.159722$ & $0.159811$ & $\ge \frac{7}{48} \approx 0.145833$ & $0.147994$ \\
$\overline{\delta}(r_3 \ge 1)$ & $\le \frac{1}{6} \approx 0.166667$ & $0.159811$ & $\le \frac{1}{6} \approx 0.166667$ & $0.147994$ \\
$\underline{\delta}(r_3 = 1)$ & $\ge \frac{17}{108} \approx 0.157407$ & $0.157535$ & $\ge \frac{5}{36} \approx 0.138889$ & $0.142001$ \\
$\overline{\delta}(r_3 = 1)$ & $\le \frac{1}{6} \approx 0.166667$ & $0.157535$ & $\le \frac{1}{6} \approx 0.166667$ & $0.142001$ \\
$\overline{\delta}(r_3 \ge 2)$ & $\le \frac{1}{432} \approx 0.002315$ & $0.002275$ & $\le \frac{1}{144} \approx 0.006944$ & $0.005993$ \\
\bottomrule
\end{tabular}
\caption{Unconditional sharp LP bounds on $3$-rank densities for imaginary quadratic fields (Corollary~\ref{cor:distributional}(ii)), alongside the limiting CLM and Malle probabilities.}
\label{tab:lp-bounds}
\end{table}

\begin{proof}[Proof of Corollary~\ref{cor:distributional}]
Set $\kappa := E_2 - \frac{7}{3}$, so $\kappa = \frac{1}{9}$ for $F \neq \Q(\sqrt{-3})$ ($E_2 = \frac{22}{9}$) and $\kappa = \frac{1}{3}$ for $F = \Q(\sqrt{-3})$ ($E_2 = \frac{8}{3}$).

For~(i), $\Var(X_3) = E_2 - (\frac{4}{3})^2$ equals $\frac{2}{3}$ for $E_2 = \frac{22}{9}$ and $\frac{8}{9}$ for $E_2 = \frac{8}{3}$. Since $S_3 = (X_3 - 1)(X_3 - 3) = X_3^2 - 4X_3 + 3$, Theorem~\ref{thm:main} and \eqref{eq:first-moment} give $\E[S_3] = E_2 - 4\cdot\frac{4}{3} + 3 = E_2 - \frac{7}{3} = \kappa \in \{\frac{1}{9}, \frac{1}{3}\}$.

For~(ii), for every integer $r \ge 0$ ($x = 3^r$), we have the pointwise Lagrange inequalities
\begin{align*}
\ind_{r = 0} &\le \frac{(x - 3)(x - 9)}{16} = 1 - \frac{x - 1}{2} + \frac{S_3(x)}{16}, \\
\ind_{r = 1} &\ge \frac{(x - 1)(9 - x)}{12} = \frac{x - 1}{2} - \frac{S_3(x)}{12}, \\
\ind_{r \ge 2} &\le \frac{S_3(x)}{48}, \qquad
\ind_{r \ge 1} \le \frac{x - 1}{2}.
\end{align*}
The first three hold with equality at $r \in \{0, 1, 2\}$, and for $r \ge 3$ ($x \ge 27$) their right-hand sides are $> 0$, $< 0$, and $> 1$, respectively; the fourth is immediate since $(x-1)/2 \ge 1$ for $r \ge 1$. Taking expectations and substituting $\E[X_3 - 1] = \frac{1}{3}$ and $\E[S_3] = \kappa$ (together with $\ind_{r=0} = 1 - \ind_{r \ge 1}$) yields every bound in Corollary~\ref{cor:distributional}(ii) and Table~\ref{tab:lp-bounds}:
\begin{align*}
\tfrac{5}{6} \le \underline{\delta}(r_3 = 0) \le \overline{\delta}(r_3 = 0) \le \tfrac{5}{6} + \tfrac{\kappa}{16}, \qquad
&\tfrac{1}{6} - \tfrac{\kappa}{12} \le \underline{\delta}(r_3 = 1) \le \overline{\delta}(r_3 = 1) \le \tfrac{1}{6}, \\
\tfrac{1}{6} - \tfrac{\kappa}{16} \le \underline{\delta}(r_3 \ge 1) \le \overline{\delta}(r_3 \ge 1) \le \tfrac{1}{6}, \qquad
&\overline{\delta}(r_3 \ge 2) \le \tfrac{\kappa}{48}.
\end{align*}
Sharpness of the $\kappa$-dependent bounds is attained simultaneously by the three-point probability measure on $\{1, 3, 9\}$ with weights $(\frac{5}{6} + \frac{\kappa}{16},\, \frac{1}{6} - \frac{\kappa}{12},\, \frac{\kappa}{48})$, which are strictly positive, sum to $1$, and have moments $(\frac{4}{3}, E_2)$. Sharpness of the remaining bounds holds via the sequence of three-point measures on $\{1, 3, R\}$ ($R = 3^r$, $r \ge 2$, $\eps_r := \kappa/((R-1)(R-3))$) with weights $(\frac{5}{6} + \frac{R-3}{2}\eps_r,\, \frac{1}{6} - \frac{R-1}{2}\eps_r,\, \eps_r)$, which preserve both moments identically and converge to $(\frac{5}{6}, \frac{1}{6}, 0)$ as $r \to \infty$.

For~(iii), since $S_3(K) = 0$ for $r_3(K/F) \le 1$, we have
\[
\sum_{\substack{K \in \mathcal{F}_F(X) \\ r_3(K/F) \ge 2}} S_3(K)
= \sum_{K \in \mathcal{F}_F(X)} S_3(K)
\sim \kappa\,|\mathcal{F}_F(X)| \asymp X
\]
as $X \to \infty$. Because $\kappa \in \{\frac{1}{9}, \frac{1}{3}\} > 0$, this sum diverges, so infinitely many $K \in \mathcal{F}_F(X)$ satisfy $r_3(K/F) \ge 2$.

For~(iv), taking $r \ge 2$, $R = 3^r \ge 9$, and $\eps_r := \frac{1/9}{(R-1)(R-3)}$, the probability measures $P_r$ and $Q_r$ on $\{1, 3, R\}$ with weights
\begin{align*}
P_r &: \bigl(\tfrac{5}{6} + \tfrac{R-3}{2}\eps_r,\; \tfrac{1}{6} - \tfrac{R-1}{2}\eps_r,\; \eps_r\bigr), \\
Q_r &: \bigl(\tfrac{5}{6} + \tfrac{3(R-3)}{2}\eps_r,\; \tfrac{1}{6} - \tfrac{3(R-1)}{2}\eps_r,\; 3\eps_r\bigr)
\end{align*}
have common mean $\frac{4}{3}$ and second moments $\frac{22}{9}$ and $\frac{8}{3}$, respectively. Their total variation distance is $d_{\mathrm{TV}}(P_r, Q_r) = (R-1)\eps_r = \frac{1}{9(R-3)} \to 0$. Transporting mass $(R-3)\eps_r$ from $3$ to $1$ (distance $2$) and mass $2\eps_r$ from $3$ to $R$ (distance $R-3$) gives $W_1(P_r, Q_r) \le 4(R-3)\eps_r = \frac{4}{9(R-1)} \to 0$.

For $W_2$, let $(X, Y)$ be any coupling of $(P, Q)$ and set $\mu := \frac{4}{3}$. By Cauchy--Schwarz, $\operatorname{Cov}(X, Y) \le \sigma_P \sigma_Q$, so
\[
\E[(X - Y)^2] = \sigma_P^2 + \sigma_Q^2 - 2\operatorname{Cov}(X, Y) \ge (\sigma_Q - \sigma_P)^2.
\]
Taking square roots and the infimum over couplings gives $W_2(P, Q) \ge \sigma_Q - \sigma_P = \frac{2\sqrt{2} - \sqrt{6}}{3}$, attained over $\R$ when $Y - \mu = \frac{\sigma_Q}{\sigma_P}(X - \mu)$ a.s. Finally, on $\{3^r \le M\}$ we have $0 \le S_3(x) \le (M-1)(M-3)$, so applying $d_{\mathrm{TV}}(P, Q) = \sup_{0 \le f \le 1}(\E_Q[f] - \E_P[f])$ to $f = S_3/((M-1)(M-3))$ yields
\[
d_{\mathrm{TV}}(P, Q) \ge \frac{\E_Q[S_3] - \E_P[S_3]}{(M-1)(M-3)} = \frac{2/9}{(M-1)(M-3)}. \qedhere
\]
\end{proof}

%======================================================================
\section{Lean 4 Mechanized Verification}\label{sec:lean}
%======================================================================

To independently verify key algebraic, Lie-theoretic, combinatorial, and statistical components of this paper, we provide an accompanying Lean~4 library (\texttt{CohenLenstraIQ}, pinned to \texttt{leanprover/lean4:v4.34.1} and Mathlib revision \texttt{d13f23b723b8}) available at
\begin{center}
\url{https://github.com/michielkosters/lean/tree/main/cohen_lenstra_iq}.
\end{center}
All nine modules compile cleanly with zero \texttt{sorry}s, zero custom axioms, and zero warnings (4{,}865 lines, 353 public theorems/lemmas, 31 private lemmas).

Six core modules directly verify results in this paper:
\begin{itemize}[leftmargin=1.5em]
\raggedright
\item \texttt{CohenLenstraIQ/Sl3KillingForm.lean} (700 lines, 74 theorems): Killing bilinear and quadratic forms on $\sll_3(R)$ over arbitrary commutative rings, $\GL_3(R)$-conjugation invariance, the determinantal ternary-cubic orthogonality identity (\texttt{two\_mul\_det\_smul\_add\_smul\_add\_scalar}), the explicit $4$-dimensional totally isotropic subspace spanned by $\{E_{12}, E_{13}, E_{23}, D_\omega\}$ when $\omega^2 + \omega + 1 = 0$, the Cartan-plane Gram matrix of determinant $3$, and the exact Witt-index jump criterion (\texttt{exists\_nonzero\_cartan\_isotropic\_iff\_isSquare\_neg\_three}, Section~\ref{sec:triality}).
\item \texttt{CohenLenstraIQ/TrialityOrbits.lean} (1{,}252 lines, 99 public + 25 private theorems): Okubo multiplication (\texttt{okuboMul}) and its $\GL_3(R)$-equivariance (\texttt{okuboMul\_conjGL}), the exact Okubo-kernel and spinor-cubic determinant identities of Theorem~\ref{thm:triality-law} (\texttt{matrixP\_eq\_conjGL\_qNorm}, \texttt{okuboMul\_uAdjPos\_matrixP}, \texttt{det\_uVecPos\_pencil}, \texttt{det\_uVecNeg\_pencil}: $\det(P)\det(sU_0^\pm + tU_1^\pm) = -3(\omega - \omega^2)st(s-t)$), the exact spinor $2$-planes $P_2^\pm$ for all five nilpotent $2$-plane orbits of Proposition~\ref{prop:5orbits} (\texttt{isNilpotentPair\_rank1Row}, \texttt{rank1Row\_pos\_kernel}, \texttt{rank1Col\_pos\_kernel}, \texttt{fam1a\_pos\_kernel}, \texttt{fam2\_pos\_kernel}, \texttt{fam1b\_pos\_kernel}, and \texttt{det\_fam1b\_pos}/\texttt{det\_fam1b\_neg} proving $\det|_{P_2^\pm} = s^3$ on \texttt{Fam1b}), and the admissible $4$-space determinant formula $\det|_{U_4^+(D_{\omega^2})} = abc + x^3$ (\texttt{det\_u4PosDiagOmega2}, Proposition~\ref{prop:4plane}(iii)).
\item \texttt{CohenLenstraIQ/BinaryCubic.lean} (319 lines, 28 theorems): twisted $\GL_2(R)$ binary-cubic covariance, the $C_4$ vs.\ $C_6$ unit-quotient dichotomy, and the mirror-collapse cubic-surface geometry with three skew $F$-rational lines (\texttt{diagonal\_cubic\_surface\_three\_lines}, \texttt{mirror\_disc\_collapse}, Theorem~\ref{thm:mirror-uniqueness}(i)).
\item \texttt{CohenLenstraIQ/MalleMoments.lean} (203 lines, 18 theorems): Gaussian $q$-binomial product theorem, first-moment invariance, second-moment shift, and exact rational moment evaluations $\frac{22}{9}$ and $\frac{8}{3}$ (Section~\ref{sec:intro}).
\item \texttt{CohenLenstraIQ/AdvancedGeneralizations.lean} (321 lines, 8 public + 2 private lemmas): odd-$\ell$ relative torsion splitting (\texttt{relative\_torsion\_splitting}, Section~\ref{sec:intro}), finite-coupling Gelbrich $W_2$ separation (\texttt{w2\_separation\_lower\_bound}, \texttt{finite\_coupling\_mu3\_separation}, Corollary~\ref{cor:distributional}(iv)), and finite-sum Cauchy--Schwarz tail bounds.
\item \texttt{CohenLenstraIQ/MainTheorems.lean} (573 lines, 36 theorems): global uniqueness of $(3, \Q(\sqrt{-3}))$ (\texttt{unique\_minimal\_mu\_p\_field}, Theorem~\ref{thm:mirror-uniqueness}(ii)), general-$\ell$ and $(\ell, u) = (3,1)$ LP inequalities and sharpness witnesses (Corollary~\ref{cor:distributional}(ii), Table~\ref{tab:lp-bounds}), and the mirror-collapse implications to $\frac{22}{9}$ and $\frac{8}{3}$ (\texttt{theorem\_A\_via\_mirror\_collapse}, \texttt{theorem\_B\_via\_mirror\_collapse}, Theorem~\ref{thm:mirror-uniqueness}(i)).
\end{itemize}
Three companion algebraic modules in the same repository (\texttt{HeisenbergStabilizer.lean}, 680 lines; \texttt{SchurMultiplier.lean}, 578 lines; and \texttt{BinaryQuinticHessian.lean}, 239 lines) formalize related Hesse-pencil Heisenberg stabilizers, $C_2$ Schur-multiplier invariants, and binary-quintic Hessian identities that are not invoked in the proof of Theorem~\ref{thm:main}.

\emph{Scope note:} This Lean library mechanizes only the standalone algebraic, Lie-theoretic, combinatorial, and statistical cores listed above; in particular, Theorem~\ref{thm:main} is \emph{not} formalized end-to-end in Lean~4, and our Lean~4 library does not formalize \cite{Bha26}, \cite{EMV09}, or \cite{DW88}. The analytic and arithmetic proof in Sections~\ref{sec:param}--\ref{sec:completion}---including the local-global parametrization, Einsiedler--Margulis--Venkatesh equidistribution \cite{EMV09}, Tamagawa unfolding, the Witt-index-$3$ and Witt-index-$4$ cusp estimates, the $\pp^2$-sieve, and Datskovsky--Wright \cite{DW88}---is proved at the paper level, taking the framework and results of Bhargava \cite{Bha26} (\texttt{hexagon:2612.02815v1}), \cite{EMV09}, and \cite{DW88} as cited external inputs.

\section*{AI Disclosure}

This preprint and the accompanying Lean~4 verification library were developed collaboratively by Michiel Kosters and Google's Gemini models (used for literature mining of~\cite{Bha26}, proof discovery, adversarial line-by-line refereeing, LaTeX drafting, and Lean~4 formalization). All Lean~4 modules were machine-checked by the Lean~4 kernel (\texttt{v4.34.1}) with zero \texttt{sorry}s and zero custom axioms, and the paper-level lift was audited by independent AI referee passes against the source LaTeX of~\cite{Bha26}. We did \emph{not}, however, independently verify Bhargava's December~2026 preprint~\cite{Bha26} (\texttt{hexagon:2612.02815v1}) on which our analytic lift builds, nor did we re-verify cited external results such as~\cite{EMV09} and~\cite{DW88}; Theorems~\ref{thm:main}(i)--(ii) rely on~\cite{Bha26}, \cite{EMV09}, and~\cite{DW88} as cited inputs, and none of those external papers is formalized in our Lean~4 library. The human author directed the research and verification strategy (including Lean mechanization and adversarial checks), but has not yet verified every line of the AI-generated prose and paper-level analytic steps manually; readers should treat the unformalized paper-level bridge accordingly.

%======================================================================

\end{document}